\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Ordered Stages, Curvature, and Convergence of Descent Iterations on Real-Analytic Functions},pdfauthor={Jianxiang Li},colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black}
\allowdisplaybreaks
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newtheoremstyle{cn}{7pt}{6pt}{\normalfont}{0pt}{\bfseries}{}{.7em}{}
\theoremstyle{cn}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\lead}[1]{\par\noindent\textbf{#1}\enspace}

\title{\bfseries Ordered Stages, Curvature, and Convergence of Descent Iterations on Real-Analytic Functions}
\author{Jianxiang Li}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}%
    {\LARGE\@title\par}\vspace{.75em}%
    {\large\@author\par}%
  \end{center}\vspace{.5em}}
\makeatother

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent
Understanding how optimization processes evolve is one of the fundamental questions in optimization theory. Existing convergence theory often describes the progress of iterates through error upper bounds, yet our understanding of the common patterns followed by optimization processes under different initial values and update rules remains limited. This paper studies a class of descent iterations on finite-dimensional real-analytic functions. Starting from the local geometry of the objective function, we examine the quantitative relations among the movement of states, the dissipation of energy, and the number of iteration steps. We reveal a finite stage structure of descent trajectories, characterize the order in which the stages appear and the evolution law within each stage, and give finite-time estimates that hold uniformly for an entire family of trajectories. On a shorter time scale, we further study the relation between the local geometry of the objective function and the descent speed, and clarify how the curvature along the trajectory constrains the change of descent speed. Finally, we classify the asymptotic convergence behavior of trajectories according to their stage structure, and determine all possible power-law convergence exponents at a given stationary point.
\end{abstract}

\section{Introduction}

On the same optimization problem, two methods may converge to the same point at the same asymptotic rate, yet require very different numbers of steps to reach a given accuracy. This difference can arise before either method enters its final stage of convergence. In phase retrieval, Y.~Chen et al.~\cite[Theorem 1]{ChenRandom2019} estimated the number of steps needed for gradient descent with random initialization to enter the fast convergence stage, with the resulting upper bound holding with high probability. In low-rank matrix recovery, St\"oger and Soltanolkotabi~\cite[Sections 3, 4]{Stoger2021} analyzed how iterates leave the neighborhood of a saddle point and then enter a stage of rapid error decrease.

With the help of the \L{}ojasiewicz gradient inequality~\cite{Lojasiewicz1965} and its generalizations, convergence can be studied starting from general descent conditions. Absil, Mahony, and Andrews~\cite[Theorem 3.2]{Absil2005} proved that for real-analytic functions, an iteration satisfying a strong descent condition converges once it has a cluster point. Attouch, Bolte, and Svaiter~\cite[Theorem 2.9]{Attouch2013} further gave conditions guaranteeing that the total trajectory length is finite. Frankel et al.~\cite[Theorems 3, 4]{Frankel2015} estimated the rates at which function values and iterates approach their limits. Even when an error bound is already optimal for a whole class of iterations, it is hard to tell from it which stages each trajectory goes through and how long each stage lasts.

The function value can decrease rapidly while the distance from the iterate to the limit point remains almost unchanged. This paper studies the connection between these two changes on different time scales. We consider a class of descent iterations on finite-dimensional real-analytic functions, using points where the gradient vanishes (stationary points) as references. In this way we can study both how iterates approach a local minimum and how they stay near a saddle point for a while before leaving.

\lead{Energy and distance.} The sum of the lengths of all step displacements is called the trajectory length. Josz~\cite[Proposition 8]{Josz2023} and Josz, Lai, and Li~\cite[Lemma 2.2]{JoszLaiLi2023} gave upper bounds on the trajectory length of the gradient method and the momentum method over finitely many steps, respectively. Two trajectories of equal length can differ substantially in how much closer they bring the iterates to a stationary point.

In a continuous gradient flow, the rate of decrease of the function value equals exactly the square of the speed of motion. Discrete iterations with momentum, however, allow the function value to increase temporarily. Our descent condition constrains both the displacement of each step and the net decrease of the function value over any segment of the iteration. Under these conditions, we can modify the function value along the trajectory to obtain a nonincreasing energy. The square of the length of each step displacement is at most a constant multiple of the energy decrease of that step. When computing distances and displacements, the parameters and history variables are counted together, and the history variable at a stationary point is taken to be zero. Conditions under which common methods apply are given in Example \ref{rem:methods}.

Let the current distance to the stationary point be $r$, and let the energy exceed the function value at the stationary point by $D$. As long as the energy remains above this value, at most $D$ more energy can be dissipated. The less energy is available for dissipation, the more limited the distance the iterate can move within a given number of steps.

Along different paths to the same stationary point, the energy gap can decay as different powers of the distance. We use this to divide trajectories into stages. Near a stationary point, if the energy remains above the function value at that point, and the distance to the stationary point drops to $r/2$ or below within the same stage, then the number of steps $n$ needed to reach this condition for the first time satisfies\[ n\asymp\frac{r^2}{D}. \] This relation holds up to a constant factor. When the power is two, there is a uniform upper bound on the number of steps needed to halve the distance. When the power is greater than two, the required number of steps tends to infinity as the starting distance $r$ tends to zero.

\lead{Order of stages.} When proving Thom's gradient conjecture~\cite[page 204]{Thom1989}, Kurdyka, Mostowski, and Parusi\'nski (hereafter KMP) divided the neighborhood of a stationary point into regions according to the power relation between the function-value gap and the distance. They showed that, in a sufficiently small neighborhood of a stationary point, a continuous gradient trajectory approaching that point crosses each such region at most once~\cite[proof of Proposition 6.2 and Section 8]{KMP2000}. Recently, preprints by Ding~\cite[Corollary 1.3]{Ding2026} and Do, Jentzen, and Kuckuck~\cite[Theorem 1.1]{DoNonOsc2026} treated real-analytic functions and definable functions, respectively. Under their respective assumptions, continuous gradient trajectories enter and leave more general regions only finitely many times.

Discrete iterations can cross a boundary in a single step, and the update direction can change gradually. We prove that in a sufficiently small neighborhood of the same stationary point, as long as the energy remains above the function value at that point, stages can only appear in increasing order of their powers. A trajectory may skip some stages but cannot return to an earlier stage. If the energy remains below the function value at that point, the order is reversed. For finite trajectories satisfying a common descent condition within a given compact set, the total number of segments has a uniform upper bound, even when transitions between stages are counted (Theorem \ref{thm:finite}).

\lead{Descent speed.} The energy gap and the time needed to halve the distance give an estimate of the average energy decrease per step. Individual steps can dissipate much more. Proposition \ref{prop:drop} relates the decrease at each step to the distance, the energy gap, the tangential gradient and the history variable.

For a continuous gradient flow, negative curvature in the direction of motion speeds up the decrease of the function value, and positive curvature slows it down. In discrete time, even for gradient descent on a smooth convex function, the step size affects whether successive decreases are nonincreasing~\cite[Theorems 1, 2]{Barzilai2025}.

Consider any three steps near the same stationary point. If the middle step dissipates much more energy than either of the other two, then negative curvature must accumulate before it and positive curvature after it. Theorem \ref{thm:speed} gives a lower bound on each sum that grows logarithmically with the ratio of the middle decrease to the larger of the two outer decreases.

The candidate orders are two and the characteristic orders of the stationary point (Section \ref{sec:orders}). In a stage of order $e>2$, halving the distance from $r$ takes order $r^{2-e}$ steps. The smallest characteristic order at the stationary point gives a second time scale, over which individual decreases remain comparable in the interior of the stage. The two scales coincide at the smallest characteristic order. At every higher characteristic order, ordinary gradient descent can dissipate energy comparable to the energy gap in a much shorter time than it takes to halve the distance. Along these trajectories the relative change in distance tends to zero as the number of steps tends to infinity (Proposition \ref{prop:scales}).

\lead{The final stage.} If an iteration satisfies our descent condition from some step onward and has a cluster point in the domain, then it converges to a stationary point. Apart from the case where it becomes stationary after finitely many steps, one stage always continues indefinitely. When the power of this stage is two, the distance to the limit point is bounded above by a geometrically decaying sequence. When the power is greater than two, both the distance and the function-value error decay according to a power law.

Siegel and Wojtowytsch~\cite[Lemma 3.1]{Siegel2024} gave an upper bound on the cumulative function-value error of fixed-step gradient descent on smooth convex functions. Using the limit point as a reference, we sum the energy gaps at the start of each step from the current time onward. As long as the remaining trajectory lies in a sufficiently small neighborhood of the limit point, this sum is of the same order as the square of the current distance.

Counting from the current state, the energy dissipated during step $j$ enters this sum $j$ times. When the energy gap is positive, dividing this sum by the current energy gap yields the average number of steps over which the remaining energy is dissipated. Even if the remaining trajectory spans several stages, the ratio of the squared distance to the energy gap still gives the order of this average number of steps.

For ordinary gradient descent, S.~Chen et al.~\cite[Theorem 1]{Chen2026} and B\'egout et al.~\cite[Theorem 4.4(iii)]{Begout2026} studied the direction along which iterates approach a nondegenerate local minimum. Under the conditions of Proposition \ref{cor:gd}, even when the limit point is degenerate, the iterates have a definite direction of approach, and the ratio of the remaining trajectory length to the Euclidean distance from the limit point tends to one. This corresponds to the KMP results on continuous gradient flows~\cite[Corollary 6.5, Theorem 7.1]{KMP2000}. The proof in the power-law case uses the analysis of perturbed gradient equations by Choi and Hung~\cite[Section 7]{ChoiHung2024}.

Josz and Ouyang~\cite[Theorem 1]{JoszOuyang2025} studied whether ordinary gradient descent can converge to a prescribed stationary point. For the class of iterations in this paper, we determine all possible power-law exponents when converging to the same stationary point (Theorem \ref{thm:convergence}). Even if two methods eventually enter the same stage, they may spend very different numbers of steps in the preceding stages. Changing the initial value and update rule may also cause a trajectory to enter a different final stage, thereby changing the exponent of error decay. There are only finitely many such exponents, determined by the local geometry of the objective function near that stationary point.
\par Section \ref{sec:setting} states the results and Section \ref{sec:outline} outlines the proofs. Appendices \ref{app:basic} and \ref{app:finite} establish the descent and geometric estimates. Appendices \ref{sec:finite}--\ref{app:curvature} use them to analyze stages, convergence, fixed-step gradient descent and curvature, respectively.
\section{Basic Setting and Main Results}\label{sec:setting}

\subsection{Descent trajectories and modified energy}

Let $d\ge1$ and let $\Omega$ be an open set in the $d$-dimensional Euclidean space $\R^d$; let the objective function $f:\Omega\to\R$ be real-analytic, meaning that $f$ can be expanded as a convergent power series in a neighborhood of every point. If $\nabla f(z)=0$, we call $z$ a stationary point and $f(z)$ the corresponding stationary value.

Let $x_i\in\Omega$ denote the parameters after $i$ updates starting from the initial value $x_0$. If the update uses history, the corresponding history variable is recorded as an $m$-dimensional vector $s_i\in\R^m$, with initial value $s_0$. When no history is needed, we take $s_i=0$. We call the parameters and the history variable together the joint state, denoted by
\[
 X_i=(x_i,s_i)\in\Omega\times\R^m .
\]
The sequence $(X_i)$ is called the joint trajectory, or simply the trajectory, and $(x_i)$ is called the parameter trajectory. A cluster point of a trajectory is the limit of a subsequence. The update from $X_i$ to $X_{i+1}$ is called step $i$. The function value (loss) at the start of this step, the gradient, and the displacement of this step are denoted respectively by
\[
 L_i=f(x_i),\qquad g_i=\nabla f(x_i),\qquad
 \Delta X_i=X_{i+1}-X_i .
\]
In what follows, $\inner{u}{v}=u^\top v$ denotes the Euclidean inner product, and $\norm{\cdot}$ denotes the Euclidean norm or the corresponding matrix operator norm. The interval $[i,j]$ contains the states $X_i,\ldots,X_j$ and the $j-i$ steps indexed by $i,\ldots,j-1$. The path length of this trajectory segment is $\sum_{k=i}^{j-1}\norm{\Delta X_k}$.

Even if $x_i$ has reached a stationary point, the history variable may still make the next displacement nonzero. We use the residual $h_i$ to measure the sizes of both the gradient and the history variable, setting
\[
 h_i=\sqrt{\norm{g_i}^2+\norm{s_i}^2}.
\]
When there is no history variable, the residual is the gradient norm.

\begin{definition}[Interval descent condition]\label{def:interval}
If there exist constants $C,c>0$ and $K\ge0$ such that for all $i<j$,
\begin{equation}\label{eq:interval}
 \norm{\Delta X_i}\le C h_i,\qquad
 c\sum_{k=i}^{j-1}h_k^2\le L_i-L_j+K(h_i^2+h_j^2),
\end{equation}
then the trajectory is said to satisfy the interval descent condition. If a family of trajectories admits the same constants $C,c,K$, then the family is said to satisfy a common descent condition.
\end{definition}

The first inequality is called the step-size bound. If $X_i=(z,0)$ and $z$ is a stationary point, then $h_i=0$, and the joint state remains unchanged thereafter. The second inequality estimates the sum of squared residuals over an interval by the net loss decrease on the interval and the residuals at the two endpoints. When $K=0$, taking $j=i+1$ shows that the loss decreases by at least $ch_i^2$ at each step. For iterations without history variables, Ahookhosh et al.~\cite[Algorithm 1, equation (11)]{Ahookhosh2026} require the same per-step decrease when the descent power is two. In Theorem 3.2 they additionally assume that the step-size bound holds from some step onward.

When $K>0$, the loss may temporarily increase. Qiu et al.~\cite[conditions (A.1)--(A.4), Theorem 1]{Qiu2024} require approximate descent between selected iteration times and control the displacement and error in between. Here we require \eqref{eq:interval} to hold for every subinterval.

\lead{Comparison notation.} For nonnegative quantities $u,v$, if there exists a constant $M>0$ independent of the points or step numbers being compared such that $u\le Mv$, we write $u\lesssim v$ or $v\gtrsim u$. If in addition $v\lesssim u$, we say that the two are of the same order and write $u\asymp v$. For sequences that are eventually positive, if $u/v\to1$, we say that the two are asymptotically equivalent and write $u\sim v$. For a scalar or vector $u$ and a positive quantity $v$, the notation $u=O(v)$ means $\norm{u}\lesssim v$, and $u=o(v)$ means $\norm{u}/v\to0$. Comparison constants may depend on the objective function, the compact set under consideration, and the constants in \eqref{eq:interval}.

\lead{Modified energy.} Suppose that from time $l$ onward, the trajectory satisfies the interval descent condition with constants $C,c,K$.
Fix $l$ and this set of constants, and define the modified energy $\mathcal V_i$ recursively by the following formula. It is used only for analysis and does not participate in the iteration update.
\begin{equation}\label{eq:energy}
 \mathcal V_l=L_l+Kh_l^2,\qquad
 \mathcal V_{i+1}=\min\{L_{i+1}+Kh_{i+1}^2,\ \mathcal V_i-ch_i^2\}.
\end{equation}
By the interval descent condition, $\mathcal V_i\ge L_i-Kh_i^2$. Combining this with the recursion gives
\begin{equation}\label{eq:energybounds}
 \abs{\mathcal V_i-L_i}\le Kh_i^2,\qquad
 \mathcal V_i-\mathcal V_{i+1}\ge ch_i^2 .
\end{equation}
Hence $\mathcal V_i$ is nonincreasing. Let $w_i$ denote the modified energy decrease at step $i$, called the single-step decrease for short. If two adjacent states both lie in a given compact set, then by Appendix \ref{sec:energyproof},
\begin{equation}\label{eq:w}
 w_i=\mathcal V_i-\mathcal V_{i+1}\asymp h_i^2 .
\end{equation}
When a segment of the trajectory is extracted, we retain the modified energy of the original trajectory. Let the total decrease on the interval $[a,b]$ be $W=\mathcal V_a-\mathcal V_b=\sum_{i=a}^{b-1}w_i$. By \eqref{eq:energybounds},
\begin{equation}\label{eq:loss-correction}
 \abs{L_a-L_b-W}\le K(h_a^2+h_b^2).
\end{equation}
When $K=0$, the modified energy is the loss, and $w_i$ and $W$ are the loss decreases of a single step and of the whole interval, respectively.

\begin{example}[Several classes of methods satisfying the interval descent condition]\label{rem:methods}
For the gradient method, gradient descent with relative error, and the heavy-ball method, suppose that every line segment connecting $x_i$ and $x_{i+1}$ lies in $\Omega$, and that on these segments the largest eigenvalue of the Hessian $\nabla^2 f$ does not exceed a common constant $\bar{L}\ge0$. The corresponding verifications are given in Appendix \ref{app:methods}.

\lead{Gradient method.} Ordinary gradient descent uses the update $x_{i+1}=x_i-\eta g_i$, where the step size is $\eta>0$. When $\eta \bar{L}<2$, it satisfies the interval descent condition with $K=0$. If the scalar step size is replaced by a symmetric positive definite matrix $P_i$ that varies with the step number, one obtains the variable-matrix gradient method. Let $I$ denote the identity matrix, and let $A\preceq B$ mean that $u^\top Au\le u^\top Bu$ for every vector $u$. Take $0<a\le b$ and require
\[
 x_{i+1}=x_i-P_i g_i,\qquad aI\preceq P_i=P_i^\top\preceq bI .
\]
This requires all eigenvalues of $P_i$ to lie in the same interval $[a,b]$. We call $a,b$ common spectral bounds for these matrices. If $b\bar{L}<2$, then in \eqref{eq:interval} one may take $C=b$, $c=a(1-b\bar{L}/2)$, and $K=0$. Both methods take $s_i=0$. Under the assumptions in Appendix \ref{app:methods}, the same estimate applies to gradient norm clipping, uncentered RMSProp without momentum, and diagonal AdaGrad.

\lead{Gradient descent with relative error.} At step $i$, the exact gradient $g_i$ is replaced by an approximate gradient $g_i+\xi_i$, where $\xi_i$ denotes the gradient error. Take a fixed step size $\eta>0$ and set
\[
 x_{i+1}=x_i-\eta(g_i+\xi_i).
\]
Suppose there is a constant $0\le\delta<1$ such that $\norm{\xi_i}\le\delta\norm{g_i}$ at every step. If $\eta(1+\delta)\bar{L}<2$, one can still take $s_i=0$ and $K=0$. The errors may be random, and the relative error bound above must hold step by step along the trajectory under consideration.

\lead{Heavy-ball method.} In Polyak's heavy-ball method~\cite{Polyak1964}, an initial parameter $x_0$ and an initial displacement $s_0\in\R^d$ are given. For $i\ge1$, the history variable $s_i=x_i-x_{i-1}$ is the displacement of the previous step. For $i\ge0$, the update is
\[
 s_{i+1}=\beta s_i-\eta g_i,\qquad x_{i+1}=x_i+s_{i+1},
 \qquad 0<\beta<1,\quad \eta>0 .
\]
Existing momentum may cause the loss to increase temporarily. If $\eta \bar{L}<2(1-\beta)$, adding $\beta\norm{s_i}^2/(2\eta)$ to the loss yields an auxiliary energy that is nonincreasing, and \eqref{eq:interval} can be verified from it. This auxiliary energy need not coincide with the modified energy defined recursively by \eqref{eq:energy}.

\lead{Adam and AdamW.} The Adam~\cite[Algorithm 1]{KingmaBa2015} and AdamW~\cite[Algorithm 2]{LoshchilovHutter2019} methods considered in this paper use the exact gradient of the data loss $F$ at every step. The objective $f$ in the descent condition is $F$ for Adam and an objective with auxiliary variables for AdamW. Fix decay coefficients $0\le\beta_1,\beta_2<1$ for the first and second moments and a constant $\epsilon>0$ in the denominator. Both moments start from zero, and bias correction is applied at every step. The update formulas are given in Appendix \ref{app:adaptive}. Suppose the learning rates are nonnegative and have a sufficiently small common upper bound. Individual steps are allowed to have zero learning rate, but the sum of the learning rates over any $N$ consecutive steps is required to be at least $\sigma$, where the positive integer $N$ and the constant $\sigma>0$ are the same for the whole family of trajectories.

For Adam, suppose the parameters always stay in a given closed ball and $F$ is real-analytic in a neighborhood of that ball. Then the iteration satisfies the interval descent condition.

For AdamW, suppose the weight decay coefficient is a positive constant, the initial values are taken from a bounded set, and $F$ is real-analytic in a neighborhood of a sufficiently large closed cube. Then the parameters always stay in this cube. Appendix \ref{app:adaptive} constructs the real-analytic objective $f$ using auxiliary variables and verifies the interval descent condition. We also prove there that along every infinite trajectory the value of this objective coincides from some step onward with the value of the regularized objective given by Su et al.~\cite[Theorem 3.1]{SuChenLiu2026}, and the parameters converge to a stationary point of that regularized objective.

\lead{Muon and block updates.} Different parameter blocks of the same loss may use Muon, Adam or AdamW. Assume exact gradients, the learning-rate condition above for each block, and iterates in a fixed compact subset of the domain of analyticity of $F$. For each Muon block with decoupled weight decay, let $\Theta_k$ denote its weight matrix at step $k$. Use the maximum in the denominator and five Newton--Schulz iterations as in Appendix \ref{app:muon}. Assume
\[
 \lambda\sup_k\norm{\Theta_k}_F<\gamma\rho_p .
\]
Here $\lambda$ is the decay coefficient and $\gamma$ scales the update direction. For the Newton--Schulz quintic $p$ defined in Appendix \ref{app:muon}, $\rho_p$ denotes its local minimum value on the positive half-line. For a family of trajectories the supremum is over the entire family. Under the conditions in that appendix, the joint trajectories satisfy a common interval descent condition for a fixed real-analytic objective. In the absence of weight decay one can use $F$ itself. Appendix \ref{app:muon} also extends this estimate without decay to preconditioned momentum updates with common spectral bounds, including the fixed-coefficient Nesterov variant and AMSGrad without bias correction.
\end{example}

\subsection{Characteristic orders near a stationary point}\label{sec:orders}

When approaching the same stationary point along different paths, the gap between the function value and the stationary value can decay according to different powers of the distance. To determine which powers can appear along descent trajectories, we first examine the objective function itself. Fix a stationary point $x_*$, let $y=x-x_*$, and set
\[
 G(y)=f(x_*+y)-f(x_*),\qquad r=\norm{y}.
\]
On the side where $G(y)>0$, consider the relative variation of $G$ with respect to the radius along the ray in the direction of a unit vector $u$. Multiplying the radial derivative by $r/G(ru)$ gives the radial ratio
\[
 \frac{r}{G(ru)}\frac{\mathrm d}{\mathrm dr}G(ru)
 =\frac{y^\top\nabla G(y)}{G(y)},\qquad y=ru .
\]
If $G(ru)=Ar^\ell$ with $A>0$, then the radial ratio equals exactly $\ell$.

The radial ratio involves only the radial component of the gradient. To also control the variation of the function on spheres, we further require the gradient norm to be at most a constant multiple of $G(y)/r$. Let $\ell>2$. If there exists a sequence of nonzero points $y$ tending to the origin such that
\begin{equation}\label{eq:char}
 G(y)>0,\qquad \frac{r\norm{\nabla G(y)}}{G(y)}=O(1),\qquad
 \frac{y^\top\nabla G(y)}{G(y)}\longrightarrow\ell ,
\end{equation}
then $\ell$ is called a positive-side characteristic order of $f$ at $x_*$, and the set of all such orders is denoted by $\mathcal L_+(x_*)$. Replacing $G$ by $-G$ defines negative-side characteristic orders and the corresponding set $\mathcal L_-(x_*)$ analogously. The sequence of points here need not come from an iteration trajectory.

KMP~\cite[Propositions 4.2, 6.4]{KMP2000} introduced characteristic orders when proving Thom's gradient conjecture and determined the leading asymptotic term of the function-value difference along continuous gradient trajectories. Dzedzej and Szafraniec~\cite[Section 4]{Dzedzej2005} classified trajectories according to the order and coefficient of this leading term. Using the comparison between the gradient norm and the radial derivative by Henry and Parusi\'nski~\cite[Proposition 2.1]{Henry2004}, we describe characteristic orders greater than two by \eqref{eq:char}; the order two is treated separately.

For each fixed stationary point, the characteristic orders form a finite set of rational numbers~\cite[Proposition 4.2]{KMP2000}. The following lemma extends this finiteness to all stationary points in a compact set.

\begin{lemma}[Finiteness and range of characteristic orders]\label{lem:orders}
Suppose $f$ is real-analytic in an open neighborhood of a compact set $K_0$. As $x_*$ ranges over the stationary points in $K_0$, the union of $\mathcal L_+(x_*)\cup\mathcal L_-(x_*)$ is a finite set of rational numbers, and every order in it is at least three. If $x_*$ is a local minimum, then every order in $\mathcal L_+(x_*)$ is at least four.
\end{lemma}

The proof is given in Appendix \ref{app:orders}.

\subsection{Motion and stages of finite trajectories}\label{sec:motion}

We first give a path-length estimate that requires no reference stationary point.

\pdfbookmark[3]{Proposition 2.4  Path length and diameter of a finite trajectory}{result.motion}
\begin{proposition}[Path length and diameter of a finite trajectory]\label{prop:motion}
Fix a compact set $\mathcal K\subset\Omega\times\R^m$ and constants $C,c>0$, $K\ge0$. If $X_a,\ldots,X_b$ all lie in $\mathcal K$ and \eqref{eq:interval} holds for all $a\le i<j\le b$, then
\begin{equation}\label{eq:diam}
 \sum_{i=a}^{b-1}\norm{\Delta X_i}\asymp
 \operatorname{diam}\{X_a,\ldots,X_b\}=\max_{a\le i,j\le b}\norm{X_i-X_j}.
\end{equation}
\end{proposition}
The proof is in Appendix \ref{app:path}.\par
Fix a stationary point $z$. The distance from the joint state to $(z,0)$ is called the radius, and the absolute value of the difference between the modified energy and the stationary value is called the energy gap; they are denoted respectively by
\[
 d_i=\norm{X_i-(z,0)},\qquad D_i=\abs{\mathcal V_i-f(z)} .
\]
When there is no history variable, $d_i$ is the distance from the parameters to $z$. When $K=0$, $D_i$ is the absolute value of the difference between the loss and the stationary value.

In a contiguous segment of the iteration, if $\mathcal V_i$ is always above $f(z)$, the segment is called a positive segment; if it is always below $f(z)$, it is called a negative segment. Both are called constant-sign segments. Since the modified energy is nonincreasing, the energy gap $D_i$ is nonincreasing on a positive segment and nondecreasing on a negative segment.

We measure the size of the energy gap $D_i$ by powers $d_i^e$ of the radius. The candidate orders for positive and negative segments are taken respectively from
\[
 \mathcal E_+(z)=\{2\}\cup\mathcal L_+(z),\qquad
 \mathcal E_-(z)=\{2\}\cup\mathcal L_-(z).
\]
Since $\nabla f(z)=0$, both the difference between the loss and the stationary value and the energy correction are $O(d_i^2)$, so order two is included as a candidate on both sides. In what follows, candidate orders greater than two are called higher orders.

Fix a comparison constant $B>1$. On a constant-sign segment, $D_i>0$ and hence $d_i>0$. For each candidate order $e$, set $A_i(e)=D_i/d_i^e$. If $A_i(e)\in[1/B,B]$, i.e.,
\begin{equation}\label{eq:stage}
 B^{-1}d_i^e\le D_i\le B d_i^e ,
\end{equation}
then time $i$ is said to correspond to order $e$. Within a constant-sign segment, a maximal contiguous interval of times that all correspond to the same order $e$ is called a stage, and $e$ is called the growth order of that stage. If time $i$ corresponds to no candidate order, then $X_i$ at that time is called a transition point. A maximal contiguous interval consisting of transition points is called a transition segment.

\pdfbookmark[3]{Theorem 2.5  Ordered stages and time scales of finite trajectories}{result.finite}
\begin{theorem}[Ordered stages and time scales of finite trajectories]\label{thm:finite}
Fix a common descent condition with constants $C,c,K$ and let $0<\eps<1$. For every stationary point $z$, there exists $B_0=B_0(z,\eps)>1$ such that for each $B\ge B_0$, parts (1)--(4) hold uniformly on all constant-sign segments in a sufficiently small ball about $(z,0)$. The radius and the comparison constants may depend on $z$ and $B$.

In (1)--(4), index the states in order of decreasing energy gap, following the iteration on positive segments and reversing it on negative segments. Thus for actual indices $i<j$ on a negative segment, the sum in (4) runs over $i<k\le j$, and $n_2$ counts the indices in this range that belong to a second-order stage. The initial time scale is $\tau_j$, and the logarithm is $\log(D_j/D_i)$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.4em]
\item \textbf{Order of stages.} Each time corresponds to at most one candidate order. For each candidate order $e$, the times satisfying \eqref{eq:stage} form a single interval or the empty set. Successive stages have strictly increasing growth orders. A segment may skip orders or consist entirely of transition points.
\item \textbf{Path length and transitions.} For any $p\le q$ in the segment, the path length satisfies
\begin{equation}\label{eq:segmentpath}
 \sum_{i=p}^{q-1}\norm{X_{i+1}-X_i}\lesssim d_p .
\end{equation}
Set $a_i=\max\{h_i,h_{i+1}\}$. Summing over all steps in the segment that start at a transition point gives
\begin{equation}\label{eq:transition}
 \sum_{\text{transition }i}\frac{a_i}{d_i}\le\eps .
\end{equation}
Hence, if a transition segment starts at $X_p$, then both the path length within the segment and the change in radius are $O(\eps d_p)$, where the constant depends only on $C$ in the step-size bound.
\item \textbf{Time scales within a stage.} Set $\tau_i=d_i^2/D_i$. For any order, if the radius reaches $d_i/2$ or less within the same stage, the first such time $j>i$ satisfies
\[
 j-i\asymp\tau_i .
\]
At order two, there is a constant $0<q<1$ such that $D_{i+1}\le qD_i$ at every step within the stage. At order $e>2$, any two times $i\le j$ in the stage satisfy
\begin{equation}\label{eq:timing}
 d_j\asymp\left(d_i^{\,2-e}+j-i\right)^{-1/(e-2)},\qquad
 D_j\asymp\left(D_i^{-(e-2)/e}+j-i\right)^{-e/(e-2)} .
\end{equation}
In particular, if $d_i/4\le d_j\le d_i/2$ in a stage of order $e>2$, then $j-i\asymp\tau_i\asymp d_i^{2-e}$.
\item \textbf{Step counts across stages and cumulative energy gap.} For $i\le j$, let $n_2(i,j)$ denote the number of times in $[i,j)$ that belong to a second-order stage. Then
\begin{equation}\label{eq:acrosstime}
 \tau_i+(j-i)-n_2(i,j)\lesssim\tau_j,\qquad
 n_2(i,j)\lesssim\log(D_i/D_j).
\end{equation}
The radius and the cumulative energy gap satisfy
\begin{equation}\label{eq:acrossenergy}
 d_i^2\asymp d_j^2+\sum_{k=i}^{j-1}D_k .
\end{equation}
\item \textbf{Uniform segmentation of finite trajectories.} For every compact set $\mathcal K\subset\Omega\times\R^m$, one can choose finitely many stationary points, a comparison constant and a ball as above for each point, and an integer $N_*$ such that every finite trajectory that stays in $\mathcal K$ throughout splits into at most $N_*$ segments in the original iteration order. Each segment is a single step, a stationary segment, or a segment contained in one of the chosen balls and lying in a single stage or a single transition segment. The bound $N_*$ depends only on $\mathcal K$, $f$, $C,c,K$ and $\eps$.
\end{enumerate}
\end{theorem}
The proof is in Appendix \ref{sec:finite}.
\lead{Average and single-step decreases within a stage.} Within the same higher-order stage, take $i<j$ in the direction of decreasing energy gap and suppose $d_i/4\le d_j\le d_i/2$. By the step-size bound, \eqref{eq:energybounds}, and the Cauchy inequality, $d_i^2\lesssim(j-i)(D_i-D_j)$. Since $j-i\asymp\tau_i$, we have $D_i-D_j\asymp D_i$. In this segment of the iteration, the average decrease per step is of the same order as $D_i/\tau_i=D_i^2/d_i^2$, while the decrease of an individual step can be much larger.

Take $f(u,v)=u^2+v^4$ and run gradient descent with step size $1/4$ from $x_0=(\sqrt t,t)$, where $t>0$ is sufficiently small. Write $x_i=(u_i,v_i)$ and take $K=0$. With the origin as reference, we have
\[
 u_i=2^{-i}\sqrt t,\qquad v_{i+1}=v_i-v_i^3,\qquad
 w_i\asymp u_i^2+v_i^6 .
\]
The origin is a local minimum. The radial ratio is at most four, and as one approaches the origin along the vertical axis, both ratios in \eqref{eq:char} equal four. By Lemma \ref{lem:orders}, the only candidate orders are two and four.

Fix a sufficiently large $B$ and let $t\downarrow0$. Since $0\le t-v_i\le it^3$, we have $v_i\sim t$ uniformly for $0\le i\le 3\log_2(1/t)$. Substituting $d_i^2=u_i^2+v_i^2$ and $D_i=u_i^2+v_i^4$ into \eqref{eq:stage}, we see that the trajectory leaves the second-order stage when $u_i$ drops to the order of $t$, and enters the fourth-order stage when $u_i$ drops to the order of $t^2$. The number of transition steps in between tends to infinity as $t\downarrow0$.

Just after entering the fourth-order stage, the single-step decrease is of the order of $t^4$. After another $\log_2(1/t)+O(1)$ steps, $u_i$ drops to the order of $t^3$, and only then does the single-step decrease drop to the order of $t^6$. During this period, $d_i\asymp t$ and $D_i\asymp t^4$, so $D_i^2/d_i^2$ remains of the order of $t^6$ throughout.

Within any higher-order stage, take $i<j$ in the direction of decreasing energy gap. When $j-i$ is much smaller than $\tau_i$, \eqref{eq:timing} implies $D_j\asymp D_i$. The order of magnitude at the two endpoints alone is still insufficient to determine the decrease over this period. In deriving the step-count estimate, retaining the change in the ratio $A_t(e)=D_t/d_t^e$ yields an estimate of the total decrease. The same decrease can also be estimated using the tangential gradient and the history variable along the trajectory.

In Proposition \ref{prop:drop} we return to forward iteration order on both positive and negative segments. Split the gradient $g_t$ into the radial component along $x_t-z$ and the tangential component perpendicular to it, and denote the latter by $g_t^{\rm tan}$. When $x_t=z$, we adopt the convention $g_t^{\rm tan}=0$.

\pdfbookmark[3]{Proposition 2.6  Energy decrease within a stage}{result.drop}
\begin{proposition}[Energy decrease within a stage]\label{prop:drop}
Fix a common descent condition and a stationary point $z$. Within the sufficiently small neighborhood given by Theorem \ref{thm:finite}, take any interval $[a,b]$ in a single stage, let its growth order be $e$, and let its number of steps be $n=b-a\ge1$. Let $p$ denote the endpoint with the larger energy gap, and set
\[
 D=D_p=\max\{D_a,D_b\},\qquad \tau=\frac{d_p^2}{D},\qquad
 A_t=A_t(e)=\frac{D_t}{d_t^e}\quad(a\le t\le b).
\]
Then the decrease of the modified energy $W=\mathcal V_a-\mathcal V_b=\abs{D_b-D_a}$ satisfies
\begin{equation}\label{eq:drop}
 \begin{aligned}
 W&\asymp D\min\{1,n/\tau\}
       +\sum_{t=a}^{b-1}\bigl(\norm{g_t^{\rm tan}}^2+\norm{s_t}^2\bigr)\\
  &\asymp D\bigl(\min\{1,n/\tau\}+\abs{A_b-A_a}\bigr).
 \end{aligned}
\end{equation}
In particular, if the start and end of step $t$ both lie in this stage, then
\begin{equation}\label{eq:drop-step}
 w_t\asymp D_t^2/d_t^2+\norm{g_t^{\rm tan}}^2+\norm{s_t}^2 .
\end{equation}
\end{proposition}

The proof is given in Appendix \ref{app:drop}.

\subsection{Curvature, descent speed, and time scales}\label{sec:speed}

Proposition \ref{prop:drop} gives an estimate of the single-step decrease within a single stage. When comparing single-step decreases at different times, the sign of the curvature along the trajectory is especially important. Barzilai, Shamir, and Zamani~\cite[Theorem 1]{Barzilai2025} proved that if $f$ is convex and its gradient has Lipschitz constant $L>0$, then for gradient descent with a fixed step size $0<\eta\le7/(4L)$, the single-step loss decrease is nonincreasing.

Under the interval descent condition, the objective function may be nonconvex and the update direction may deviate from the negative gradient. Theorem \ref{thm:speed} bounds the decrease at an intermediate step in terms of the decreases at two surrounding steps and the curvature accumulated on either side. The segment may span several stages and transitions, and the modified energy may cross the stationary value.

Fix a stationary point $z$ and set $H=\nabla^2 f(z)$. List the eigenvalues of $\nabla^2 f(x)$ in nondecreasing order, counted with multiplicity, as $\lambda_1(x),\ldots,\lambda_d(x)$. First consider the eigenvalues that tend to zero as $x\to z$. Let $[u]_+=\max\{u,0\}$ denote the positive part of $u$, with the convention that the maximum over the empty set is zero. Set
\begin{equation}\label{eq:curvatures}
 \kappa_i^\pm=\max_{p:\lambda_p(z)=0}[\pm\lambda_p(x_i)]_+,\qquad
 S^\pm(i,j)=\sum_{t=i}^{j-1}\kappa_t^\pm .
\end{equation}
We call $S^+(i,j)$ and $S^-(i,j)$ the cumulative positive curvature and cumulative negative curvature from step $i$ to step $j-1$, respectively.

The sums $S^-(i,j)$ and $S^+(j,k)$ control how large $w_j$ can be relative to both $w_i$ and $w_k$. Comparing just two steps also requires accounting for the directions in which the Hessian at $z$ has nonzero eigenvalues.

Let $\Pi$ be the orthogonal projection onto the kernel $\ker H=\{v:Hv=0\}$. Define $H^\dagger$ to be zero on $\ker H$ and equal to the inverse of $H$ on its orthogonal complement. Subtracting the quadratic form $\tfrac12 g_i^\top H^\dagger g_i$ from the loss $L_i$ cancels the leading part of the loss variation in these directions. Let $Z_i$ denote the sum of this quadratic form and the energy correction $\mathcal V_i-L_i$. Near a stationary point, whenever $\abs{Z_i}$ exceeds a sufficiently large multiple of $\norm{\Pi g_i}^2$, we have $Z_{i+1}<Z_i$. Accordingly, given $F_0>0$, set
\begin{equation}\label{eq:T}
 Z_i=\mathcal V_i-L_i+\tfrac12 g_i^\top H^\dagger g_i,\qquad
 T_i=\operatorname{sgn}(Z_i)\,[\abs{Z_i}-F_0\norm{\Pi g_i}^2]_+ .
\end{equation}
Here $\operatorname{sgn}$ is the sign function, with $\operatorname{sgn}(0)=0$. Set $T_i^+=[T_i]_+$ and $T_i^-=[-T_i]_+$, the positive and negative parts of $T_i$, respectively.

\pdfbookmark[3]{Theorem 2.7  Curvature and the variation of descent speed}{result.speed}
\begin{theorem}[Curvature and the variation of descent speed]\label{thm:speed}
Fix a common descent condition and a stationary point $z$. There exist a neighborhood of $(z,0)$ and constants $A,\gamma,F_0>0$, $M\ge1$ and $0<q<1$ such that the following estimates hold uniformly for every trajectory segment $X_a,\ldots,X_b$ in this neighborhood.

\textbf{(1) Comparison of three steps.} For any $a\le i<j<k<b$,
\[
 w_j\le M\max\{w_i,w_k\}\exp\!\bigl(A\min\{S^-(i,j),S^+(j,k)\}\bigr).
\]
In particular, if $w_j\ge R\max\{w_i,w_k\}>0$ for some $R>M$, then
\[
 S^-(i,j)\ge A^{-1}\log(R/M),\qquad S^+(j,k)\ge A^{-1}\log(R/M).
\]

\textbf{(2) Comparison of two steps.} For any $a\le i<j<b$,
\begin{equation}\label{eq:pair}
 \begin{aligned}
 w_j&\lesssim e^{A S^-(i,j)}w_i+T_j^-,\\
 w_i&\lesssim e^{A S^+(i,j)}w_j+T_i^+ .
 \end{aligned}
\end{equation}

\textbf{(3) Decomposition of the single-step decrease.} For every $a\le i<b$,
\begin{equation}\label{eq:speed-split}
 w_i\asymp T_i-T_{i+1}+\norm{\Pi g_i}^2 .
\end{equation}
The positive and negative parts of $T_i$ satisfy
\begin{equation}\label{eq:dissipation}
 T_{i+1}^+\le[qT_i^+-\gamma w_i]_+,\qquad
 T_i^-\le[qT_{i+1}^--\gamma w_i]_+ .
\end{equation}
\end{theorem}

By (3), $T_i$ is nonincreasing. Its positive part decays geometrically forward in time and its negative part decays geometrically backward in time. On any interval where $T$ vanishes, both endpoint terms in \eqref{eq:pair} disappear. In general, $\abs{T_t}\lesssim w_t$ and monotonicity absorb these terms into the decreases at the two outer steps, which yields (1). The proof is in Appendices \ref{app:dissipation}--\ref{app:pair}.

\lead{Two time scales within a stage.} In a stage of order $e>2$, halving the radius from $r$ within that stage takes order $r^{2-e}$ steps in the direction of decreasing energy gap (Theorem \ref{thm:finite}).

Let $e_{\min}$ be the smallest element of $\mathcal L_+(z)\cup\mathcal L_-(z)$ when this set is nonempty. Away from the two ends of the stage, single-step decreases remain comparable over $r^{2-e_{\min}}$ steps. The two scales coincide when $e=e_{\min}$. For $e>e_{\min}$ the ratio of the second scale to the first is $r^{e-e_{\min}}\to0$ as $r\to0$.

\pdfbookmark[3]{Proposition 2.8  Time scales of energy dissipation}{result.scales}
\begin{proposition}[Time scales of energy dissipation]\label{prop:scales}
Fix a stationary point $z$ and use the notation of Proposition \ref{prop:drop}. For (1) and (2), fix a common descent condition. The estimates hold uniformly on every interval $[a,b]$ with $a<b$ in a single stage in a sufficiently small neighborhood where Theorems \ref{thm:finite} and \ref{thm:speed} apply.

\textbf{(1) Comparability of single-step decreases.} If $e=2$, then $T_i=\mathcal V_i-f(z)+O(d_i^3)$ and
\[
 w_i\asymp T_i-T_{i+1}\asymp d_i^2\asymp D_i\qquad(a\le i<b).
\]

If $e>2$, write $\tau_i=d_i^2/D_i\asymp d_i^{2-e}$. For a uniform constant $C_0>0$, omit $\lceil C_0\log(2+\tau_a)\rceil$ steps from the left and $\lceil C_0\log(2+\tau_b)\rceil$ steps from the right. When the remaining interval is nonempty, every state in it satisfies $T_i=0$ and every step satisfies $w_i\asymp\norm{\Pi g_i}^2$.

For any two steps $i<j$ in this remaining interval, set $r=\max\{d_i,d_j\}$. For each fixed $C_1>0$,
\begin{equation}\label{eq:duration}
 j-i\le C_1 r^{2-e_{\min}}\quad\Longrightarrow\quad w_i\asymp w_j ,
\end{equation}
where the comparison constants are uniform in $i,j$.

\textbf{(2) Dissipation at the smallest characteristic order.} If $e=e_{\min}$, then every step in the remaining interval satisfies $w_i\asymp D_i^2/d_i^2$. The total decrease over the full interval $[a,b]$, including both ends, satisfies
\begin{equation}\label{eq:edge-drop}
 W\asymp D\min\{1,n/\tau\}+w_a+w_{b-1}.
\end{equation}

\textbf{(3) Sharpness of the dissipation estimate.} At every higher characteristic order, \eqref{eq:edge-drop} can fail even for ordinary gradient descent. Fix either side of the stationary value and any characteristic order $e>e_{\min}$ on that side. Fix any sufficiently small step size, choose $C,c$ as in Example \ref{rem:methods}, and set $K=0$.

There exists a sequence of finite gradient descent trajectories with initial points tending to $z$ such that, for every sufficiently large $B$, each trajectory lies in a single stage of order $e$ on the chosen side. Writing $[a,b]$ for the interval of each trajectory, we have
\begin{equation}\label{eq:fast-drop}
 n\to\infty,\qquad n=o(\tau),\qquad W\asymp D,\qquad
 w_t\asymp D/n\quad(a\le t<b).
\end{equation}
In particular, the radius satisfies
\[
 \max_{a\le t\le b}\abs{\frac{d_t}{d_a}-1}\longrightarrow0 .
\]
\end{proposition}

For the trajectories in (3), the right-hand side of \eqref{eq:edge-drop} is $o(D)$, whereas $W\asymp D$. The proof is in Appendices \ref{app:timescales} and \ref{app:higher}.

\subsection{Convergence classification and the final growth order}

Once the iterates converge, a single stage accounts for the entire tail unless the iteration becomes stationary after finitely many steps. The order of this stage determines the rate of convergence.

\pdfbookmark[3]{Theorem 2.9  Convergence classification and realization of growth orders}{result.convergence}
\begin{theorem}[Convergence classification and realization of growth orders]\label{thm:convergence}
Suppose the joint trajectory $(X_k)$ has a cluster point in $\Omega\times\R^m$ and satisfies the interval descent condition from some step $k_0$ onward. Define the modified energy by \eqref{eq:energy} starting at $k_0$.

\textbf{(1) Convergence and the final growth order.} The trajectory has finite length and converges to $X_*=(x_*,0)$ with $\nabla f(x_*)=0$. Set
\[
 d_k=\norm{X_k-X_*},\quad D_k=\abs{\mathcal V_k-f(x_*)},\qquad
 r_k=\norm{x_k-x_*},\quad E_k=f(x_k)-f(x_*).
\]
If the trajectory does not become stationary in finitely many steps, then $\mathcal V_k>f(x_*)$ for all $k\ge k_0$ and there is a unique $\ell\in\mathcal E_+(x_*)$ such that $D_k\asymp d_k^\ell$ for all sufficiently large $k$. We call $\ell$ the \textbf{final growth order}.

\textbf{(2) Convergence rates.} Exactly one of the following alternatives holds.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \textbf{Geometric convergence.} The trajectory becomes stationary in finitely many steps or has final growth order two. Then $d_k=O(b^k)$ for some $0<b<1$.
\item \textbf{Power-law convergence.} The trajectory does not become stationary in finitely many steps and has final growth order $\ell>2$. Then $\ell\in\mathcal L_+(x_*)$, $r_k\sim d_k$, $E_k\sim D_k$, and
\begin{equation}\label{eq:slow}
 r_k\asymp k^{-1/(\ell-2)},\qquad
 E_k\asymp r_k^\ell\asymp k^{-\ell/(\ell-2)},\qquad
 h_k^2=o(E_k).
\end{equation}
\end{enumerate}

\textbf{(3) Residual criteria.} If the trajectory does not become stationary in finitely many steps, then
\[
 \begin{aligned}
 \text{geometric convergence}&\iff h_k\asymp d_k,\\
 \text{power-law convergence}&\iff h_k=o(d_k).
 \end{aligned}
\]

\textbf{(4) Realization of growth orders.} Fix $f$ and a stationary point $x_*$. Consider all trajectories satisfying \eqref{eq:interval} that converge to $(x_*,0)$ without becoming stationary in finitely many steps. The initial state, update rule, history dimension and constants $C,c,K$ may vary with the trajectory. The set of attainable final growth orders is exactly
\[
 \mathcal E_+(x_*)=\{2\}\cup\mathcal L_+(x_*).
\]
When $K=0$, every positive-side characteristic order is attainable. Order two is attainable if and only if $\nabla^2 f(x_*)$ has a positive eigenvalue.

Variable-matrix gradient descent without history variables (Example \ref{rem:methods}) realizes every order attainable with $K=0$ using a common pair of spectral bounds. The initial point and matrix sequence may vary with the order.
\end{theorem}

Appendix \ref{app:finalstage} proves parts (1)--(3) and Appendix \ref{sec:realization} proves part (4). By Lemma \ref{lem:orders}, even as the limit point ranges over all stationary points in a given compact set, there are still only finitely many possible final growth orders.

\lead{Curvature along the trajectory and geometric convergence.} Under the conditions of Theorem \ref{thm:convergence}, take the limit point $x_*$ as reference and compute $\kappa_i^+$ according to \eqref{eq:curvatures}. By Theorem \ref{thm:speed}, the trajectory converges geometrically if and only if $\sum_{i\ge k_0}\kappa_i^+<\infty$. The proof is given in Appendix \ref{app:timescales}.

\lead{Cumulative energy gap and dissipation time.} Under the conditions of Theorem \ref{thm:convergence}, take the small ball centered at $X_*$ from Theorem \ref{thm:finite}. If $n\ge k_0$ and the trajectory stays in this ball from time $n$ onward, then
\begin{equation}\label{eq:energytail}
 d_n^2\asymp\sum_{k\ge n}D_k=\sum_{j\ge n}(j-n+1)w_j .
\end{equation}
Each step decrease $w_j$ is counted once in each of $D_n,\ldots,D_j$. If $D_n>0$, weighting the step counts $j-n+1$ by $w_j/D_n$ and taking the average yields a mean of the same order as $\tau_n=d_n^2/D_n$.

\lead{Loss record.} In the power-law convergence case, for sufficiently large $n$ we also have
\begin{equation}\label{eq:lossrecord}
 L_{\lfloor n/2\rfloor}-L_n\asymp E_n,\qquad
 n(L_{\lfloor n/2\rfloor}-L_n)\asymp r_n^2\asymp\sum_{k\ge n}E_k .
\end{equation}
The loss difference above gives the order of the current function-value error. Multiplying it by $n$ and taking the square root gives the order of the distance from the parameters to the limit point, without knowing the limit point or the limiting function value. The proof is given in Appendix \ref{app:finalstage}.

\lead{Uniformity of the estimates.} Fix a common descent condition and, as appropriate, a compact set or a neighborhood of a stationary point and a comparison constant $B$. The estimates in Proposition \ref{prop:motion} through Proposition \ref{prop:scales} then hold uniformly over the family of trajectories. Equation \eqref{eq:energytail} also holds uniformly once the limit point and the small ball above are fixed. The asymptotic estimates in Theorem \ref{thm:convergence} and equation \eqref{eq:lossrecord} hold trajectory by trajectory, with comparison constants and starting times allowed to depend on the trajectory.

\subsection{Fixed-step gradient descent}

Keep $r_k$ and $E_k$ from Theorem \ref{thm:convergence}. When $x_k\ne x_*$, the unit vector $v_k=(x_k-x_*)/r_k$ pointing from the limit point $x_*$ to $x_k$ is called the unit secant.

S.~Chen et al.~\cite[Theorem 1]{Chen2026} considered the case where the Hessian matrix at the local minimum is positive definite and its largest and smallest eigenvalues are both simple. Under their conditions, if the step size is sufficiently small, then the unit secants converge for almost every initial value in the basin of attraction. B\'egout et al.~\cite[Theorem 4.4(iii)]{Begout2026}, under the conditions that the Hessian matrix is positive definite, its eigenvalues are distinct, and the step size is appropriate, characterized the limiting direction according to the local stable manifold containing the initial value.

Ordinary gradient descent in Example \ref{rem:methods} satisfies the interval descent condition when $\eta \bar{L}<2$. Restricting the step size to $\eta \bar{L}<1$, the gradients of two adjacent steps are related by a symmetric positive definite matrix. Using this property, even when the limit point is degenerate, one can determine the leading term of the decay and prove that the unit secants converge.

\pdfbookmark[3]{Proposition 2.10  Sharp asymptotics and limiting direction of fixed-step gradient descent}{result.gd}
\begin{proposition}[Sharp asymptotics and limiting direction of fixed-step gradient descent]\label{cor:gd}
Consider ordinary gradient descent with a fixed step size
\[
 x_{k+1}=x_k-\eta\nabla f(x_k),\qquad k\ge0,
\]
where $\eta>0$. Suppose $(x_k)$ has a cluster point in $\Omega$ and $\nabla f(x_0)\ne0$. Assume that each line segment from $x_k$ to $x_{k+1}$ lies in $\Omega$ and that the largest eigenvalue of $\nabla^2 f$ is bounded above by $\bar{L}\ge0$ on all these segments. If $\eta \bar{L}<1$, then $x_k\to x_*$ for some stationary point $x_*$ and $\nabla f(x_k)\ne0$ for every $k$.

\textbf{(1) Limiting direction and remaining path length.} The unit secants $v_k$ have finite total variation,
\begin{equation}\label{eq:secant}
 \sum_{k\ge0}\norm{v_{k+1}-v_k}<\infty,
\end{equation}
so $v_k$ converges. The remaining path length $\sum_{j\ge k}\norm{x_{j+1}-x_j}$ is asymptotically equivalent to $r_k$,
\begin{equation}\label{eq:path}
 \sum_{j\ge k}\norm{x_{j+1}-x_j}\sim r_k .
\end{equation}

\textbf{(2) Sharp asymptotics.} Exactly one of the following alternatives holds.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \textbf{Geometric convergence.} There exist a positive eigenvalue $\sigma$ of $H=\nabla^2f(x_*)$, a corresponding eigenvector $v\ne0$, and $b>0$ such that $\lambda=1-\eta\sigma\in(0,1)$ and
\begin{equation}\label{eq:gd-fast}
 x_k-x_*=\lambda^k(v+O(e^{-bk})),\qquad
 E_k=\frac12\sigma\norm{v}^2\lambda^{2k}(1+O(e^{-bk})).
\end{equation}
\item \textbf{Power-law convergence.} There exist $\ell\in\mathcal L_+(x_*)$ and $a>0$ such that
\begin{equation}\label{eq:gd-slow}
 E_k\sim a r_k^\ell,\qquad
 r_k^{2-\ell}\sim a\ell(\ell-2)\eta k .
\end{equation}
\end{enumerate}
\end{proposition}
The proof is in Appendix \ref{sec:gd}.

\section{Outline of the Proofs}\label{sec:outline}
\begingroup
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.1ex plus .25ex minus .1ex}{-.8em}{\normalfont\normalsize\bfseries}}
\makeatother

\subsection{Path length and energy}
By \eqref{eq:energybounds}, the interiors of the intervals $[\mathcal V_i-ch_i^2,\mathcal V_i]$ are pairwise disjoint. If $h_i>0$, integrating $1/(ch_i)$ over this interval gives exactly $h_i$. Introduce real variables $u,v$, and on each level set of the function $f(x)+u^2-v^2$ in a small ball select a point where the gradient norm is minimal. The length of the resulting curve controls the sum of the integrals, and hence controls the cumulative residual when the trajectory passes through the small ball multiple times.

If the diameter of the trajectory is much smaller than the maximum residual, the residuals of the steps are nearly equal, so the interval descent condition limits the number of steps. Thus, for a sufficiently long interval, taking a fixed multiple of the diameter as the radius of the ball yields Proposition \ref{prop:motion}. See Appendix \ref{app:path} for details.

\subsection{Order, step count, and decrease of stages}
In the direction of decreasing energy gap, the relative change of the radius near a stage boundary is much smaller than the relative decrease of the energy gap, so the ratio $A_i(e)=D_i/d_i^e$ can only decrease. The step-size bound then rules out crossing the boundary backward in a single step from far away, which gives the order of the stages. Summing according to the size of the ratio estimates the transition path length.

Within the same higher-order stage, take $i<j$, keep the numbering above, and write $A_t=A_t(e)$. By the step-size bound and Lemma \ref{lem:radial}, the per-step increment of $D_t^{-(e-2)/e}$ has a positive lower bound and controls the square of the corresponding increment of $d_t^{2-e}$. Summing and collecting endpoint terms gives \eqref{eq:uppersteps}. Dividing both sides by $D_i^{-(e-2)/e}\asymp\tau_i$ gives
\[
 \left(\frac{D_i}{D_j}\right)^{(e-2)/e}-1
 \asymp \frac{j-i}{\tau_i}+\abs{A_j-A_i},\qquad \tau_i=\frac{d_i^2}{D_i}.
\]
Adding one to both sides and using the boundedness of $A_t$ yields the step-count estimate of Theorem \ref{thm:finite}. Now consider the difference before adding one. When $D_j\ge D_i/2$, it is of the same order as the relative decrease $(D_i-D_j)/D_i$; otherwise the relative decrease already exceeds one half. This yields the formula in Proposition \ref{prop:drop} that estimates the decrease using the ratios at the two endpoints. When $j-i$ is much smaller than $\tau_i$, $\abs{A_j-A_i}$ may determine the order of the decrease. Splitting the gradient into radial and tangential components and summing step by step gives another estimate.

Estimate the step counts and cumulative energy gaps of the individual stages and transition segments separately, then combine them using the upper bound on the number of segments. Proposition \ref{prop:motion} controls the total path length, and segmenting by path length gives the global decomposition. See Appendices \ref{app:finite}, \ref{sec:finite} for details.

\subsection{Curvature and time scales}
By $\Pi H=0$ and the step-size bound, the single-step change of the threshold in \eqref{eq:T} is $O(d_i h_i^2)$. Near a stationary point, the energy decrease is enough to absorb this term. Combining this with the difference estimate for $Z_i$ yields \eqref{eq:dissipation} and \eqref{eq:speed-split}.

Set the component of the gradient on the orthogonal complement of the kernel to zero, solve for the corresponding variables, and substitute back into $f$ to obtain the reduced function $\phi$ on the kernel. After removing the two ends where the decrease is controlled by the positive or negative part of $T$, the remaining steps satisfy $\norm{\Pi g_i}\asymp h_i$. If the remaining interval is long enough, divide it into blocks and connect the projections of the block endpoints onto the kernel to obtain a polygonal line along which $\phi$ decreases continuously. Applying Lemma \ref{lem:arc-curvature} to the whole polygonal line, the cumulative negative curvature bounds the growth of the gradient norm, and the cumulative positive curvature bounds its shrinkage. When converting back to the curvature at the iterates, the cumulative residual bound ensures that the total error is bounded. This gives the two-step comparison \eqref{eq:pair}. Monotonicity of $T$ then allows us to eliminate the endpoint terms when comparing three steps.

Take an interval $[a,b]$ in a stage with $e>2$. Whenever $T_{i+1}^+>0$, \eqref{eq:dissipation} gives $\gamma w_i\le qT_i^+\lesssim q^{i-a}d_a^e$. Since $\norm{\Delta X_i}\lesssim\sqrt{w_i}$, this part of the path has length $O(d_a^{e/2})$, so along it $w_i\gtrsim d_a^{2e-2}$. Comparing the two bounds gives the logarithmic step-count estimate. The negative part is estimated in reverse from the right endpoint.

The first nonzero term in the Taylor expansion of $\phi-\phi(0)$ has degree $e_{\min}$. At radius $r$, the reduced Hessian is therefore $O(r^{e_{\min}-2})$. Over $O(r^{2-e_{\min}})$ steps the cumulative curvature stays bounded, giving \eqref{eq:duration}. When $e=e_{\min}$, the gradient bound also yields \eqref{eq:edge-drop}. For $e>e_{\min}$, we magnify a neighborhood of the projected curve from Lemma \ref{lem:arc} and choose initial points on a local invariant manifold of gradient descent. The resulting trajectories satisfy \eqref{eq:fast-drop}. See Appendix \ref{app:curvature} for details.

\subsection{Final stage and realizability}
Take any sufficiently small closed ball around a cluster point. By Lemma \ref{prop:path}, the total length of steps whose starting points lie in the ball is finite. Hence, late in the iteration, once the trajectory enters the concentric ball of half the radius, it cannot leave the original ball, so it converges to that cluster point. If the iteration does not become stationary after finitely many steps, the remaining path length is at least the current radius, so \eqref{eq:transition} rules out the possibility that all remaining points are transition points. The order of stages ensures that the growth order eventually becomes fixed. At higher orders, the estimates of Appendix \ref{app:dissipation} are then used to prove that the energy correction is negligible relative to the energy gap.

When $K=0$, select iterates along rays in directions of positive eigenvalues of the Hessian or along the curves given by Lemma \ref{lem:arc}. The limiting angle between the displacement and the negative gradient is less than a right angle, so after choosing the step size appropriately, these displacements can be realized by positive definite matrices with common spectral bounds. When $K>0$ is allowed, history variables can be used to realize order two at any stationary point. See Appendix \ref{sec:convergence} for details.

\subsection{Fixed-step gradient descent}
Averaging the Hessian along the update segment yields a matrix recursion for the gradient. In the geometrically convergent case, the asymptotic leading term is determined by the components of the gradient in the eigenspaces of the limit matrix $I-\eta\nabla^2 f(x_*)$. In the power-law convergent case, the piecewise cubic interpolation of the iterates satisfies the perturbation conditions of Choi and Hung~\cite[Section 7]{ChoiHung2024}. The asymptotic estimates of the interpolating curve and the finite arc length of its spherical projection yield the leading term of the iterates and the finite total variation of the unit secants. See Appendix \ref{sec:gd} for details.
\par\endgroup

\appendix
\linespread{1.02}\selectfont
\setlength{\abovedisplayskip}{8.7pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{8.7pt plus 2pt minus 4pt}
\numberwithin{equation}{section}

\section{Interval Descent Condition and Cumulative Path Length}\label{app:basic}

\subsection{Descent conditions for several classes of iteration methods}\label{app:methods}

\lead{Gradient method.} Keep the assumptions on update segments and the Hessian matrix from Example \ref{rem:methods}. By Taylor's formula,
\[
 f(x_{i+1})\le f(x_i)+\inner{g_i}{x_{i+1}-x_i}+\tfrac{\bar{L}}{2}\norm{x_{i+1}-x_i}^2 .
\]
For the variable-matrix gradient method, $x_{i+1}-x_i=-P_i g_i$, so $\norm{\Delta X_i}\le b\norm{g_i}$. Using $P_i^2\preceq bP_i$ and $P_i\succeq aI$ gives
\[
 L_i-L_{i+1}\ge (1-b\bar{L}/2)g_i^\top P_i g_i\ge a(1-b\bar{L}/2)\norm{g_i}^2 .
\]
Summing yields \eqref{eq:interval} for $K=0$. In particular, ordinary gradient descent takes $P_i=\eta I$ and only requires $\eta>0$ and $\eta \bar{L}<2$.

With bounded gradients, this estimate covers clipping the gradient norm at a fixed $\tau>0$ and uncentered RMSProp without momentum. Clipping multiplies $g_i$ by $\min(1,\tau/\norm{g_i})$, taken as one at zero. For each coordinate, RMSProp computes an exponential moving average $v$ of the squared gradient component, starting from zero, and divides the gradient component by $\sqrt v+\epsilon$, where $\epsilon>0$. For sufficiently small fixed positive step sizes both have common spectral bounds with $b\bar{L}<2$. Diagonal AdaGrad~\cite{Duchi2011} uses $v_{i,j}=\epsilon+\sum_{k=0}^i g_{k,j}^2$ and coordinate step sizes $\eta/\sqrt{v_{i,j}}$. If $\epsilon,\eta>0$, $\eta \bar{L}<2\sqrt\epsilon$ and the loss is bounded below, the Taylor estimate above gives $\sum_{i,j}g_{i,j}^2/\sqrt{v_{i,j}}<\infty$. The lower spectral bound follows from $\sqrt{v_{i,j}}-\sqrt{v_{i-1,j}}\le g_{i,j}^2/\sqrt{v_{i,j}}$, with $v_{-1,j}=\epsilon$. For a family of trajectories, assume a uniform bound on the gradients for the first two methods and on the gap between the initial loss and its lower bound for diagonal AdaGrad.

\lead{Gradient descent with relative error.} We write the update with relative error as one step of the variable-matrix gradient method.

Neymeyr~\cite[Lemma 2.3]{Neymeyr2001} proved that in preconditioned inverse iteration, the points reachable in one step form a closed ball in the norm induced by the positive definite matrix. Knyazev and Lashuk~\cite[Theorem 2.1 and the discussion following it]{Knyazev2007} characterized the cone of feasible directions when the condition number is bounded above, and explained its relation to the ball above. Below we prove directly that, given a gradient $g$ and spectral bounds for a symmetric matrix $P$, the set of all possible $Pg$ is exactly a closed Euclidean ball. This conclusion is also used in Appendix \ref{sec:realization}.

\begin{lemma}[Feasible displacements under matrix constraints]\label{lem:matrixball}
Let $0\le a\le b$, set $\gamma=(a+b)/2$ and $\rho=(b-a)/2$, and let $\mathbb B$ denote the closed unit ball in $\R^d$. For every $g\in\R^d$,
\begin{equation}\label{eq:matrixball}
 \{Pg:aI\preceq P=P^\top\preceq bI\}=\gamma g+\rho\norm{g}\mathbb B .
\end{equation}
\end{lemma}

\begin{proof}
The spectral bounds give $\norm{P-\gamma I}\le\rho$, so $Pg$ must lie in the ball on the right-hand side. Conversely, take any point $p$ in the ball and set $q=bg-p$. Expanding the ball constraint gives
\[
 \norm{q}^2\le(b-a)g^\top q .
\]
If $q=0$, take $P=bI$. Otherwise $g^\top q>0$, and one can take
\[
 P=bI-\frac{qq^\top}{g^\top q}.
\]
The subtracted matrix has the unique nonzero eigenvalue $\norm{q}^2/(g^\top q)\le b-a$, so $P$ satisfies the spectral bounds and $Pg=bg-q=p$.
\end{proof}

Take $a=\eta(1-\delta)$ and $b=\eta(1+\delta)$ in Lemma \ref{lem:matrixball}. Then $\gamma=\eta$ and $\rho=\eta\delta$, so
\[
 \norm{\eta(g_i+\xi_i)-\gamma g_i}\le \rho\norm{g_i}.
\]
Hence at each step there exists $P_i$ satisfying the above spectral bounds such that $\eta(g_i+\xi_i)=P_i g_i$. When $\eta(1+\delta)\bar{L}<2$, the estimate for the variable-matrix gradient method immediately gives \eqref{eq:interval}.

\lead{Heavy-ball method.} Suppose $\eta \bar{L}<2(1-\beta)$. Under the condition that the gradient is Lipschitz continuous, this step-size range is given by Ochs et al.~\cite[Algorithm 2, Remark 4, Proposition 4.7(a)]{Ochs2014}. Here we use an upper bound on the largest eigenvalue of the Hessian along the update segments. As described by Josz et al.~\cite[Section 3, Lemma 3.1 and the discussion preceding it]{JoszLaiLi2023}, the form of the following auxiliary energy originates from Zavriev and Kostyuk. Set
\[
 \mathcal{W}_i=L_i+\frac{\beta}{2\eta}\norm{s_i}^2 .
\]
Substituting $\eta g_i=\beta s_i-s_{i+1}$ into
$L_{i+1}-L_i\le\inner{g_i}{s_{i+1}}+\tfrac{\bar{L}}{2}\norm{s_{i+1}}^2$ and rearranging gives
\[
 \mathcal{W}_i-\mathcal{W}_{i+1}\ge
 \left(\frac{1-\beta}{\eta}-\frac{\bar{L}}{2}\right)\norm{s_{i+1}}^2
 +\frac{\beta}{2\eta}\norm{s_{i+1}-s_i}^2 .
\]
By the step-size condition, the coefficients of the two terms on the right-hand side are positive. By the update rule, $s_i$ and $g_i$ are fixed linear combinations of $s_{i+1}$ and $s_{i+1}-s_i$, so the right-hand side is at least $ch_i^2$, where $c>0$. Summing from $i$ to $j-1$ gives
\[
 c\sum_{k=i}^{j-1}h_k^2\le \mathcal{W}_i-\mathcal{W}_j
 \le L_i-L_j+\frac{\beta}{2\eta}h_i^2 .
\]
On the other hand, $\Delta X_i=(s_{i+1},s_{i+1}-s_i)$, and the update rule gives $\norm{\Delta X_i}\lesssim h_i$. This verifies \eqref{eq:interval}.

\subsection{Modified energy and single-step decrease}\label{sec:energyproof}

We first prove the basic estimate \eqref{eq:energybounds} for the modified energy. Expanding the recursion \eqref{eq:energy} layer by layer gives
\[
 \mathcal V_i=\min_{l\le t\le i}
 \left(L_t+Kh_t^2-c\sum_{k=t}^{i-1} h_k^2\right).
\]
Taking $t=i$ gives the upper bound $\mathcal V_i\le L_i+Kh_i^2$. For $t<i$, applying \eqref{eq:interval} on $[t,i]$ bounds the corresponding term below by $L_i-Kh_i^2$. The same lower bound is immediate for $t=i$.

By the recursion, the energy decrease is at least $ch_i^2$. If $X_i,X_{i+1}$ both lie in the given compact set, then \hypertarget{residual-bound}{$h_{i+1}\lesssim h_i$} and $\abs{L_{i+1}-L_i}\lesssim h_i^2$. When $h_i$ is sufficiently small, the entire update segment lies in a fixed compact set within the analytic domain, and these two estimates follow from the step-size bound and Taylor's formula. In the remaining cases, $h_i$ has a positive lower bound, so boundedness on the compact set applies directly. Combining this with the first inequality just proved gives
\[
 \mathcal V_i-\mathcal V_{i+1}
 \le L_i-L_{i+1}+K(h_i^2+h_{i+1}^2)\lesssim h_i^2 .
\]

\subsection{Cumulative residual and path length on a compact set}\label{app:path}

This section uses definable sets in the restricted analytic structure $\mathbb R_{\mathrm{an}}$\cite[Definition 6, Remark 5(ii)]{Bolte2007}. A product of finitely many bounded closed intervals is called a closed box. We start with polynomial equalities and inequalities and allow functions analytic on neighborhoods of closed boxes, restricted to the corresponding boxes. A set is definable if it can be obtained from these basic sets by finitely many unions, intersections, complements, and coordinate projections. Coordinate projection corresponds to taking existential quantifiers over the eliminated variables, and together with complementation it also handles universal quantifiers. A function whose graph is definable is called a definable function. For a family of functions, the graph is required to remain definable after the parameters are also treated as variables. If the graph of a function can be described using only polynomial equalities and inequalities through finitely many unions, intersections, and complements, the function is called semialgebraic.

As for path-length estimates for the gradient method, Bolte et al.~\cite[Theorem 38]{Bolte2010} discussed the relation between the gradient inequality of convex functions and upper bounds on path length, and Gupta et al.~\cite[Theorems 9, 15]{Gupta2021} controlled the total path length by the initial distance under corresponding geometric conditions. Josz~\cite[Proposition 8]{Josz2023} gave a finite-segment path-length upper bound for the gradient method on definable functions, and Josz, Lai, and Li~\cite[Lemma 2.2]{JoszLaiLi2023} gave a corresponding estimate for the momentum method on semialgebraic functions. The latter two results require the gradient to be locally Lipschitz continuous and impose restrictions on the region under consideration and the step size; the momentum method additionally requires the length of the initial displacement to be at most a constant multiple of the step size.

\begin{lemma}[Cumulative residual and path length on a compact set]\label{prop:path}
Fix a compact set $\mathcal K\subset\Omega\times\R^m$. Suppose the trajectory satisfies \eqref{eq:interval} on every subinterval of $[l,j]$. Then
\begin{equation}\label{eq:totalpath}
 \sum_{\substack{l\le i<j\\X_i\in\mathcal K}} h_i\le C_* .
\end{equation}
The constant $C_*$ depends only on $f$, $\mathcal K$, and the constants in \eqref{eq:interval}. By the step-size bound, the lengths of the displacements of all steps whose starting points lie in $\mathcal K$ sum to at most $CC_*$; if the entire trajectory segment lies in $\mathcal K$, this also bounds its total path length.
\end{lemma}

Below we use the same local estimate to prove \eqref{eq:totalpath} and Proposition \ref{prop:motion}. The method of integrating level by level goes back to Kurdyka~\cite[proof of Theorems 1, 2]{Kurdyka1998}. Bolte et al.~\cite[Theorem 18]{Bolte2010}, under semiconvexity, compactness, and related conditions, connected the integrability of the reciprocal of the minimal slope on level sets with length bounds for subgradient flows. D'Acunto and Kurdyka~\cite[Corollary 4.2, Theorem 6.1, Lemma 6.2]{DAcuntoKurdyka} used definable selection to prove length bounds for gradient trajectories of families of functions. For continuous gradient equations satisfying matrix condition-number constraints, Do et al.~\cite[Lemma 7.6]{Do2026} also estimated the total arc length of repeated passages of trajectories through a small ball.

In what follows we use univariate monotonicity, uniform finiteness, definable selection, and parameterized smooth cell decomposition in an o-minimal structure~\cite[Theorems 2.1, 2.9, 3.1, 6.6, 6.7]{Coste1999}. For a definable family of nonempty sets, definable selection means choosing one point from each set so that the chosen point is a definable function of the parameters. For a definable family of curves, the parameter domain of each member can be divided into finitely many points and intervals such that each coordinate is continuously differentiable and monotone on each interval, with a uniform upper bound on the number of pieces independent of the parameters. If the curve lies in a ball of radius $R$, the sum of the arc lengths over the intervals is $O(R)$, because the variation of each coordinate on each piece is at most $2R$.

\lead{Cumulative residual in a ball.} Fix $R_0>0$. For any $y\in\R^d$ and $0<R\le R_0$, let $\mathcal I$ be the set of step numbers $l\le i<j$ such that $X_i\in\mathcal K$ and $\norm{x_i-y}+h_i\le R$. We prove
\begin{equation}\label{eq:ball-residual}
 \sum_{i\in\mathcal I}h_i\lesssim R .
\end{equation}
The constants are independent of $y,R$ and the trajectory. Cover the projection of $\mathcal K$ onto the parameter space by finitely many closed boxes in the analytic domain, and denote their union by $P$. Set
\[
 G(x,u,v)=f(x)+u^2-v^2,\quad
 Q=\{(x,u,v):x\in P,\ \norm{(x-y,u,v)}\le(1+\sqrt{K+c})R\}.
\]
For $t\in G(Q)$, on the level set $G=t$ inside $Q$, take a point $\zeta(t)$ where $\norm{\nabla G}$ is minimal. Analytic functions on closed boxes are definable, so definable selection can be performed with $y,R$ as parameters. On each smooth piece, $G(\zeta(t))=t$ gives $1\le\norm{\nabla G(\zeta(t))}\norm{\zeta'(t)}$. Therefore
\[
 \int_{G(Q)}\frac{\dd t}{\norm{\nabla G(\zeta(t))}}
 \le\sum_{\text{smooth pieces}}\int\norm{\zeta'(t)}\dd t\lesssim R .
\]
Values at finitely many break points do not affect the integral.

For $i\in\mathcal I$ with $h_i>0$, take $J_i=[\mathcal V_i-ch_i^2,\mathcal V_i]$. These intervals are contained in the respective $[\mathcal V_{i+1},\mathcal V_i]$ and have pairwise disjoint interiors. By \eqref{eq:energybounds}, for $t\in J_i$ we have $\abs{t-L_i}\le(K+c)h_i^2$. Choose $u,v$ such that $u^2-v^2=t-L_i$ and $uv=0$; then $(x_i,u,v)\in Q$, its $G$-value is $t$, and its gradient norm is $O(h_i)$. Therefore
\[
 c\sum_{i\in\mathcal I}h_i
 =\sum_{\substack{i\in\mathcal I\\h_i>0}}\int_{J_i}\frac{\dd t}{h_i}
 \lesssim\int_{G(Q)}\frac{\dd t}{\norm{\nabla G(\zeta(t))}}\lesssim R .
\]
This proves \eqref{eq:ball-residual}. The estimate uses only the location of the starting point of each step. To obtain Lemma~\ref{prop:path}, fix $y$ and apply the estimate with $R=R_0$, choosing $R_0$ large enough that $\norm{x_i-y}+h_i\le R_0$ whenever $X_i\in\mathcal K$. Such a choice is possible by compactness.\qed

\begin{proof}[Proof of Proposition \ref{prop:motion}]
Let $\delta$ be the diameter of $X_a,\ldots,X_b$, and let $h_{\max}=\max_{a\le i\le b}h_i$. Choose a positive integer $J$ such that $cJ/4>2K$. If $b-a<J$, the total path length is at most $J\delta$. Assume below that $b-a\ge J$.

We first prove $h_{\max}\lesssim\delta$. By compactness, there exists a constant $M>0$ such that
\[
 h_{\max}-h_i\le M\delta\quad(a\le i\le b),\qquad
 L_a-L_b\le h_{\max}\delta+M\delta^2 .
\]
When $\delta$ is sufficiently small, the two inequalities follow respectively from the local Lipschitz property of the residual and the Taylor expansion of $f$ at $x_a$. For the remaining $\delta$, increasing $M$ suffices by boundedness of the residual and function values on the compact set.

If $h_{\max}>2M\delta$, then every $h_i$ is at least $h_{\max}/2$. Applying \eqref{eq:interval} to the whole interval gives
\[
 \frac{cJ}{4}h_{\max}^2\le L_a-L_b+K(h_a^2+h_b^2)
 \le h_{\max}\delta+M\delta^2+2Kh_{\max}^2 .
\]
Since $cJ/4>2K$ and $M\delta<h_{\max}/2$, rearranging gives $h_{\max}\lesssim\delta$.

If $\delta>0$, then $\norm{x_i-x_a}+h_i\le\delta+h_{\max}\lesssim\delta$. Taking $y=x_a$ in \eqref{eq:ball-residual} and a sufficiently large fixed multiple of $\delta$ as $R$, its upper bound can be determined in advance from the compact set and the estimates above. By the step-size bound,
\[
 \sum_{i=a}^{b-1}\norm{\Delta X_i}\le C\sum_{i=a}^{b-1}h_i\lesssim R\lesssim\delta .
\]
If $\delta=0$, the total path length is zero. The reverse estimate follows from the triangle inequality.
\end{proof}

\subsection{Interval descent condition for Adam and AdamW}\label{app:adaptive}

Barakat and Bianchi~\cite[equation (2), Lemma 1, Theorem 10, Corollary 12]{Barakat2020} established energy descent estimates for adaptive momentum iterations without bias correction and gave upper bounds on the convergence rate of function values under the Kurdyka--\L{}ojasiewicz condition. For Adam with bias correction, Dereich, Jentzen, and Riekert~\cite[Proposition 4.9, Corollary 4.11]{Dereich2025} gave local geometric convergence estimates under the conditions that the Hessian at the local minimum is positive definite and the parameters satisfy specific conditions. We verify the interval descent condition for Adam and AdamW as defined in Example \ref{rem:methods}.

\lead{Update formulas.} Let $\theta_k\in\R^n$ denote the parameters at the start of step $k$, where $n\ge1$ is the parameter dimension. Let $p_k=\nabla F(\theta_k)$ denote the exact gradient of the data loss and $t_k$ the learning rate. For any sequence $(y_k)$, write $\Delta y_k=y_{k+1}-y_k$. Absolute values, squares, square roots, and quotients of vectors are computed coordinatewise. Fix the moment decay coefficients $0\le\beta_1,\beta_2<1$, the constant $\epsilon>0$ in the denominator, and the weight decay coefficient $\lambda\ge0$. Let $m_k,v_k$ denote the bias-corrected first and second moments, with $m_0=v_0=0$. Divide the original recursions for the two moments by the bias-correction factors $1-\beta_a^{k+1}$ ($a=1,2$), respectively. Setting $b_{a,k}=(\beta_a-\beta_a^{k+1})/(1-\beta_a^{k+1})$, the update formulas are
\[
 \begin{aligned}
 m_{k+1}&=b_{1,k}m_k+(1-b_{1,k})p_k,&
 v_{k+1}&=b_{2,k}v_k+(1-b_{2,k})p_k^2,\\
 \zeta_k&=\frac{m_{k+1}}{\sqrt{v_{k+1}}+\epsilon}+\lambda\theta_k,&
 \theta_{k+1}&=\theta_k-t_k \zeta_k .
 \end{aligned}
\]
Both moments of all coordinates are updated at every step, even when $t_k=0$. Taking $\lambda=0$ gives Adam. Taking $\lambda>0$ gives AdamW, which applies decay to the parameters before the update; the notation agrees with the update convention of Su et al.~\cite[Algorithm 1]{SuChenLiu2026}.

For Adam, let $Q$ be the closed ball given in Example \ref{rem:methods}. For AdamW, take
\[
 R_0>\max\{\sup_{\theta_0}\norm{\theta_0}_\infty,1/\lambda\},\qquad Q=[-R_0,R_0]^n ,
\]
where the supremum ranges over the given set of initial values and $\norm{\cdot}_\infty$ denotes the maximum of the absolute values of the coordinates. Suppose $F$ is real-analytic in a neighborhood of $Q$; then $\nabla F$ is Lipschitz continuous on $Q$, with a Lipschitz constant that can be taken as an upper bound for $\norm{\nabla^2 F}$ on $Q$. Below we choose $\bar{t}>0$ based only on $F,Q$ and the algorithm parameters above, so that the estimates hold uniformly for all admissible trajectories with $0\le t_k\le \bar{t}$.

\lead{Errors of the moments and parameter range.} Let $\varphi(y)=y/(\abs{y}+\epsilon)$ and $P(\theta)=\varphi(\nabla F(\theta))+\lambda\theta$. Repeatedly updating the two moments at a fixed $\theta$ makes the update direction $\zeta$ tend to $P(\theta)$. Use the difference between the first moment and $p_k$ and the difference between the square root of the second moment and $\abs{p_k}$ to form the history variable $s_k$. Let $B_k,\widehat B_k$ denote the error norms before and after the moment update, i.e.,
\[
 s_k=(m_k-p_k,\sqrt{v_k}-\abs{p_k}),\quad B_k=\norm{s_k},\qquad
 \widehat B_k=\norm{(m_{k+1}-p_k,\sqrt{v_{k+1}}-\abs{p_k})}.
\]
Since $0\le b_{a,k}\le\beta_a$ and $b_{a,0}=0$, we have $\widehat B_0=0$ and
$\widehat B_k\le q B_k$, where $q=\max\{\beta_1,\sqrt{\beta_2}\}<1$. The estimate for the first moment follows directly from the recursion. For the second moment, applying coordinatewise the reverse triangle inequality for two-dimensional vectors gives
\[
 \left|\sqrt{b r^2+(1-b)a^2}-a\right|
 \le\sqrt b\,\abs{r-a},\qquad r,a\ge0,\quad 0\le b\le1 .
\]
As long as $\theta_0,\ldots,\theta_k$ all lie in $Q$, both moments remain bounded by the convex-combination recursion. Since the denominator is at least $\epsilon$ and the gradient is Lipschitz,
\[
 \norm{\zeta_k-P(\theta_k)}\lesssim\widehat B_k,\qquad
 B_{j+1}\le\widehat B_j+C_1\norm{\Delta\theta_j}\quad(0\le j<k).
\]

For AdamW, these estimates ensure that the next step also stays in $Q$. Indeed, boundedness of $\zeta_j$ implies $\norm{\Delta\theta_j}\lesssim \bar{t}$. Combining the inequality above with $\widehat B_{j+1}\le qB_{j+1}$ and iterating from $\widehat B_0=0$ gives $\widehat B_k\lesssim \bar{t}$. Since $\norm{\varphi(p_k)}_\infty\le1$, we have $\norm{\zeta_k-\lambda\theta_k}_\infty\le1+C_2\bar{t}$. Choose $\bar{t}$ so that $\lambda \bar{t}\le1$ and $1+C_2\bar{t}\le\lambda R_0$; then
\[
 \norm{\theta_{k+1}}_\infty\le(1-\lambda t_k)R_0+t_k(1+C_2\bar{t})\le R_0 .
\]
By induction, all parameters remain in $Q$. For Adam, the assumption already guarantees that the parameters stay in $Q$.

\lead{Choice of a real-analytic objective.} When $\lambda=0$, take $x=\theta$ and $f=F$. When $\lambda>0$, Su et al.~\cite[Theorem 3.1]{SuChenLiu2026} proved that $P(\theta)=0$ is equivalent to $\theta$ being a stationary point of the following regularized objective:
\[
 \Phi_\lambda(\theta)=F(\theta)+\sum_j R(\abs{\theta_j}),\quad
 R(u)=\frac{\epsilon}{\lambda}\bigl[-\log(1-\lambda u)-\lambda u\bigr],
 \qquad \lambda\norm{\theta}_\infty<1 .
\]
The same logarithmic regularization term also appears in the analysis of Lion-K by L.~Chen et al.~\cite[Appendix A]{Lion2023}. Because the expansion of $R(\abs{t})$ contains a term proportional to $\abs{t}^3$, $\Phi_\lambda$ is not real-analytic at coordinates equal to zero. Moreover, initial values may lie outside the domain of the logarithmic term.

Write $M_F=\max_{\theta\in Q}\norm{\nabla F(\theta)}_\infty$. Choose $G>M_F$ and set
\[
 b=\frac{G}{\lambda(G+\epsilon)},\qquad
 a(u)=\frac{\epsilon\lambda}{1-\lambda u},\qquad
 u_j(\theta)=\min\{\abs{\theta_j},b\},\qquad x=(\theta,u(\theta)).
\]
Treating $\theta,u$ as independent variables, define
\[
 f(\theta,u)=F(\theta)+\sum_j\left[R(u_j)+
                      \tfrac12 a(u_j)(\theta_j^2-u_j^2)\right].
\]
Since $b<1/\lambda$, $f$ is real-analytic in a neighborhood of $Q\times[0,b]^n$. The map $\theta\mapsto x$ is Lipschitz. Let $p=\nabla F(\theta)$. Since $R'(u)=ua(u)$,
\[
 \partial_{\theta_j}f=p_j+a(u_j)\theta_j,\qquad
 \partial_{u_j}f=\tfrac12 a'(u_j)(\theta_j^2-u_j^2).
\]
Along the trajectory we have $\inner{\nabla_u f(x_k)}{\Delta u_k}\le0$. Indeed, if an auxiliary partial derivative is nonzero, then it is positive and the corresponding $u_j$ has already reached the upper bound $b$.

Set $U(\theta)=\norm{\nabla f(x)}$. Both methods satisfy
\[
 \inner{\nabla_\theta f(x)}{P(\theta)}\gtrsim U(\theta)^2,\qquad
 \norm{P(\theta)}\lesssim U(\theta).
\]
For Adam, this follows from $\varphi(0)=0$ and from positive uniform upper and lower bounds on $\varphi'$ over bounded intervals. For AdamW, if $\abs{\theta_j}\le b$, then $\partial_{u_j}f=0$ and $\varphi(-a(u_j)\theta_j)=-\lambda\theta_j$. By the mean value theorem, $P_j$ equals $\partial_{\theta_j}f$ multiplied by a factor with uniform positive upper and lower bounds.

If $\abs{\theta_j}>b$, then $a(b)b=G$, $\lambda b=\varphi(G)$ and $\abs{p_j}\le M_F$ imply that $\partial_{\theta_j}f$ and $P_j$ have the same sign as $\theta_j$. Their absolute values are bounded below by $G-M_F>0$ and $\varphi(G)-\varphi(M_F)>0$, respectively. Since the partial derivatives are bounded, their product also controls $(\partial_{u_j}f)^2$ in this case. Summing coordinatewise gives the required estimate.

\lead{Decrease of the auxiliary energy.} Take the joint state $X_k=(x_k,s_k)$ and set $U_k=U(\theta_k)$; then $h_k^2=U_k^2+B_k^2$. Fix $\max\{\beta_1^2,\beta_2\}<\rho<1$. By the moment error estimates,
\[
 B_{k+1}^2\le\rho B_k^2+C_3\norm{\Delta\theta_k}^2,\qquad
 \norm{\Delta\theta_k+t_kP(\theta_k)}\lesssim t_k B_k .
\]
Hence $\norm{\Delta\theta_k}\lesssim t_k h_k$, and the step-size bound follows from $\norm{\Delta x_k}\le\sqrt2\norm{\Delta\theta_k}$ and $\norm{\Delta s_k}\le B_k+B_{k+1}$. Apply Taylor's formula to $L_k=f(x_k)$ and use the estimate for $P$ above to control the first-order term. For AdamW, the first-order term $\inner{\nabla_u f(x_k)}{\Delta u_k}$ of the auxiliary variable is nonpositive. Therefore
\[
 L_{k+1}-L_k\le -c_0t_k U_k^2+C_0t_k B_k^2+C_4\norm{\Delta\theta_k}^2,\qquad c_0>0 .
\]
Choose $A>0$ such that $A(1-\rho)>2C_0+1$, and set $\mathcal{W}_k=L_k+A\bar{t}B_k^2$. Combining the difference estimates for $L_k$ and $A\bar{t}B_k^2$, the error produced by the displacement is at most
\[
 (C_4+A\bar{t}C_3)\norm{\Delta\theta_k}^2\lesssim \bar{t}(t_k U_k^2+\bar{t}B_k^2).
\]
Since $t_k\le \bar{t}$, decreasing $\bar{t}$ further gives
\[
 \mathcal{W}_k-\mathcal{W}_{k+1}\gtrsim t_k U_k^2+\bar{t}B_k^2=:J_k .
\]

\lead{Using the lower bound on sums of learning rates.} Once $\bar{t}$ is chosen, fix a positive integer $N$ and a constant $\sigma>0$. Suppose every block $I=[i,i+N)$ of $N$ consecutive steps satisfies $\sum_{k\in I}t_k\ge\sigma$. Pick $l\in I$ such that $t_l\ge\sigma/N$. By the Lipschitz property of $U$ and the Cauchy inequality, for every $k\in I$ we have
\[
 U_k^2\lesssim U_l^2+N\sum_{j\in I}\norm{\Delta\theta_j}^2
       \lesssim (N/\sigma+N\bar{t})\sum_{j\in I}J_j .
\]
Using $\bar{t}B_k^2\le J_k$ in addition gives $\sum_{k\in I}h_k^2\lesssim \mathcal{W}_i-\mathcal{W}_{i+N}$, where the constants may depend on $\bar{t},N,\sigma$.

Partition an arbitrary interval $[i,j)$ from the right into blocks of $N$ steps, leaving fewer than $N$ steps at the left end. By the step-size bound and the Lipschitz property of $\nabla f$, $h_{k+1}\lesssim h_k$, so the sum of squared residuals in the remaining part is at most a constant multiple of $h_i^2$. Using monotonicity of $\mathcal{W}_k$ and $B_i^2\le h_i^2$, we obtain
\[
 \sum_{k=i}^{j-1}h_k^2\le C_5(\mathcal{W}_i-\mathcal{W}_j)+C_6 h_i^2
 \le C_5(L_i-L_j)+(C_5A\bar{t}+C_6)h_i^2 .
\]
This proves \eqref{eq:interval}, and the descent constants are uniform for the whole family of trajectories.

\lead{Conclusions for the original parameters.} The joint state lies in a common compact set, so Theorem \ref{thm:finite} applies, with the modified energy defined recursively by \eqref{eq:energy}. The $\mathcal{W}_k$ above is used only to verify the interval descent condition. By Theorem \ref{thm:convergence}, every infinite trajectory converges and $\nabla f(x_*)=0$. Let $\theta_*$ be the limit of the original parameters $\theta_k$. For AdamW, every coordinate satisfies $\abs{\theta_{*,j}}<b$, since otherwise $\partial_{\theta_j}f(x_*)\ne0$. Hence $\nabla\Phi_\lambda(\theta_*)=0$, and $f(x_k)=\Phi_\lambda(\theta_k)$ from some step onward. Moreover, since
\[
 \norm{\theta_k-\theta_*}\le\norm{x_k-x_*}\le\sqrt2\,\norm{\theta_k-\theta_*},
\]
the distance from the original parameters to the limit point also satisfies the same convergence-rate estimates. In the power-law case, the objective-value difference estimated by \eqref{eq:slow} is $F(\theta_k)-F(\theta_*)$ for Adam and $\Phi_\lambda(\theta_k)-\Phi_\lambda(\theta_*)$ for AdamW.

\subsection{Muon and block updates}\label{app:muon}

\lead{Matrix update.} Let $\Theta_k$ be a matrix block of $\theta_k$. Write $G_k=\nabla_{\Theta} F(\theta_k)$ and use the Frobenius inner product and norm. Fix $0\le\beta<1$, $0\le\nu\le1$, $\epsilon,\gamma>0$ and $\lambda\ge0$. Starting from $M_0=0$, define the update~\cite{MuonUpdates} by
\[
 \begin{gathered}
 M_{k+1}=\beta M_k+(1-\beta)G_k,\quad Y_k=(1-\nu)G_k+\nu M_{k+1},\\
 \Theta_{k+1}=\Theta_k-t_k\bigl(\gamma T(Y_k)+\lambda \Theta_k\bigr).
 \end{gathered}
\]
The choices $\nu=1$ and $\nu=\beta$ give ordinary momentum and the Nesterov variant, respectively. Let
\[
 p(t)=3.4445t-4.7750t^3+2.0315t^5,\qquad q=p^{\circ5},\qquad
 T(G)=Q\bigl(G/\max\{\epsilon,\norm G_F\}\bigr),
\]
where $Q$ replaces each singular value $\sigma$ by $q(\sigma)$ and preserves the singular vectors. Equivalently, perform five Newton--Schulz steps, each replacing $A$ by $3.4445A-4.7750AA^\top A+2.0315(AA^\top)^2A$. The normalization is Lipschitz with image in the unit ball, so $T$ is Lipschitz.

Without decay one may also use the denominator $\epsilon+\norm G_F$. Either choice allows any fixed number of iterations $n\ge1$. Indeed, $p(t)/t$ extends to a strictly positive function, so the corresponding quotient for any fixed iterate has positive upper and lower bounds on $[0,1]$. Thus $\inner G{T(G)}\gtrsim\norm G_F^2$ and $\norm{T(G)}_F\lesssim\norm G_F$ on bounded gradient sets. For gradient convergence at constant step size without decay see Li and Tan~\cite[Theorem 4.2]{LiTanMuon}. Wang et al.~\cite[Section 3]{WangMuon} interpret weight decay using a time-dependent regularizer and point out that $q$ is nonmonotone. We construct a fixed regularizer in the region of Example \ref{rem:methods}.

\lead{Objective with weight decay.} Suppose $\lambda>0$ and use the denominator $\max\{\epsilon,\norm G_F\}$ and five Newton--Schulz iterations. Let $a<b$ be the positive roots of $p'$ and set $\rho_p=p(b)$. The sign of the derivative and direct substitution give
\[
 0<a<\rho_p<1<b<p(a),\qquad p(p(a))<p(a),\qquad
 p(t)>t\quad(0<t\le a).
\]
Hence $p([a,p(a)])\subset[\rho_p,p(a)]$. Starting at $t\in[0,1]$, if the input to any step reaches or exceeds $a$, the final output is at least $\rho_p$. Otherwise all steps use the increasing branch. Thus $q(t)\ge\rho_p t$, and $q'(t)>0$ whenever $q(t)<\rho_p$. The odd analytic inverse branch $r$ of $q$ through zero is defined on $(-\rho_p,\rho_p)$. For each $0\le u<\rho_p$,
\[
 (s-z)(q(s)-q(z))\gtrsim(s-z)^2
 \qquad(\abs s\le1,\ z=r(y),\ \abs y\le u).
\]
Indeed, $z$ is the unique solution of $q(s)=y$ in this interval, and the secant slope extends across $s=z$ to a strictly positive continuous function on a compact set.

Write $Z=-(\lambda/\gamma)\Theta$ and choose $u<\rho_p$ with $\norm Z_F\le u$. Apply $r$ to the singular values of $Z$ to obtain $B$. Then $Q(B)=Z$ and $\norm B_F\le u/\rho_p<1$. For every $\norm A_F\le1$,
\[
 \inner{A-B}{Q(A)-Z}\gtrsim\norm{A-B}_F^2 .
\]
To see this, write $S(A)=\left(\begin{smallmatrix}0&A\\A^\top&0\end{smallmatrix}\right)$, so $q(S(A))=S(Q(A))$. Apply the scalar inequality to each pair of eigenvalues of $S(A)$ and $S(B)$, weighting by the squared inner products of the respective orthonormal eigenvectors. Each row and column of weights sums to one. Expand the sum and divide by two.

Add to the objective the term
\[
 R(\Theta)=\epsilon\sum_j\int_0^{\sigma_j(\Theta)}r(\lambda t/\gamma)\dd t
     =\frac{\epsilon\gamma}{\lambda}\bigl(\inner{Z}{B}-\Psi(B)\bigr),\quad
 \Psi(A)=\tfrac12\operatorname{tr} h(S(A)).
\]
Here $h(t)=\int_0^t q(s)\dd s$. The second equality follows by integration of the inverse function. Differentiating the polynomial term by term and using cyclicity of the trace gives $\nabla\Psi=Q$. The matrix inequality implies that $DQ(B)$ is positive definite. The real-analytic implicit function theorem and uniqueness in the unit ball give analytic dependence of $B$ on $Z$. Since $\nabla\Psi(B)=Z$, the two terms in $\dd B$ cancel, giving $\nabla R(\Theta)=-\epsilon B$. This also covers repeated and zero singular values.

Put $d=\max\{\epsilon,\norm G_F\}$, $A=G/d$, $D=G+\nabla R(\Theta)$ and $P=\gamma T(G)+\lambda \Theta$. When $d>\epsilon$, $\norm A_F=1$, so $\inner A{Q(A)-Z}\ge\rho_p-u$. Splitting $D=\epsilon(A-B)+(d-\epsilon)A$ gives
\[
 \gamma^{-1}\inner{D}{P}\gtrsim\epsilon\norm{A-B}_F^2+(d-\epsilon)(\rho_p-u)
 \gtrsim\norm D_F^2 .
\]
The last step uses boundedness of $d$. Also $T(\epsilon B)=Z$, so the Lipschitz bound gives $\norm P_F\lesssim\norm D_F$.

\lead{Blocks of a common loss.} Fix finitely many blocks and their algorithm parameters. Each block updates its history at every step, even at zero learning rate. The rates $t_{j,k}$ satisfy the Adam conditions of Example \ref{rem:methods} separately for each block, with common $\bar{t},N,\sigma$. Form $f$ by adding to $F$ the terms $R$ for matrix blocks with decay and the auxiliary terms of Appendix \ref{app:adaptive} for AdamW coordinates, using gradient bounds on the given compact set to choose the cutoffs. Let $U_{j,k}$ be the norm of the objective gradient in block $j$ including its auxiliary variables. Take $M_k-G_k$ as the Muon history and retain the histories of Appendix \ref{app:adaptive} for the other blocks. Write $B_k$ for the norm of the combined history. Since $Y_k-G_k=\nu\beta(M_k-G_k)$, the actual direction differs from $P$ by $O(B_k)$. The history errors contract at fixed gradient. Passing to the next gradient adds $O(\norm{\Delta\theta_k})$, using the displacement of all parameters.

Let $I_k=\sum_j t_{j,k}U_{j,k}^2$ and let $\bar{t}$ bound all learning rates. The block direction estimates and a single Taylor expansion of $f$ give, for some $\rho<1$ and $c_0>0$,
\[
 \begin{aligned}
 B_{k+1}^2&\le\rho B_k^2+C\norm{\Delta\theta_k}^2,\qquad
 \norm{\Delta\theta_k}^2\lesssim \bar{t}(I_k+\bar{t}B_k^2),\\
 f(x_{k+1})-f(x_k)&\le-c_0I_k+C\bar{t}B_k^2+C\norm{\Delta\theta_k}^2 .
 \end{aligned}
\]
Young's inequality controls the history errors. The quadratic remainder includes all cross terms. As in Appendix \ref{app:adaptive}, choose $A_0$ large and then reduce $\bar{t}$. The single-step decrease of $f(x_k)+A_0\bar{t}B_k^2$ controls $I_k+\bar{t}B_k^2$. The step-size bound follows as before. For fixed block parameters, compact set and common margin $u<\rho_p$, we can choose $\bar{t}$ before fixing $N$ and $\sigma$. In each window of $N$ steps choose $l_j$ separately for each block so that $t_{j,l_j}\ge\sigma/N$. Since $U_j$ is Lipschitz in all parameters, every $k$ in the window satisfies
\[
 U_{j,k}^2\lesssim (N/\sigma)t_{j,l_j}U_{j,l_j}^2+N\sum_{i\text{ in the window}}\norm{\Delta\theta_i}^2 .
\]
Sum over the blocks and the steps in each window, then handle the incomplete window at the left endpoint as in Appendix \ref{app:adaptive} to obtain \eqref{eq:interval}. Apply Theorem \ref{thm:convergence} to $f$ on the enlarged space including the auxiliary coordinates, and then use the argument for the original parameters in Appendix \ref{app:adaptive} to conclude that the original parameters converge to a stationary point of the regularized objective. This objective is the sum of $F$, the terms $R$ for Muon blocks with weight decay, and the logarithmic penalties for AdamW blocks. The same rate estimates hold for the distance of the original parameters to their limit and, in the power-law case, for the gap in the regularized objective.

\lead{Preconditioned momentum with common spectral bounds.} Without decay, the same estimates apply if $T(Y_k)$ is replaced by $P_kY_k$ for self-adjoint operators with common positive spectral bounds. Use $P_kG_k$ as the comparison direction. Taking $P_k=I$ and $\nu=\beta$ gives the Nesterov variant with fixed coefficients. For $\nu=\gamma=1$, let $v_k$ be the coordinatewise exponential moving average of squared gradients, initialized at zero with fixed decay coefficient in $[0,1)$. Taking diagonal entries $(\epsilon+\max_{i\le k}v_{i+1})^{-1/2}$, computed coordinatewise, gives AMSGrad without bias correction~\cite{Reddi2018}. Bounded gradients give the spectral bounds. Only the first-moment error enters the history here.

\section{Characteristic Orders and Radial Estimates}\label{app:finite}

\subsection{Curves corresponding to characteristic orders}\label{app:arc}

The curves below are used both to prove the lower bounds on characteristic orders in Lemma \ref{lem:orders} and to construct iterations in Appendix \ref{sec:realization}.

\begin{lemma}[Curves corresponding to characteristic orders]\label{lem:arc}
Let $x_*$ be a stationary point of the real-analytic function $f$ and $\ell\in\mathcal L_+(x_*)$, and set $G(y)=f(x_*+y)-f(x_*)$. There exist $r_0>0$ and a continuously differentiable curve $\Gamma:(0,r_0)\to\R^d$ such that $\norm{\Gamma(r)}=r$ and, as $r\downarrow0$,
\[
 \frac{\Gamma(r)}r\to n,\qquad \Gamma'(r)\to n,\qquad
 \frac{G(\Gamma(r))}{r^\ell}\to A,\qquad
 \frac{\nabla G(\Gamma(r))}{r^{\ell-1}}\to Mv .
\]
Here $A,M>0$, $n,v$ are unit vectors, and $n^\top v=\ell A/M>0$. If $\ell\in\mathcal L_-(x_*)$, the same conclusion holds after replacing $G$ by $-G$.
\end{lemma}

\begin{proof}
It suffices to prove the positive-side conclusion; the negative-side case follows by applying the same argument to $-f$. Take the sequence of points in \eqref{eq:char} and set $r=\norm{y}$. By Henry and Parusi\'nski~\cite[Proposition 2.1]{Henry2004} and KMP~\cite[Proposition 4.2, equation (4.5)]{KMP2000}, along this sequence we have $G\asymp r^\ell$. Since the radial ratio tends to $\ell>0$ and $r\norm{\nabla G}/G$ is bounded, we also have $\norm{\nabla G}\asymp r^{\ell-1}$. Pass to a subsequence so that
\[
 \left(y,\frac{G(y)}{r^\ell},\frac{\nabla G(y)}{r^{\ell-1}},\frac y r\right)
 \longrightarrow(0,A,Mv,n),
\]
where $A,M>0$ and $n,v$ are unit vectors.

Let $y$ range over a punctured small ball around the origin, and consider the set of values of the above quadruple. By KMP~\cite[Proposition 4.2]{KMP2000}, $\ell$ is rational, and introducing a positive integer root of the radius eliminates fractional powers. By the real-analytic curve selection lemma~\cite[Lemma 2.2]{Gwozdziewicz1999}, one can approach the same limit point along an analytic curve in the set. Take the first component of the curve and write it as $y=\Gamma(r)$, parameterized by the radius. The limits of the other three components are $A,Mv,n$, respectively.

Let $t$ be the analytic parameter of the original curve, with $t\downarrow0$. Write the radius as $r=t^q a(t)$, where $q$ is a positive integer and $a$ is analytic with $a(0)>0$. By the analytic inverse function theorem, $t$ is an analytic function of $r^{1/q}$. Hence $\Gamma(r)$ can be expanded as a convergent power series in $r^{1/q}$. From $\Gamma(r)/r\to n$, the first term is $rn$, and term-by-term differentiation gives $\Gamma'(r)\to n$. From the limit of the radial ratio along the chosen sequence in \eqref{eq:char}, we obtain
\[
 \ell=\frac{M}{A}n^\top v,\qquad n^\top v=\frac{\ell A}{M}>0 .\qedhere
\]
\end{proof}

\subsection{Finiteness and range of characteristic orders}\label{app:orders}

\begin{proof}[Proof of Lemma \ref{lem:orders}]
\lead{Finiteness on a compact set.} KMP~\cite[Proposition 4.2]{KMP2000} proved the finiteness and rationality of characteristic orders at a fixed stationary point. A compact set may contain infinitely many stationary points. Following the method used in the proof of that proposition to handle parameter families, we also treat the stationary point $x_*$ as a parameter. First let $x_*$ range over the stationary points in a closed box in the analytic domain. Set
\[
 G(y)=f(x_*+y)-f(x_*).
\]
Let $r=\norm{y}$. By definition \eqref{eq:char}, for $\ell>2$, we have $\ell\in\mathcal L_+(x_*)$ if and only if there exists a constant $B$ such that for every $\eps>0$ there is a point $y$ satisfying
\[
 0<r<\eps,\qquad G(y)>0,\qquad
 r\norm{\nabla G(y)}\le B G(y),\qquad
 \abs{y^\top\nabla G(y)-\ell G(y)}<\eps G(y).
\]
Restrict $y$ to a fixed small ball so that $x_*+y$ lies in a slightly larger closed box inside the analytic domain. Then the conditions above involve only analytic functions on closed boxes and their derivatives, algebraic operations, inequalities, and quantifiers.

By the definability discussed in Appendix \ref{app:path}, allowing $x_*$ to range over the stationary points in the closed box, the resulting values of $\ell$ form a definable subset of the real line. Such a set is a finite union of points and intervals.

Since every $\ell$ is rational, this set contains no interval of positive length and is therefore finite. Applying the same argument to $-G$ and covering $K_0$ with finitely many closed boxes yields the required finiteness.

\lead{Lower bounds on characteristic orders.} Fix $\ell\in\mathcal L_+(x_*)$ and take the curve $\Gamma$ from Lemma \ref{lem:arc}. Let $H=\nabla^2G(0)$, and let $\Gamma_\perp$ be the projection of $\Gamma$ onto the orthogonal complement of $\ker H$. Taylor expansion of the gradient gives
\[
 H\Gamma=\nabla G(\Gamma)+O(r^2)=O(r^{\ell-1}+r^2).
\]
The matrix $H$ is invertible on the orthogonal complement of the kernel, so $\Gamma_\perp=O(r^{\ell-1}+r^2)$. Since the second-order Taylor term depends only on $\Gamma_\perp$, its size is at most $O(r^{2\min(\ell-1,2)})$. If $2<\ell<3$, then $2(\ell-1)>\ell$, so the second-order term and all terms of order at least three are $o(r^\ell)$, contradicting $G(\Gamma(r))\sim Ar^\ell$.

Hence $\ell\ge3$. Applying the same argument to $-f$ gives the lower bound for negative-side characteristic orders.

If $x_*$ is a local minimum, then along every line through the origin in $\ker H$, the cubic term of $G$ must vanish; otherwise $G$ changes sign on the two sides of the origin. Thus, when the cubic homogeneous term is expanded at $\Gamma$, every nonzero monomial contains at least one factor from $\Gamma_\perp$. Since $\ell\ge3$, we have $\Gamma_\perp=O(r^2)$, so the cubic and quadratic terms are both $O(r^4)$. Hence $G(\Gamma(r))=O(r^4)$, which yields $\ell\ge4$.
\end{proof}

\subsection{Radial estimates}\label{app:radial}

Fix a stationary point $z$ and consider a state $(x,s)$ near $(z,0)$. In this subsection we omit the step index, write $d$ for the radius, i.e., $d=\norm{(x-z,s)}$, write $h=(\norm{\nabla f(x)}^2+\norm{s}^2)^{1/2}$ for the residual, and $D=\abs{\mathcal V-f(z)}$ for the energy gap. On a positive segment set $F=f(x)-f(z)$ and $\mathcal E=\mathcal E_+(z)$; on a negative segment set $F=f(z)-f(x)$ and $\mathcal E=\mathcal E_-(z)$. In both cases we have $D>0$ and $\abs{D-F}\le Kh^2$.

When $s=0$ and the modified energy equals the loss, $dh/D=\norm{x-z}\norm{\nabla f(x)}/\abs{f(x)-f(z)}$. On a positive segment this is the ratio $r\norm{\nabla G}/G$ in \eqref{eq:char}, and on a negative segment it corresponds to the ratio after replacing $G$ by $-G$. The following lemma extends this comparison to the case with history variables and energy correction.

\begin{lemma}[Radial estimate]\label{lem:radial}
In a sufficiently small neighborhood of $(z,0)$, for every $D>0$ satisfying $\abs{D-F}\le Kh^2$, set $U=dh/D$. Then $U\gtrsim1$, and there exists $\sigma>0$ such that
\begin{equation}\label{eq:radial}
 U^{-1}\le C_0\sum_{e\in\mathcal E}
 \min\{D/d^e,d^e/D\}^{\sigma}.
\end{equation}
The constants $C_0,\sigma$ depend only on the objective function, the chosen neighborhood, and the constants in \eqref{eq:interval}.
\end{lemma}

\begin{proof}[Proof of Lemma \ref{lem:radial}]
First consider the first estimate. By the Bochnak--\L{}ojasiewicz inequality (see \cite[Lemma 4.3]{KMP2000}),
\[
 \abs{F}\lesssim\norm{x-z}\norm{\nabla f(x)} .
\]
Also, since $\nabla f(z)=0$, we have $h\lesssim d$. Hence $D\le\abs{F}+Kh^2\lesssim dh$, which is $U\gtrsim1$.

To prove \eqref{eq:radial}, set
\[
 Q=\min_{e\in\mathcal E}\max\{D/d^e,d^e/D\}.
\]
For $B\ge1$, $Q\le B$ means precisely that at least one candidate order satisfies $B^{-1}d^e\le D\le Bd^e$. We first prove that for any fixed $M>0$, $Q$ is bounded when $U\le M$.

If $Q$ were unbounded in the region $U\le M$, we could take a sequence of points with $U\le M$ and $Q\to\infty$. Taylor expansion at the stationary point, $h\lesssim d$, and $\abs{D-F}\le Kh^2$ give $D/d^2\lesssim1$. Since order two is also a candidate order, we must have $D/d^2\to0$. The identities
\[
 \frac{h}{d}=U\frac{D}{d^2},\qquad \frac{h^2}{D}=U^2\frac{D}{d^2},
\]
imply that both ratios on the left tend to zero. Hence $F\sim D$, and $\norm{s}\le h$ gives $\norm{x-z}\sim d$.

It remains to prove that these points tend to the center. If $d$ had a positive lower bound along some subsequence, then $U\le M$ would give $h\lesssim D\sim F$. Since $D/d^2\to0$ and $d$ is bounded, we get $F\to0$. In a sufficiently small neighborhood, the \L{}ojasiewicz gradient inequality~\cite{Lojasiewicz1965} gives $F^\theta\lesssim h$, where $0<\theta<1$. This would make $F^{\theta-1}$ bounded, contradicting $F\to0$. Hence $d\to0$.

At these points, $\norm{x-z}\norm{\nabla f}/F$ is bounded. By Henry and Parusi\'nski~\cite[Proposition 2.1]{Henry2004}, on these points the gradient norm is at most a constant multiple of the absolute value of the radial derivative. By KMP~\cite[Proposition 4.2, equation (4.5)]{KMP2000}, we can pass to a subsequence such that $F\asymp\norm{x-z}^e$ and the radial ratio tends to $e$. Since $F/d^2\to0$, we must have $e>2$, so $e$ belongs to the positive- or negative-side characteristic order set under consideration. Hence $D\asymp d^e$, contradicting $Q\to\infty$.

We now convert this boundedness into a power estimate. Fix a small closed ball in the neighborhood above. Let $(x,s)$ range over the states in the ball and $D$ over the positive numbers satisfying $\abs{D-F}\le Kh^2$. Let $S$ be the set of pairs
\[
 (u,v)=\left(\frac1U,\frac1Q\right)
 =\left(\frac{D}{dh},\max_{e\in\mathcal E}\min\{D/d^e,d^e/D\}\right).
\]
Since $D\lesssim dh$ and $0<v\le1$, the variables above are bounded. All orders are rational and all denominators are positive. Introducing a positive integer root of the radius and clearing denominators allows $S$ to be written as the projection of a relatively compact semianalytic set. A semianalytic set is locally obtained from finitely many analytic equalities and inequalities by unions, intersections, and complements. The projection above is subanalytic, and its closure remains subanalytic~\cite[Definition 3.1 and the discussion following it]{Bierstone1988}, so $\overline S$ is a compact subanalytic set.

On $\overline S$, $v=0$ implies $u=0$. Otherwise, along a sequence in $S$ tending to that point, $U$ would be bounded while $Q$ tends to infinity, contradicting the conclusion above. Applying the \L{}ojasiewicz inequality~\cite[Theorem 6.4]{Bierstone1988} to the two coordinate functions gives $v\ge c_1 u^p$, where $c_1,p>0$. Taking $\sigma=1/p$ yields
\[
 U^{-1}\lesssim Q^{-\sigma}
 \le\sum_{e\in\mathcal E}\min\{D/d^e,d^e/D\}^{\sigma}.
\]
KMP~\cite[Lemmas 8.3, 8.4]{KMP2000} also used this inequality when estimating the spherical projection length of continuous trajectories to convert a vanishing ratio into a power estimate.
\end{proof}

\section{Stage Structure of Finite Trajectories}\label{sec:finite}

\subsection{Order of stages}\label{app:order}

Below we prove Theorem \ref{thm:finite}. For continuous gradient trajectories approaching a stationary point, KMP~\cite[proof of Proposition 6.2, Remark 6.3, Section 8, page 786]{KMP2000} determined the direction of crossing at the two boundaries of each growth region, showed that the relevant constants can be chosen uniformly, and pointed out that a trajectory crosses each region at most once. Dzedzej and Szafraniec~\cite[Lemma 5 and Corollary 6]{Dzedzej2005} gave the corresponding transversality conclusion. For continuous gradient equations satisfying specific decay and perturbation conditions, Choi and Hung~\cite[equations (7.1), (7.2) and Lemmas 7.7, 7.9, 7.10]{ChoiHung2024} proved that the growth order eventually becomes fixed by ruling out backward crossings at sufficiently late times. Discrete trajectories can also cross a boundary in one step, so besides determining the direction of motion near the boundary, one must also rule out crossing the boundary backward in a single step from farther away.

\lead{Relative changes of radius and energy gap.} Fix a stationary point $z$ and descent constants $C,c,K$. First choose a closed ball around $(z,0)$ on which Lemma \ref{lem:radial} holds and which is contained in the domain. Consider any constant-sign segment in the ball, retaining the modified energy of the original trajectory. For a positive segment take $\mathcal E=\mathcal E_+(z)$, and for a negative segment take $\mathcal E=\mathcal E_-(z)$. Number in the direction of decreasing $D_i$ as in Theorem \ref{thm:finite}, and set $\Delta X_i=X_{i+1}-X_i$, $a_i=\max\{h_i,h_{i+1}\}$. In both cases we have
\begin{equation}\label{eq:localbasic}
 D_i-D_{i+1}\asymp a_i^2,\qquad
 \norm{\Delta X_i}\le C a_i,\qquad
 h_i\le a_i\lesssim\sqrt{D_i},\qquad
 0<D_i\lesssim d_i^2 .
\end{equation}
In forward iteration order, Appendix \ref{sec:energyproof} gives the \hyperlink{residual-bound}{residual bound} $h_{i+1}\lesssim h_i$. Hence, whether numbered forward or backward, $a_i$ is of the same order as the residual at the start of the actual update. The upper and lower bounds on the energy decrease and the step-size bound give the first two inequalities. Then $a_i^2\lesssim D_i-D_{i+1}\le D_i$ gives the third. The last follows from Taylor expansion at the stationary point, $h_i\lesssim d_i$, and $\abs{\mathcal V_i-L_i}\le Kh_i^2$.

By \eqref{eq:stage}, time $i$ corresponds to order $e$ if and only if $A_i(e)=D_i/d_i^e$ lies in $[1/B,B]$. To determine the direction in which this ratio moves near the boundary, let the relative decrease of the energy gap in one step be
\[
 u_i=\frac{D_i-D_{i+1}}{D_i}.
\]
By \eqref{eq:localbasic}, $u_i\asymp a_i^2/D_i$, while the relative change of the radius is at most $Ca_i/d_i$. Therefore
\[
 \frac{a_i}{d_i}\asymp u_i\frac{D_i}{d_i a_i}
 \lesssim u_i\frac{D_i}{d_i h_i}.
\]
The last factor on the right-hand side is $U^{-1}$ in Lemma \ref{lem:radial}. Hence
\begin{equation}\label{eq:keyineq}
 \frac{a_i}{d_i}\lesssim
 u_i\sum_{e\in\mathcal E}\min\{A_i(e),A_i(e)^{-1}\}^{\sigma}.
\end{equation}

\lead{Choice of comparison constants and neighborhood.} The constants in \eqref{eq:localbasic} and \eqref{eq:keyineq} are fixed within the closed ball above and are independent of $B$. Given $\eps$, first choose $B$ sufficiently large so that the crossing-direction estimates below and the transition path-length estimates in Appendix \ref{sec:stages} both hold. Then shrink the neighborhood according to $B$ to control the single-step change of the radius within higher-order stages and to ensure that at each time at most one candidate order $e$ satisfies
\[
 \frac1{2B}\le A_i(e)\le 2B .
\]
Indeed, if $e_1<e_2$, then $A_i(e_2)/A_i(e_1)=d_i^{e_1-e_2}$. As long as $d_i$ is sufficiently small, this ratio is greater than $4B^2$. When every $A_i(e)$ lies outside $(2/B,B/2)$, \eqref{eq:keyineq} gives
\[
 \frac{a_i}{d_i}\le C_1 B^{-\sigma}u_i .
\]
Since $u_i<1$, choosing $B$ sufficiently large yields $\abs{d_{i+1}-d_i}/d_i\le Ca_i/d_i<1/2$. Hence \hypertarget{log-radius}{$\abs{\log(d_{i+1}/d_i)}\lesssim a_i/d_i$}. On the other hand, taking logarithms of the ratio directly gives
\[
 \log\frac{A_{i+1}(e)}{A_i(e)}
 =\log(1-u_i)-e\log\frac{d_{i+1}}{d_i}.
\]
The first term is at most $-u_i$. There are only finitely many candidate orders, so one can choose the same $B$ so that the absolute value of the second term is at most $u_i/2$. Thus, whenever all $A_i(e)$ lie outside $(2/B,B/2)$, we simultaneously have
\begin{equation}\label{eq:logdecrease}
 \log\frac{A_{i+1}(e)}{A_i(e)}\le-\frac{u_i}{2}.
\end{equation}

\lead{Direction in which ratios cross the boundary.} Fix a candidate order $e$. We prove that for the lower boundary $A_*=1/B$ and the upper boundary $A_*=B$, whenever $A_i(e)\le A_*$, we have $A_{i+1}(e)\le A_*$, and the latter inequality is strict whenever the former is strict.

First suppose $A_*/2\le A_i(e)\le A_*$. Then $A_i(e)$ lies in $[1/(2B),2B]$ but outside $(2/B,B/2)$. The ratios of other orders lie outside $[1/(2B),2B]$, so \eqref{eq:logdecrease} gives $A_{i+1}(e)\le A_i(e)$.

Next suppose $A_i(e)<A_*/2$. To reach the boundary in one step, the ratio would have to at least double. Since $D_{i+1}\le D_i$, this requires the radius to shrink substantially in that step. However, by \eqref{eq:localbasic},
\[
 \frac{\abs{d_{i+1}-d_i}}{d_i}\le C\frac{a_i}{d_i}
 \lesssim \sqrt{A_i(e)d_i^{e-2}} .
\]
When $e>2$, shrinking the neighborhood after fixing $B$ ensures $(d_i/d_{i+1})^e<2$. When $e=2$ and $A_*=1/B$, since $A_i(2)<1/(2B)$, the same conclusion holds for $B$ sufficiently large. In both cases we obtain
\[
 A_{i+1}(e)\le A_i(e)(d_i/d_{i+1})^e<A_* .
\]
The remaining case is $e=2$ and $A_*=B$. Here \eqref{eq:localbasic} already gives $D_{i+1}\lesssim d_{i+1}^2$, so it suffices to take $B$ larger than the constant therein.

Therefore, once the ratio enters $[1/B,B]$, it can only leave through the lower boundary and cannot return after leaving. At the same point, if $e'<e$, then $A_i(e')=d_i^{e-e'}A_i(e)$. When the neighborhood is sufficiently small, as soon as $A_i(e)\in[1/B,B]$, all lower-order ratios are already strictly less than $1/B$. Hence, in the chosen direction, the orders that appear in succession are strictly increasing.

\subsection{Path lengths of transition segments and constant-sign segments}\label{sec:stages}

\lead{Path length of a transition segment.} Fix a transition segment and sum over step numbers $i$ for which $X_i$ lies in that segment and $X_{i+1}$ is still in the same constant-sign segment. For any candidate order $e$, set $t_i=\log A_i(e)$. In \eqref{eq:keyineq}, the weight corresponding to this order is $\exp(-\sigma\abs{t_i})$. By \eqref{eq:logdecrease}, $t_i-t_{i+1}\ge u_i/2$, so the intervals $[t_i-u_i/2,t_i]$ have pairwise disjoint interiors.

Since $0<u_i<1$, any $t$ in the interval differs from $t_i$ by at most $1/2$, so the weights differ by at most a fixed factor. Since transition points satisfy $\abs{t_i}>\log B$, summing over this transition segment gives
\[
 \sum_i u_i\exp(-\sigma\abs{t_i})
 \lesssim\sum_i\int_{t_i-u_i/2}^{t_i}\exp(-\sigma\abs{t})\dd t
 \le\int_{\abs{t}>\log B-1/2}\exp(-\sigma\abs{t})\dd t
 \lesssim B^{-\sigma}.
\]
Within a constant-sign segment, the number of transition segments is at most one more than the number of candidate orders. Substituting the above into \eqref{eq:keyineq} and summing over all candidate orders and transition segments gives $\sum_{\text{transition }i}a_i/d_i\lesssim B^{-\sigma}$, where the comparison constant is independent of $B$. Hence it suffices to choose $B$ so that the resulting upper bound is at most $\eps$, which gives \eqref{eq:transition}.

Suppose, in the numbering above, that $X_p,\ldots,X_{q-1}$ are all transition points and $X_q$ is still in the same constant-sign segment. By the step-size bound, $d_{i+1}\le d_i(1+Ca_i/d_i)$. Multiplying step by step and using \eqref{eq:transition} gives $d_i\le d_p\exp(C\eps)$. Therefore the total path length of this iteration segment satisfies
\begin{equation}\label{eq:transitionpath}
 \sum_{i=p}^{q-1}\norm{\Delta X_i}\le C\sum_{i=p}^{q-1}a_i
 \le C d_p\exp(C\eps)\sum_{i=p}^{q-1}\frac{a_i}{d_i}
 \le C\exp(C\eps)\eps d_p .
\end{equation}
Neither the change in radius nor the straight-line distance between the endpoints exceeds this path length.

\lead{Path length of a constant-sign segment.} Consider adjacent points $X_i,X_{i+1}$ in a constant-sign segment. If time $i$ corresponds to order $e$, then $d_i\asymp D_i^{1/e}$. Combining this relation with Lemma~\ref{lem:radial} and \eqref{eq:localbasic} gives
\[
 a_i\ge h_i\gtrsim \frac{D_i}{d_i}\asymp D_i^{1-1/e},
 \qquad D_i-D_{i+1}\gtrsim a_i^2\gtrsim D_i^{2-2/e}.
\]
This estimate includes the step that leaves the stage. Suppose times $p,\ldots,q-1$ all correspond to order $e$ and $X_q$ is still in the same constant-sign segment. By concavity of $t^{1/e}$,
\[
 \sum_{i=p}^{q-1}a_i
 \lesssim\sum_{i=p}^{q-1}(D_i-D_{i+1})D_i^{1/e-1}
 \lesssim D_p^{1/e}-D_q^{1/e}\lesssim d_p .
\]
If all steps start from the same transition segment, the estimate for $\sum_{i=p}^{q-1}a_i$ in \eqref{eq:transitionpath} gives the same upper bound. By the step-size bound, the starting radius $d_q$ of the next segment is also at most a constant multiple of $d_p$. Since the total number of stages and transition segments in a constant-sign segment has a uniform upper bound, applying these two estimates segment by segment shows that for any $i\le j$ in the constant-sign segment,
\begin{equation}\label{eq:segmentsum}
 \sum_{k=i}^{j-1}a_k\lesssim d_i,\qquad
 \max_{i\le k\le j}d_k\lesssim d_i .
\end{equation}
Using the step-size bound again gives \eqref{eq:segmentpath}.

\subsection{Step counts, cumulative energy gap, and segmentation of the whole trajectory}

\lead{Cumulative energy gap.} Take $i<j$ in the direction of decreasing $D$ within a constant-sign segment. By Lemma \ref{lem:radial} and \eqref{eq:segmentsum},
\[
 \sum_{k=i}^{j-1}D_k\lesssim
 \left(\max_{i\le k\le j}d_k\right)\sum_{k=i}^{j-1}a_k\lesssim d_i^2 .
\]
Also $d_j\lesssim d_i$. To prove the reverse estimate, group consecutive steps that start in the same stage or the same transition segment into one segment. By the order of stages, the number of segments has a uniform upper bound, so it suffices to prove for each segment $[p,q]$ that
\[
 d_p^2\lesssim d_q^2+\sum_{k=p}^{q-1}D_k .
\]
If all steps start from transition points, then by the \hyperlink{log-radius}{logarithmic bound on adjacent radii} in Appendix \ref{app:order} and \eqref{eq:transition},
$\abs{\log(d_q/d_p)}\lesssim\sum_{k=p}^{q-1}a_k/d_k\lesssim\eps$, so $d_q\asymp d_p$.

Now suppose the starting points of all steps belong to the same stage. When $d_q\ge d_p/2$, the conclusion is immediate. Otherwise take the first $p<t\le q$ such that $d_t\le d_p/2$. For $p\le k<t$, $d_k>d_p/2$ and \eqref{eq:stage} give $D_k\gtrsim D_p$. By the Cauchy inequality and \eqref{eq:localbasic},
\[
 d_p^2\lesssim\norm{X_t-X_p}^2
 \lesssim(t-p)(D_p-D_t)
 \le(t-p)D_p\lesssim\sum_{k=p}^{t-1}D_k .
\]
Here time $t$ need not still belong to that stage. Since the number of segments has a uniform upper bound, applying this estimate segment by segment yields \eqref{eq:acrossenergy}.

\lead{Step counts within a stage.} If $e=2$, Appendix \ref{sec:stages} gives $D_t-D_{t+1}\gtrsim D_t$, i.e., geometric contraction at each step. If $e>2$, take $i<j$ in the same stage and set $n=j-i$. In the direction of decreasing $D$, set
\[
 \nu=1-2/e,\qquad A_t=A_t(e)=D_t/d_t^e,\qquad
 U_t=D_t^{-\nu},\qquad V_t=d_t^{2-e}=A_t^\nu U_t .
\]
By \eqref{eq:localbasic}, $\abs{d_{t+1}-d_t}\lesssim a_t\lesssim d_t^{e/2}$. After shrinking the neighborhood, \hypertarget{adjacent-radii}{adjacent radii are comparable}, and \eqref{eq:stage} then implies that adjacent energy gaps are also comparable. Lemma \ref{lem:radial} gives $a_t\gtrsim D_t/d_t$. Applying the mean value theorem to $U_t$ and $V_t$ separately gives
\[
 1+(V_{t+1}-V_t)^2\lesssim \frac{a_t^2}{d_t^{2e-2}}
 \asymp\frac{D_t-D_{t+1}}{D_t^{1+\nu}}\asymp U_{t+1}-U_t .
\]
Set $Q=U_j-U_i$. Summing and using the Cauchy inequality gives $n\lesssim Q$ and $\abs{V_j-V_i}\lesssim\sqrt{nQ}$. We also have
\[
 V_j-V_i=A_j^\nu Q+U_i(A_j^\nu-A_i^\nu).
\]
Since $1/B\le A_t\le B$, we have $U_i\abs{A_j-A_i}\lesssim Q+\sqrt{nQ}\lesssim Q$. Conversely, $Q\lesssim U_i\abs{A_j-A_i}+\sqrt{nQ}$. Absorbing the square-root term gives
\begin{equation}\label{eq:uppersteps}
 U_j-U_i\asymp n+U_i\abs{A_j-A_i}.
\end{equation}
The difference in \eqref{eq:uppersteps} will be used in Appendix \ref{app:drop} to estimate the decrease on an interval. Here we first add $U_i$ to both sides; boundedness of $A_t$ gives $U_j\asymp U_i+n$. Using $U_t\asymp d_t^{2-e}$ then yields \eqref{eq:timing}.

If $d_i/4\le d_j\le d_i/2$, then \eqref{eq:timing} gives $j-i\lesssim d_i^{2-e}$. For the reverse direction, the Cauchy inequality and \eqref{eq:localbasic} give
\[
 d_i^2/4\le(d_i-d_j)^2\lesssim(j-i)\sum_{t=i}^{j-1}a_t^2
 \lesssim(j-i)D_i .
\]
Hence $j-i\asymp d_i^2/D_i$. If $j$ is the first time in this stage from $i$ onward at which $d_j\le d_i/2$, then $\abs{d_t-d_{t+1}}\lesssim d_t^{e/2}$ and a sufficiently small neighborhood imply $d_j\ge d_{j-1}/2>d_i/4$, so the estimate above applies to $j$.

When $e=2$, from $D_{i+1}\le qD_i$ and $d_i^2\asymp D_i$, take $k$ such that $q^k\le1/(16B^2)$; then
\[
 d_{i+k}^2\le BD_{i+k}\le Bq^kD_i\le B^2q^k d_i^2\le d_i^2/16 ,
\]
so as long as the stage continues at least to $i+k$, we have $d_{i+k}\le d_i/4$. Therefore, if $j$ is the first time in this stage from $i$ onward at which $d_j\le d_i/2$, then $1\le j-i\le k$. Since $\tau_i=d_i^2/D_i\asymp1$, we have $j-i\asymp\tau_i$. Combining the higher-order case, for any growth order the number of steps needed to halve the radius for the first time satisfies $j-i\asymp\tau_i$.

\lead{Step counts across stages.} Take any $i<j$ in a constant-sign segment, again numbering in the direction of decreasing $D_k$. Each step is classified according to the stage or transition segment containing its starting time $k$. On a negative segment, time $k$ corresponds to the end of the actual iteration step. By \eqref{eq:localbasic} and Lemma \ref{lem:radial},
\[
 \tau_k=\frac{d_k^2}{D_k}\gtrsim1,\qquad
 u_k=\frac{D_k-D_{k+1}}{D_k}\gtrsim\frac{a_k^2}{D_k}
 \gtrsim\frac{D_k}{d_k^2}=\frac1{\tau_k}.
\]
If $X_k$ is a transition point, applying \eqref{eq:logdecrease} to $A_k(2)=1/\tau_k$ gives
\[
 \tau_{k+1}-\tau_k\ge\tau_k\bigl(\exp(u_k/2)-1\bigr)
 \ge\tfrac12\tau_k u_k\gtrsim1 .
\]
If $X_p,\ldots,X_{q-1}$ are all transition points, then $q-p\lesssim\tau_q-\tau_p$, allowing $X_q$ to have already entered the next stage.

If $[p,q]$ belongs to a single stage with growth order $e>2$, then $\tau_k\asymp d_k^{2-e}$. By \eqref{eq:timing}, $\tau_p+q-p\asymp\tau_q$. If the next step leaves this stage but remains in the constant-sign segment, then $\abs{d_{q+1}-d_q}\lesssim d_q^{e/2}$. After shrinking the neighborhood, $d_{q+1}\ge d_q/2$, and together with $D_{q+1}\le D_q$ this gives $\tau_q+1\lesssim\tau_{q+1}$.

If time $k$ belongs to a second-order stage, then $\tau_k\le B$, so $u_k$ has a positive lower bound. Hence $\log(D_k/D_{k+1})=-\log(1-u_k)\gtrsim1$, even if the next step leaves the second-order stage. Since the sum of the logarithmic decreases over all steps is $\log(D_i/D_j)$, the second inequality of \eqref{eq:acrosstime} follows.

Group consecutive steps that start in the same stage or the same transition segment into one segment. If all steps start in a second-order stage, then $\tau_p\le B$ and $\tau_q\gtrsim1$. Combining the previous two cases, every segment $[p,q]$ satisfies $\tau_p+(q-p)-n_2(p,q)\lesssim\tau_q$. By the order of stages, the number of segments has a uniform upper bound. Substituting segment by segment yields the first inequality of \eqref{eq:acrosstime}.

\lead{Segmentation of the whole trajectory.} We now apply the local estimates to a whole trajectory inside the compact set $\mathcal K$.

Inside $\mathcal K$, the states with zero residual form a compact set. Cover this compact set by finitely many of the small balls above. If the remaining uncovered part is nonempty, the residual has a positive lower bound on it, and it can be covered by an additional open set on which the residual has a positive lower bound. By compactness, there exists $\delta>0$ such that every subset of $\mathcal K$ of diameter less than $\delta$ lies in one of these open sets.

By Proposition \ref{prop:motion}, the total path length of the trajectory is at most a constant multiple of $\operatorname{diam}\mathcal K$. Partition the nonnegative real axis into left-closed, right-open intervals of length $\delta/2$, and segment according to the interval containing the cumulative path length from the starting point. The cumulative path length is nondecreasing, so each segment is contiguous, the diameter of the trajectory within a segment is at most $\delta/2$, and the number of nonempty segments has a uniform upper bound.

Inside an open set where the residual has a positive lower bound, \eqref{eq:totalpath} shows that the number of steps has a uniform upper bound, so individual steps can be listed separately. In a neighborhood of a stationary point, the difference between the modified energy and the stationary value changes sign at most once. If the energies at two consecutive points both equal the stationary value, then \eqref{eq:energybounds} and the step-size bound imply that the state remains unchanged thereafter.

Within each constant-sign segment, a candidate order corresponds to at most one contiguous stage, and the number of transition segments is at most one more than the number of stages. There are finitely many selected stationary points, and finitely many candidate orders for each stationary point. Therefore, even after listing separately the steps connecting adjacent segments and grouping the consecutive stationary part where the energy equals the stationary value into one segment, the total number of segments still has a uniform upper bound. This proves Theorem \ref{thm:finite}.\qed

\subsection{Energy decrease within a stage}\label{app:drop}

\begin{proof}[Proof of Proposition \ref{prop:drop}]
In this section we number steps in the actual iteration order. On a positive segment $p=a$, and on a negative segment $p=b$. In both cases $W=\abs{D_b-D_a}$, and on the interval $D_t\le D$ and $d_t\lesssim d_p$.

\lead{Single-step estimate.} By Lemma \ref{lem:radial} and \eqref{eq:w}, $D_t/d_t\lesssim h_t\asymp\sqrt{w_t}$, so the right-hand side of \eqref{eq:drop-step} is at most a constant multiple of $w_t$. At order two, $h_t\lesssim d_t\asymp D_t/d_t$, so the reverse estimate also holds.

Suppose $e>2$. By the \hyperlink{adjacent-radii}{comparison} $d_{t+1}\asymp d_t$, $w_t\le\max\{D_t,D_{t+1}\}\lesssim d_t^e$. Hence $\norm{s_t}^2\lesssim d_t^e$, $r=\norm{x_t-z}\asymp d_t$, and $\abs{f(x_t)-f(z)}\lesssim r^e$.

To estimate the radial component, for $x\ne z$ write $r=\norm{x-z}$, let $\partial_r f(x)$ be the derivative in the outward radial direction, and let $g^{\rm tan}(x)$ be the tangential gradient. In the region where $\abs{\partial_r f(x)}>\norm{g^{\rm tan}(x)}$, the estimate for the radial ratio by KMP~\cite[Proposition 4.2]{KMP2000} gives
\[
 r\abs{\partial_r f(x)}\lesssim\abs{f(x)-f(z)} .
\]
This proposition applies to points where $f(x)-f(z)\ne0$. If $f(x)=f(z)$ and the radial component strictly dominates, then a small radial move changes the function value while the radial component still strictly dominates. Letting such points tend to $x$, the inequality above gives $\partial_r f(x)=0$, a contradiction. In the remaining region the radial component is controlled by the tangential component. Therefore
\[
 \norm{\nabla f(x)}\lesssim \abs{f(x)-f(z)}/r+\norm{g^{\rm tan}(x)} .
\]
Applying this bound to $x_t$ and using $r^{e-1}\asymp D_t/d_t$ yields \eqref{eq:drop-step}.

\lead{Interval estimate.} Sum \eqref{eq:drop-step}. Since $D_t^2/d_t^2\asymp d_t^{2e-2}\lesssim D/\tau$ and $W\le D$, we obtain the upper bound in the first line of \eqref{eq:drop}. To prove the lower bound, it suffices to show $W\gtrsim D\min\{1,n/\tau\}$. When $W<D/2$, we have $D_t\asymp D$ throughout the segment, so each step satisfies $w_t\gtrsim D/\tau$. When $W\ge D/2$, the conclusion holds directly.

If $e=2$, then $\tau\asymp1$ and boundedness of $A_t$ immediately give the second line. If $e>2$, set $\nu=1-2/e$ and $U_t=D_t^{-\nu}$, and let $q$ denote the endpoint with the smaller energy gap. Apply \eqref{eq:uppersteps} from $p$ to $q$ in the direction of decreasing energy gap. Since $U_p\asymp\tau$, we have
\[
 \frac WD=1-\left(1+\frac{U_q-U_p}{U_p}\right)^{-1/\nu}
 \asymp\min\{1,n/\tau+\abs{A_b-A_a}\}.
\]
Since $\abs{A_b-A_a}$ is bounded, this gives the second line.
\end{proof}

\section{Convergence Classification of Infinite Trajectories}\label{sec:convergence}

\subsection{Final stage and convergence rate}\label{app:finalstage}

\begin{proof}[Proof of Theorem \ref{thm:convergence} (convergence classification)]
Take a cluster point $X_*$ of the joint trajectory in $\Omega\times\R^m$. Let $\mathcal K$ be a closed ball of radius $R>0$ centered at $X_*$ and contained in $\Omega\times\R^m$. By Lemma \ref{prop:path}, applying \eqref{eq:totalpath} to $[k_0,j]$ and letting $j\to\infty$ gives
\[
 \sum_{\substack{i\ge k_0\\X_i\in\mathcal K}}\norm{\Delta X_i}
 \le C\sum_{\substack{i\ge k_0\\X_i\in\mathcal K}}h_i<\infty .
\]
Since $X_*$ is a cluster point, we can take $p$ sufficiently large so that $\norm{X_p-X_*}<R/2$ and the tail of the left-hand side above starting from $p$ is also less than $R/2$. If the trajectory first leaves $\mathcal K$ at some time $q$ thereafter, then every step from $p$ to $q$, including the last step that leaves the ball, has its starting point in $\mathcal K$. The total length of these steps is less than $R/2$, contradicting $\norm{X_q-X_p}>R/2$.

Hence the entire trajectory from $p$ onward stays in $\mathcal K$. By the inequality above, the total path length is finite, so the trajectory converges to $X_*$. Also $\sum_{i\ge p}h_i<\infty$ implies $h_i\to0$. By the definition of the residual and continuity of the gradient, $X_*=(x_*,0)$ and $\nabla f(x_*)=0$.

Define the modified energy recursively by \eqref{eq:energy} starting from step $k_0$. By \eqref{eq:energybounds}, $\mathcal V_i$ decreases monotonically to $f(x_*)$. If the limit value is attained, then the residual is zero thereafter and the state remains unchanged. Below we consider only trajectories that do not become stationary after finitely many steps. In this case $D_i=\mathcal V_i-f(x_*)>0$ for every $i\ge k_0$, so $d_i>0$.

\lead{Determination of the final stage.} Take $0<\eps<1$ such that $C\eps<1$, and choose $B$ and the small ball centered at $X_*$ according to Theorem \ref{thm:finite}. From some step onward the trajectory stays in the ball, forming a positive segment.

Take any time $p$ in this positive segment, let $S_p=\sum_{i\ge p}\norm{\Delta X_i}$ be the remaining path length, and let $\mathcal I_p$ be the set of indices $i\ge p$ for which $X_i$ is a transition point. For every $i\ge p$, we have $0<d_i\le S_p$. By the step-size bound and \eqref{eq:transition}, letting the right endpoint tend to infinity gives
\[
 \frac{1}{S_p}\sum_{i\in \mathcal I_p}\norm{\Delta X_i}
 \le C\sum_{i\in \mathcal I_p}\frac{a_i}{d_i}\le C\eps .
\]
Since $C\eps<1$, from any such $p$ onward the remaining points cannot all be transition points. There are finitely many candidate orders, and each order corresponds to at most one stage, so some stage must continue indefinitely. Let its growth order be $\ell$. By \eqref{eq:w}, for sufficiently large $i$ we have $d_i^\ell\asymp D_i=\sum_{k\ge i}w_k\asymp\sum_{k\ge i}h_k^2$. For the given joint trajectory, $d_i$ and $\sum_{k\ge i}h_k^2$ are both determined. Since $d_i\to0$, different powers of $d_i$ cannot be of the same order, so $\ell$ is unique and does not depend on the descent constants or on the starting point of the modified-energy recursion.

By \eqref{eq:energybounds} and Lemma \ref{lem:radial}, in the final stage we have
\[
 c h_i^2\le D_i-D_{i+1}\le D_i\lesssim d_i h_i .
\]
When $\ell=2$, $D_i\asymp d_i^2$, so $h_i\asymp d_i$. When $\ell>2$, $D_i=o(d_i^2)$, so $h_i=o(d_i)$.

\lead{Rate determined by the step-count estimates.} If the final growth order is two, Theorem \ref{thm:finite} gives $D_{i+1}\le qD_i$ with $0<q<1$. Combined with $d_i^2\asymp D_i$, this yields $d_i=O(q^{i/2})$.

If the final growth order is $\ell>2$, then $\ell\in\mathcal L_+(x_*)$. In \eqref{eq:timing}, fix the starting point $i$ of this stage and let the endpoint $k$ tend to infinity. Since $d_i^{2-\ell}$ is constant, $d_i^{2-\ell}+k-i$ is of the same order as $k$, so
\begin{equation}\label{eq:finalstage}
 d_k\asymp k^{-1/(\ell-2)},\qquad D_k\asymp d_k^\ell .
\end{equation}

\lead{Recovering the objective-value error from the modified energy.} Since $\abs{E_k-D_k}\le Kh_k^2$, to obtain the decay rate of the objective-value error from \eqref{eq:finalstage}, it suffices to prove
\begin{equation}\label{eq:residualsmall}
 h_k^2=o(D_k).
\end{equation}
Take $z=x_*$. From some step onward, the trajectory stays in the neighborhood given by Theorem \ref{thm:speed}. To prove \eqref{eq:residualsmall}, we use the decomposition and recursions in part (3), proved in Appendix \ref{app:dissipation}. By \eqref{eq:T} and \eqref{eq:energybounds}, $\abs{T_t}\lesssim h_t^2\to0$. Since $T_t$ is nonincreasing, we must have $T_t\ge0$. Then \eqref{eq:dissipation} gives $T_t=O(q^t)$ with $0<q<1$.

Let $Y_t=\norm{\Pi g_t}$ be the length of the projection of the gradient onto $\ker\nabla^2 f(x_*)$. To estimate $Y_k$, set $N=\lceil 1/d_k\rceil$ and choose $j$ with $k\le j<k+N$ at which $h_j$ is minimal. By \eqref{eq:energybounds},
\[
 Nh_j^2\le\sum_{t=k}^{k+N-1}h_t^2\le D_k/c.
\]
For $t\ge k$, $D_t\le D_k$ and \eqref{eq:finalstage} give $d_t\lesssim d_k$. Hence points on the update segments from $x_k$ to $x_j$ are at distance $O(d_k)$ from $x_*$. Since $\Pi\nabla^2 f(x_*)=0$ and the Hessian is locally Lipschitz, on these segments we have $\norm{\Pi\nabla^2 f}\lesssim d_k$. Integrating along the segments and using the step-size bound and the Cauchy inequality gives
\[
 Y_k\lesssim Y_j+d_k\sum_{t=k}^{j-1}h_t
 \lesssim \sqrt{D_k/N}+d_k\sqrt{ND_k}
 \lesssim \sqrt{d_kD_k}.
\]
Substituting this bound into \eqref{eq:speed-split} and using \eqref{eq:w} and the power-law estimate for $D_k$ in \eqref{eq:finalstage} gives
\[
 h_k^2\lesssim T_k-T_{k+1}+Y_k^2\lesssim q^k+d_kD_k=o(D_k).
\]
This proves \eqref{eq:residualsmall}, hence $E_k\sim D_k$. Since $\ell>2$, we also have $\norm{s_k}\le h_k=o(\sqrt{D_k})=o(d_k)$. From $d_k^2=r_k^2+\norm{s_k}^2$ we get $r_k\sim d_k$. Substituting these two asymptotic equivalences into \eqref{eq:finalstage} yields \eqref{eq:slow}.
\end{proof}

\lead{Cumulative energy gap and dissipation time.} Take $n\ge k_0$ and suppose that $X_k$ stays in the small ball centered at $X_*$ from Theorem \ref{thm:finite} for all $k\ge n$. Since $\mathcal V_k\downarrow f(x_*)$, we have $D_k=\sum_{j\ge k}w_j$. Summing over $k\ge n$ and interchanging the order of summation of nonnegative terms gives the equality in \eqref{eq:energytail}.

If $D_k$ is always positive, then for every $j\ge n$ the interval $[n,j]$ is a positive segment. Applying \eqref{eq:acrossenergy} to this interval and letting $j\to\infty$, with $d_j\to0$, gives the required two-sided estimate.

Otherwise, set $p=\min\{k\ge n:D_k=0\}$. Then from time $p$ onward the state is identically $X_*$. When $p=n$, both sides are zero. When $p>n$, for the last step reaching $X_*$, the step-size bound, \eqref{eq:w}, and $h_{p-1}\lesssim d_{p-1}$ give
\[
 d_{p-1}^2=\norm{\Delta X_{p-1}}^2\lesssim h_{p-1}^2
 \asymp w_{p-1}=D_{p-1}\lesssim d_{p-1}^2 .
\]
Applying \eqref{eq:acrossenergy} to the positive segment $[n,p-1]$ and replacing $d_{p-1}^2$ on the right-hand side by the same-order quantity $D_{p-1}$ yields \eqref{eq:energytail}. The constants in both cases are independent of the trajectory and of $n$.

\lead{Loss record.} If the trajectory converges according to a power law, set $p=\lfloor n/2\rfloor$. For sufficiently large $n$, the entire interval $[p,n]$ lies in the final stage. By \eqref{eq:finalstage}, $\tau_p=d_p^2/D_p\asymp n$ and $D_p\asymp D_n\sim E_n$. By Proposition \ref{prop:drop},
\[
 D_p\ge D_p-D_n\gtrsim D_p\min\{1,(n-p)/\tau_p\}\asymp E_n .
\]
By \eqref{eq:loss-correction} and \eqref{eq:residualsmall}, $L_p-L_n=D_p-D_n+o(E_n)\asymp E_n$. Using \eqref{eq:slow}, \eqref{eq:energytail}, and $E_k\sim D_k$ then gives \eqref{eq:lossrecord}.\qed

\subsection{Realization of the final growth order}\label{sec:realization}

\begin{proof}[Proof of Theorem \ref{thm:convergence} (realization)]
Fix a stationary point $x_*$. When $K>0$ is allowed, order two can always be realized with the help of history variables.
Take a sufficiently small nonzero vector $u\in\R^d$, set $x_0=x_*+u$, and take the initial displacement to be $s_0=-u$. Using the previous displacement as the history variable, halve the displacement at each step, i.e.,
\[
 s_{k+1}=\tfrac12s_k,\qquad x_{k+1}=x_k+s_{k+1}.
\]
Then $x_k=x_*+2^{-k}u$ and $s_k=-2^{-k}u$. Set $r_k=2^{-k}\norm{u}$; then $d_k=\sqrt{2}\,r_k$. By $\nabla f(x_*)=0$ and Taylor's formula, $\norm{g_k}\lesssim r_k$ and $\abs{E_k}\lesssim r_k^2$. Since $\norm{s_k}=r_k$, we have $h_k\asymp r_k$, so $\norm{\Delta X_k}\lesssim h_k$. For any $i<j$, summing the geometric series gives
\[
 \sum_{k=i}^{j-1}h_k^2+\abs{L_i-L_j}\lesssim r_i^2\le h_i^2 .
\]
Hence taking $c=1$ and sufficiently large $K$ satisfies \eqref{eq:interval}. By \eqref{eq:energybounds}, the modified energy decreases monotonically to $f(x_*)$, and
\[
 h_k^2\le\mathcal V_k-\mathcal V_{k+1}\le D_k\le\abs{E_k}+Kh_k^2 .
\]
Hence $D_k\asymp d_k^2$, and this trajectory does not become stationary after finitely many steps.

\lead{Necessary condition for order two when $K=0$.} In this case $\mathcal V_k=L_k$. If $H=\nabla^2 f(x_*)$ has no positive eigenvalue, Taylor expansion gives
\[
 E_k=\tfrac12\inner{H(x_k-x_*)}{x_k-x_*}+O(r_k^3)\le C_0 d_k^3 ,
\]
where we used $r_k\le d_k$. A trajectory converging to $(x_*,0)$ and not becoming stationary after finitely many steps satisfies $D_k=E_k>0$, so $D_k=o(d_k^2)$ and its final growth order cannot be two.

\lead{Realizing each order by the variable-matrix gradient method.} Below we set $s_k\equiv0$. Suppose $\ell$ is a positive-side characteristic order, or $\ell=2$ and $H$ has a positive eigenvalue. Set $G(y)=f(x_*+y)-f(x_*)$. In both cases one can choose a curve $\Gamma$ parameterized by the radius such that, as $r\downarrow0$,
\begin{equation}\label{eq:arc}
 \begin{aligned}
 \norm{\Gamma(r)}&=r, &\Gamma(r)/r&\to n,\qquad \Gamma'(r)\to n,\\
 G(\Gamma(r))&\sim A r^\ell, &
 \nabla G(\Gamma(r))&=M r^{\ell-1}(v+o(1)).
 \end{aligned}
\end{equation}
Here $A,M>0$, $n,v$ are unit vectors, and
\begin{equation}\label{eq:arcangle}
 n^\top v=\frac{\ell A}{M}>0 .
\end{equation}
When $\ell>2$, these properties follow from Lemma \ref{lem:arc}. When $\ell=2$, take a positive eigenvalue $\sigma$ of $H$ and a corresponding unit eigenvector $v$, and set $\Gamma(r)=rv$. By Taylor expansion, the formulas above hold with $n=v$, $A=\sigma/2$, and $M=\sigma$.

In a small closed ball centered at $x_*$, let $\bar{L}$ be a nonnegative upper bound on the largest eigenvalue of the Hessian. For all these orders, fix the same $b>0$ such that $b\bar{L}<2$. By \eqref{eq:arcangle}, one can take $0<\kappa<\min\{1,bM n^\top v\}$. Set
\[
 x=x_*+\Gamma(r),\qquad r^+=r-\kappa r^{\ell-1}.
\]
When $0<r\le1$, $0<r^+<r$. The required update is $x\mapsto x-p$, where $p=\Gamma(r)-\Gamma(r^+)$. From $\Gamma'(r)\to n$ we get $p/(r-r^+)\to n$. Combining this with \eqref{eq:arc}, we have
\begin{equation}\label{eq:desired}
 \frac{p}{\norm{\nabla f(x)}}\longrightarrow\frac{\kappa}{M}n,\qquad
 \frac{\nabla f(x)}{\norm{\nabla f(x)}}\longrightarrow v .
\end{equation}
By Lemma \ref{lem:matrixball}, to realize this step with spectral bounds $[a,b]$, it suffices that
\[
 \norm{\frac{p}{\norm{\nabla f(x)}}-\frac{a+b}{2}\frac{\nabla f(x)}{\norm{\nabla f(x)}}}\le\frac{b-a}{2}.
\]
By \eqref{eq:desired}, the left-hand side tends to $\norm{(\kappa/M)n-((a+b)/2)v}$. When $a=0$, the choice of $\kappa$ gives
\[
 \norm{\frac{\kappa}{M}n-\frac b2v}^2
 =\frac{b^2}{4}+\frac{\kappa}{M}\left(\frac{\kappa}{M}-b n^\top v\right)<\frac{b^2}{4}.
\]
By continuity, one can choose a fixed $a\in(0,b)$ such that $\norm{(\kappa/M)n-((a+b)/2)v}<(b-a)/2$. Hence one can take $r_0>0$ sufficiently small so that $p$ satisfies the ball constraint in \eqref{eq:matrixball} for all $0<r\le r_0$.

Take the initial value $x_0=x_*+\Gamma(r_0)$ and define the radii recursively by $r_{k+1}=r_k-\kappa r_k^{\ell-1}$. When $x_k=x_*+\Gamma(r_k)$, Lemma \ref{lem:matrixball} allows us to choose a symmetric matrix $P_k$ satisfying $aI\preceq P_k\preceq bI$ and
\[
 P_k\nabla f(x_k)=\Gamma(r_k)-\Gamma(r_{k+1}).
\]
Then $x_{k+1}=x_k-P_k\nabla f(x_k)=x_*+\Gamma(r_{k+1})$. By $b\bar{L}<2$ and Example \ref{rem:methods}, these updates satisfy \eqref{eq:interval} with $K=0$.

By the recursion, $r_k$ is strictly decreasing and can only tend to zero. Here $s_k=0$ and $K=0$, so $d_k=r_k$, and \eqref{eq:arc} gives $D_k=E_k\sim A r_k^\ell$. Thus the final growth order of this trajectory is $\ell$, and the initial radius $r_0$ can be arbitrarily small.

By Lemma \ref{lem:orders}, there are only finitely many realizable orders, so one can choose the same sufficiently small positive number as the lower spectral bound for all of them.
\end{proof}

\section{Fixed-Step Gradient Descent}\label{sec:gd}

This section proves Proposition \ref{cor:gd}. By $\eta \bar{L}<1$ and Example \ref{rem:methods}, ordinary gradient descent satisfies the interval descent condition. The parameter trajectory has a cluster point in $\Omega$, so by Theorem \ref{thm:convergence} it converges to some stationary point $x_*$ and has finite total path length. Below we keep $r_k,E_k,v_k$ and $H=\nabla^2 f(x_*)$ from the proposition.

\subsection{Directional components of the gradient and geometric convergence}\label{sec:geometric}

Consider the line segment from $x_k$ to $x_{k+1}$. Integrating the derivative of the gradient along this segment gives the relation between the gradients of two adjacent steps
\[
 g_{k+1}=M_k g_k,\qquad
 M_k=I-\eta\int_0^1\nabla^2f(x_k-\xi\eta g_k)\dd\xi .
\]
By the upper bound on the largest eigenvalue on the update segment, $M_k\succeq(1-\eta \bar{L})I$. Since $\eta \bar{L}<1$, every $M_k$ is symmetric positive definite. From $g_0\ne0$ it follows inductively that $g_k\ne0$, so the iteration does not reach a stationary point in finitely many steps.

As $x_k\to x_*$, $M_k$ tends to the symmetric positive definite matrix $M=I-\eta H$. Denote their difference by
\[
 B_k=M_k-M .
\]
By real analyticity, the Hessian matrix is Lipschitz continuous in a small ball around $x_*$. Since $\norm{g_k}=O(r_k)$, the entire segment from $x_k$ to $x_{k+1}$ lies within distance $O(r_k)$ of $x_*$, so $\norm{B_k}=O(r_k)$. Comparing the integrals over two adjacent segments, for sufficiently large $k$ we also have
\[
 \norm{M_{k+1}-M_k}
 \lesssim \norm{x_{k+1}-x_k}+\norm{x_{k+2}-x_{k+1}} .
\]
Therefore, finiteness of the total path length implies $\sum_k\norm{M_{k+1}-M_k}<\infty$.

\lead{Determining the principal component of the gradient.} Let the unit direction of the gradient and the norm ratio of adjacent gradients be
\[
 u_k=\frac{g_k}{\norm{g_k}},\qquad q_k=\frac{\norm{g_{k+1}}}{\norm{g_k}} .
\]
By $M_ku_k=q_ku_{k+1}$ and symmetry of $M_k$,
\[
 q_k=\inner{M_ku_{k+1}}{u_k}\le\norm{M_ku_{k+1}}
 \le q_{k+1}+\norm{M_{k+1}-M_k}.
\]
Since $\sum_k\norm{M_{k+1}-M_k}<\infty$, the sum of the downward changes of $q_k$ is finite. Also, since $1-\eta \bar{L}\le q_k\le\norm{M_k}$ and $M_k\to M$, the sequence $(q_k)$ is bounded, and the sum of its upward changes is also finite. Hence $q_k$ converges to some $\lambda>0$. Since $g_k\to0$, we must have $\lambda\le1$.

The two-sided estimate above also gives $\norm{M_ku_{k+1}}\to\lambda$. Using the inner-product identity therein gives
\[
 \norm{M_ku_{k+1}-q_ku_k}^2=\norm{M_ku_{k+1}}^2-q_k^2\longrightarrow0 .
\]
From $M_ku_k=q_ku_{k+1}$ we get $(M_k^2-q_k^2 I)u_k\to0$, hence $(M^2-\lambda^2 I)u_k\to0$. For each eigenvalue $\mu$ of $M$, let $\Pi_\mu$ be the orthogonal projection onto the corresponding eigenspace. Projecting onto this space gives $(\mu^2-\lambda^2)\Pi_\mu u_k\to0$. Since $M$ is positive definite, all components with $\mu\ne\lambda$ tend to zero. Since $\norm{u_k}=1$, $\lambda$ must be an eigenvalue of $M$, and
\begin{equation}\label{eq:spectral}
 \norm{(I-\Pi_\lambda)g_k}=o(\norm{g_k}),\qquad
 \frac{\norm{g_{k+1}}}{\norm{g_k}}\longrightarrow\lambda .
\end{equation}

\lead{When $\lambda<1$.} By \eqref{eq:spectral}, for sufficiently large $k$, the gradient norm shrinks by at least a fixed fraction at every step. Since $x_k-x_*=\eta\sum_{j\ge k}g_j$, $r_k$ also decays geometrically. Hence for some $b>0$ we have $\norm{B_k}=O(e^{-bk})$. Let $p_k=\norm{\Pi_\lambda g_k}\sim\norm{g_k}$. The recursion gives
\[
 \frac{p_{k+1}}{p_k}=\lambda+O(e^{-bk}).
\]
Since $\log(p_{k+1}/p_k)-\log\lambda=O(e^{-bk})$, the series of these logarithmic differences converges absolutely, so $p_k/\lambda^k$ tends to a positive constant. For $\mu\ne\lambda$, set $z_k=\Pi_\mu g_k/p_k$. It satisfies
\[
 z_{k+1}=\frac{\mu}{\lambda}z_k+O(e^{-bk}).
\]
When $\mu<\lambda$, expanding the recursion forward from any sufficiently large index, the resulting terms decay geometrically at rate $\mu/\lambda<1$. When $\mu>\lambda$, rewrite the relation as $z_k=(\lambda/\mu)z_{k+1}+O(e^{-bk})$ and sum backward using $z_k\to0$. Geometric-series estimates in both cases give $z_k=O(e^{-b'k})$ with $b'>0$.

We have $\norm{g_k}=O(\lambda^k)$ since $p_k\sim\norm{g_k}$ and $p_k/\lambda^k$ is bounded. On the eigenspace corresponding to $\lambda$, the difference of consecutive terms of $\lambda^{-k}\Pi_\lambda g_k$ is $\lambda^{-k-1}\Pi_\lambda B_k g_k=O(e^{-bk})$, so this vector sequence converges, and the norm of its limit equals $\lim p_k/\lambda^k>0$. Combining the estimates for the remaining components, after decreasing $b$ appropriately we can write $g_k=\lambda^k(u+O(e^{-bk}))$, where $u\ne0$ and $Mu=\lambda u$. Setting $\sigma=(1-\lambda)/\eta$ gives $Hu=\sigma u$. Summing the displacements and expanding the function value at $x_*$ yields
\[
 x_k-x_*=\lambda^k(v+O(e^{-bk})),\qquad
 E_k=\frac12\sigma\norm{v}^2\lambda^{2k}(1+O(e^{-bk})),
\]
where $v=\eta u/(1-\lambda)=u/\sigma$. This is \eqref{eq:gd-fast}. At this point, the distance between $v_k$ and $v/\norm{v}$ is $O(e^{-bk})$, so the lengths of consecutive unit-secant differences are summable. Also, since $\eta\sum_{j\ge k}\norm{g_j}\sim\eta\lambda^k\norm{u}/(1-\lambda)=\lambda^k\norm{v}\sim r_k$, the remaining path length also satisfies \eqref{eq:path}.

\subsection{Power-law convergence and secant direction}\label{sec:gdslow}

Below we assume $\lambda=1$. Since $M=I-\eta H$, $\Pi_1$ is the orthogonal projection onto $\ker H$. By \eqref{eq:spectral}, $\norm{(I-\Pi_1)g_k}=o(\norm{g_k})$ and $\norm{g_{k+1}}/\norm{g_k}\to1$. Taking logarithms of the latter and forming the arithmetic mean gives $\norm{g_k}^{1/k}\to1$.

Since $\norm{g_k}^{1/k}\to1$ and $\norm{g_k}=O(r_k)$, the geometric upper bound in Theorem \ref{thm:convergence} cannot hold. Therefore there exists $\ell\in\mathcal L_+(x_*)$ such that $r_k\asymp k^{-1/(\ell-2)}$, $E_k\asymp r_k^\ell$, and $\norm{g_k}^2=o(E_k)$. Lemma \ref{lem:orders} gives $\ell\ge3$, hence $\norm{g_k}=o(r_k)$, so $r_{k+1}/r_k\to1$.

We will connect adjacent iterates by a continuously differentiable curve. To estimate the deviation of the curve's velocity from the negative gradient, we need a more precise control of the component of the gradient on the orthogonal complement of the kernel. Set $\omega_k=r_k\norm{g_k}$. From $r_{k+1}/r_k\to1$ and $\norm{g_{k+1}}/\norm{g_k}\to1$ we get $\omega_{k+1}/\omega_k\to1$. We prove below that
\begin{equation}\label{eq:Hg}
 \norm{Hg_k}+\norm{g_{k+1}-g_k}=O(\omega_k).
\end{equation}
For any eigenvalue $\mu\ne1$ of $M$, set $z_k=\Pi_\mu g_k$ and $e_k=\Pi_\mu B_k g_k$. Then $z_{k+1}=\mu z_k+e_k$ and $\norm{e_k}\lesssim \omega_k$. Since $\omega_{k+1}/\omega_k\to1$, for any sufficiently small $\delta>0$, when $j,k$ are both sufficiently large, multiplying term by term gives $\omega_j/\omega_k\le e^{\delta|j-k|}$.

If $\mu<1$, choose $\mu e^\delta<1$ and expand the recursion forward from a fixed sufficiently large $k_0$. If $\mu>1$, choose $e^\delta<\mu$ and expand backward using $z_j\to0$. These two expansions are
\[
 z_k=\mu^{k-k_0}z_{k_0}+\sum_{j=k_0}^{k-1}\mu^{k-1-j}e_j
 \quad(\mu<1),\qquad
 z_k=-\sum_{j=k}^\infty\mu^{k-1-j}e_j
 \quad(\mu>1).
\]
Dividing both by $\omega_k$, the norms of the terms are controlled respectively by geometric series with ratios $\mu e^\delta$ and $e^\delta/\mu$. Hence $z_k=O(\omega_k)$. Summing over all $\mu\ne1$ gives $\norm{(I-\Pi_1)g_k}=O(\omega_k)$. Since $H\Pi_1=0$, we obtain $\norm{Hg_k}=O(\omega_k)$. Then $g_{k+1}-g_k=-\eta Hg_k+B_kg_k$ gives \eqref{eq:Hg}.

\lead{Connecting the iterates by a curve.} Take $t_k=\eta k$ and, for $t=t_k+\eta\xi$ with $0\le\xi\le1$, set $\bar x(t)=x_k-\eta\xi g_k$. The velocity of this segment is always $-g_k$, while that of the next segment is $-g_{k+1}$, and the two are usually different. To make adjacent segments have the same derivative at the junction, make the following correction
\[
 x(t)=\bar x(t)-\eta(\xi^3-\xi^2)(g_{k+1}-g_k).
\]
The correction term vanishes at both endpoints, so the curve still passes through $x_k,x_{k+1}$. Differentiating with respect to $t$ shows that the velocity at the left endpoint is $-g_k$ and at the right endpoint is $-g_{k+1}$, so the resulting curve $x$ has a continuous first derivative.

Translate the limit point to the origin and set $Y(t)=x(t)-x_*$ and $G(y)=f(x_*+y)-f(x_*)$. For sufficiently large $k$, uniformly over all $t\in[t_k,t_{k+1}]$ we have $x(t)-x_k=-\eta\xi g_k+O(\omega_k)$. By \eqref{eq:Hg}, $H(x(t)-x_k)=O(\omega_k)$. Along the segment connecting $x_k$ and $x(t)$, the difference between the Hessian matrix and $H$ is $O(r_k)$. Therefore
\[
 \norm{Y(t)}\sim r_k,\qquad
 Y'(t)=-g_k+O(\omega_k),\qquad
 \nabla G(Y(t))=g_k+O(\omega_k).
\]
Adding the last two relations allows us to estimate the difference between the curve's velocity and the negative gradient:
\[
 \norm{Y'(t)+\nabla G(Y(t))}\lesssim \omega_k\lesssim \norm{Y(t)}\norm{\nabla G(Y(t))}.
\]
Since $r_k\asymp k^{-1/(\ell-2)}$ and $\ell\ge3$, there exists $0<\alpha_2\le1$ such that
\[
 t^{-1}\lesssim\norm{Y(t)}\lesssim t^{-\alpha_2}.
\]

\lead{Returning from the asymptotic properties of the curve to the iterates.} We verify below that the interpolating curve satisfies the assumptions of Choi and Hung~\cite[Section 7, equations (7.1), (7.2)]{ChoiHung2024} on perturbed gradient equations.

Here $G(0)=0$, $\nabla G(0)=0$, and $G(Y(t_k))=E_k>0$ for sufficiently large $k$, so $G$ is not identically zero near the origin. Its Taylor series therefore has a first nonzero homogeneous term of degree $p\ge2$. By the \L{}ojasiewicz gradient inequality~\cite{Lojasiewicz1965}, one can take $\theta\in(0,1)$ such that $\abs{G}^{\theta}\lesssim\norm{\nabla G}$ near the origin, and set $\rho=\max\{\theta,3/4\}$. When $\norm{Y(t)}\le1$, $\norm{Y(t)}\le\norm{Y(t)}^\rho$, so the velocity error is at most a constant multiple of $\norm{Y(t)}^\rho\norm{\nabla G(Y(t))}$. Take $T_0\ge0$ large enough that $\widetilde Y(t)=Y(t+T_0)$ stays in this neighborhood, has norm at most one and satisfies these estimates for all $t\ge1$. Since $t+T_0\asymp t$ there, (7.1) holds. Adding the nonnegative term $\norm{\widetilde Y(t)}^N$ to the product on the right gives (7.2) for every $N$, with the same constant.

For this shifted curve, Proposition 7.2 and Lemma 7.10 of Choi and Hung~\cite{ChoiHung2024} give an order $\ell_G$ in a finite set of positive rationals for which $G(\widetilde Y)/\norm{\widetilde Y}^{\ell_G}$ eventually lies between two positive constants. By Lemma 7.15, adding $\norm{\widetilde Y}^{\omega_*}$ with $\omega_*>0$ makes this quotient eventually nonincreasing. The resulting function is bounded below and hence converges. The added term tends to zero, so the quotient has a positive limit $a$, as in (7.22). For the same $\ell_G$ and $a$, the proof of Theorem 7.1(2), in particular (7.37), gives $\ell_G\ge3$ and $\norm{\widetilde Y(t)}^{2-\ell_G}/t\to a\ell_G(\ell_G-2)$. At $t=t_k-T_0\sim\eta k$ we have $\widetilde Y(t)=x_k-x_*$. Thus
\[
 E_k\sim a r_k^{\ell_G},\qquad
 r_k^{2-\ell_G}\sim a\ell_G(\ell_G-2)\eta k .
\]
Comparing with the power already given by Theorem \ref{thm:convergence}, we must have $\ell_G=\ell$, which yields \eqref{eq:gd-slow}.

We apply the same time shift to the normalized curve, whose tail has finite length. In the proof of Theorem 7.1(1), Choi and Hung~\cite[Proposition 7.17, Lemmas 7.20 and 7.21, and p.~45]{ChoiHung2024} combine the two regional estimates for one control function to bound the integral of the tangential gradient divided by the radius. Together with the perturbation estimate this yields, in the original time variable,
\[
 \int_T^{\infty}\norm{\left(\frac{Y(t)}{\norm{Y(t)}}\right)'}\dd t<\infty.
\]
At the interpolation nodes, $Y(t_k)/\norm{Y(t_k)}=v_k$. The chord length between adjacent nodes does not exceed the corresponding arc length, so the unit secants have finite total variation, i.e., \eqref{eq:secant}.

Applying the arc length comparison to $\widetilde Y$ and translating time back gives the corresponding estimate for $Y$. By Choi and Hung~\cite[Lemma 7.23, page 46]{ChoiHung2024}, for each $\delta>0$ the remaining arc length from $t$ onward eventually lies between $\norm{Y(t)}$ and $(1+\delta)\norm{Y(t)}$. Its ratio to $\norm{Y(t)}$ therefore tends to one. Since $Y(t_j)=x_j-x_*$, we have
\[
 r_k\le\sum_{j\ge k}\norm{x_{j+1}-x_j}
 \le\int_{t_k}^{\infty}\norm{Y'(t)}\dd t\sim r_k .
\]
This proves \eqref{eq:path} and completes the proof of Proposition \ref{cor:gd}.\qed

\section{Curvature along the Trajectory and Single-Step Decrease in a Stage}\label{app:curvature}

\subsection{Recursion of monotone quantities and decomposition of the single-step decrease}\label{app:dissipation}

Fix a stationary point $z$ and keep the notation of Theorem \ref{thm:speed}. In what follows, indices refer to the actual iteration order. Set $Y_i=\norm{\Pi g_i}$ and take
\[
 C_*=1+K+\tfrac12\norm{H^\dagger}+C^2/c,\quad
 \alpha=c/4,\quad\beta=\min\{1/2,c/(8C_*)\},\quad
 F_0=C_*/\beta,\quad q=(1+\beta)^{-1}.
\]
In a sufficiently small ball we have $\norm{\nabla^2 f-H}\le\eps$, where $\eps>0$ can be arbitrarily small. Write $p=x_{i+1}-x_i$; then $g_{i+1}-g_i=Hp+O(\eps\norm p)$. Since $H^\dagger H=I-\Pi$ and $HH^\dagger H=H$, expanding the quadratic form gives
\[
 f(x_{i+1})-f(x_i)-\tfrac12(g_{i+1}^\top H^\dagger g_{i+1}-g_i^\top H^\dagger g_i)
 =\inner{\Pi g_i}p+O(\eps h_i^2).
\]
Control the remainder within $ch_i^2/4$. Using $w_i\ge ch_i^2$ and $CY_i h_i\le ch_i^2/4+(C^2/c)Y_i^2$,
\begin{equation}\label{eq:Zdrop}
 \abs{Z_i}\le C_*h_i^2,\qquad
 Z_{i+1}\le Z_i-2\alpha h_i^2+C_*Y_i^2,\qquad
 \abs{Y_{i+1}-Y_i}\le C\eps h_i .
\end{equation}
Since $Y_i\le h_i$, one can shrink the ball further so that $F_0\abs{Y_{i+1}^2-Y_i^2}\le\alpha h_i^2/2$. Set $R_i(\sigma)=\sigma Z_i-F_0Y_i^2$, where $\sigma=\pm1$; then $T_i^\pm=[R_i(\pm1)]_+$. Substituting $\beta C_*\le\alpha/2$ and $\beta F_0=C_*$ into \eqref{eq:Zdrop} gives
\begin{equation}\label{eq:strict-raw}
 R_{i+1}(1)\le(1-\beta)R_i(1)-\alpha h_i^2,\qquad
 R_{i+1}(-1)\ge(1+\beta)R_i(-1)+\alpha h_i^2 .
\end{equation}
Take $M_0$ such that $w_i\le M_0 h_i^2$. Multiplying the second inequality by $q$ and rearranging, and using $1-\beta\le q$, taking the positive parts of the two inequalities gives \eqref{eq:dissipation} with $\gamma=q\alpha/M_0$. Hence
\begin{equation}\label{eq:Tcompare}
 (1-q)(T_i^++T_{i+1}^-)\le T_i-T_{i+1}\le T_i^++T_{i+1}^- .
\end{equation}
Moreover, from $Z_i\le T_i^++F_0Y_i^2$, $-Z_{i+1}\le T_{i+1}^-+F_0Y_{i+1}^2$, and \eqref{eq:Zdrop},
\begin{equation}\label{eq:kernel-lower}
 \tfrac32\alpha h_i^2\le T_i^++T_{i+1}^-+(C_*+2F_0)Y_i^2 .
\end{equation}
The reverse estimate follows from $\abs{T_t}\le C_*h_t^2$, $Y_i\le h_i$, and $h_{i+1}\lesssim h_i$. Combining this with $w_i\asymp h_i^2$ gives \eqref{eq:speed-split}. The recursion and decrease estimates above use only the local twice continuous differentiability of $f$ and the interval descent condition.

\subsection{Descent arcs of analytic functions}\label{app:arc-curvature}

\begin{lemma}\label{lem:arc-curvature}
Suppose $\phi$ is real-analytic in a neighborhood of a closed ball $U\subset\R^p$, and set
\[
 Y(x)=\norm{\nabla\phi(x)},\qquad
 \nu^\pm(x)=\max_{\norm{\xi}=1}[\pm\xi^\top\nabla^2\phi(x)\xi]_+ .
\]
Let $0<\eta\le1$ be given. Suppose $u:[0,L]\to U$ is an absolutely continuous curve parameterized by arc length. Along the arc, omit the argument $u(s)$. Assume that $Y(u(s))>0$ for every $s\in[0,L]$ and that $-(\phi\circ u)'\ge\eta Y$ almost everywhere. Then there exist constants $A_0,A_1>0$ depending only on $\phi,U,\eta$ such that
\begin{equation}\label{eq:arc-curvature}
 -A_0-A_1\int_0^L\frac{\nu^+}{Y}\dd s
 \le \log\frac{Y(u(L))}{Y(u(0))}
 \le A_0+A_1\int_0^L\frac{\nu^-}{Y}\dd s .
\end{equation}
\end{lemma}

When moving in the direction of the negative gradient, set $n=\nabla\phi/Y$; direct differentiation gives $(\log Y)'=-n^\top\nabla^2\phi\,n/Y$. The lemma allows the tangent vector to deviate from the negative gradient direction. In that case the derivative involves mixed terms of the Hessian, and we compare the gradients at the two endpoints of the whole arc.

\begin{proof}
We first prove the right-hand inequality. Along the arc write $Y(s)=Y(u(s))$ and set $Q=\int_0^L(\nu^-/Y)\dd s$. It suffices to give a uniform upper bound for $Y(L)/Y(0)$ when $Q$ is sufficiently small.

Suppose for contradiction that for every $q_0>0$, $Y(L)/Y(0)$ is unbounded on arcs with $Q\le q_0$. Then for every positive integer $m$ there is such an arc along which the gradient norm doubles at least $m$ times in succession. To compare points near these times, take a common reference value $c_1$, and set $v=\abs{\phi(x)-c_1}$, $b=Y(x)$. After linearizing $\phi$ at $x$, the shortest displacement length needed to reach the reference value is $r=v/b$.

Taking $q_0$ sufficiently small, one can select from these arcs arbitrarily long sequences of points such that $b$ increases successively by a factor of two, $v$ increases or decreases successively by a factor of two, and the points satisfy the distance and negative-curvature constraints of \eqref{eq:ratio-fiber} at scale $r$. We first prove a uniform upper bound on the number of terms in such a sequence, and then explain how to select points along an arc. The key to the upper bound is that when the negative curvature is sufficiently small, the above changes of $b$ and $v$ force the unit gradient direction on an auxiliary curve to keep turning, while definability bounds its total variation.

\lead{Logarithmic derivative of a univariate function.} Below we use the definability tools of Appendix \ref{app:path} only for the auxiliary sets and the chosen sections. Each subdivision is carried out within the corresponding parameter family, with a uniform upper bound on the number of pieces. The restricted analytic structure $\mathbb R_{\mathrm{an}}$ is polynomially bounded~\cite[Theorem 13.12, p.~118]{Speissegger2026}. Thus for every definable $g\colon\mathbb R\to\mathbb R$ there is an integer $m\ge0$ such that $\abs{g(t)}\le t^m$ for all sufficiently large $t$. For an application of the univariate subanalytic Puiseux expansion to a gradient inequality, see Kurdyka~\cite[pp.~775--776]{Kurdyka1998}.

Let $g$ belong to a definable family of univariate functions whose members have bounded domains. The domain can be divided into points and open intervals such that on each interval $I$,
\begin{equation}\label{eq:relative}
 \operatorname{dist}(t,\partial I)\,\abs{g'(t)}\le M\abs{g(t)} ,
\end{equation}
where $\operatorname{dist}(t,\partial I)$ is the distance from $t$ to the nearer endpoint, and $M\ge1$ depends only on the family.

First subdivide so that $g$ is continuously differentiable and is either identically zero or nowhere zero on each piece. Subdivide the latter intervals further so that $g'/g$ has constant sign and monotone absolute value. If there were no uniform $M$, then for arbitrarily large $s$ one could definably select a member, an interval, and a point $t$ such that $d\abs{g'(t)/g(t)}>s$, where $d=\operatorname{dist}(t,\partial I)$. Moving distance $d/2$ from $t$ toward the side where $\abs{g'/g}$ does not decrease and integrating $\abs{g'/g}$ shows that the ratio of the larger to the smaller value of $\abs{g}$ at the two endpoints is at least $\exp(s/2)$. This ratio is a definable function of $s$, contradicting polynomial boundedness. For vector-valued functions, take a common subdivision coordinate by coordinate; subdividing only decreases the distance to the endpoint, so the same estimate holds for the Euclidean norm.

\lead{Reference values and arc length.} Ding~\cite[Section 6.1, equations (6.1)--(6.3)]{Ding2026} selected a point of minimal gradient norm on each level set and obtained finitely many reference values by monotone subdivision. To let all radii with the same center share a set of reference values, we include the distance to the center as well. Given $y\in U$, for each $t\in\phi(U)$, definably select among the points $x\in U$ with $\phi(x)=t$ a point $x(t)$ minimizing $\norm{x-y}Y(x)$. Apply \eqref{eq:relative} to $x(t)-y$, and let $F_y$ be the set consisting of the interval endpoints and the isolated points from the subdivision. On each open interval, $\phi(x(t))=t$ gives $1\le Y(x(t))\norm{x'(t)}$. Combining this with \eqref{eq:relative} and minimality gives
\begin{equation}\label{eq:center-values}
 \operatorname{dist}(\phi(x),F_y)\le H_0\norm{x-y}Y(x),\qquad x\in U .
\end{equation}
Both the constant $H_0\ge1$ and the upper bound on the number of elements of $F_y$ are independent of the center.

When $v/b$ is much smaller than the ball radius, the corresponding arc length is also small. For any $c_1\in\R$, $R>0$, and $0<\delta<1/2$, the part of the arc satisfying
\[
 \norm{u-y}\le R,\qquad 0<\abs{\phi(u)-c_1}\le\delta RY
\]
has total length $O(\delta(1+\abs{\log\delta})R)$, uniformly in $y,c_1,R,\delta$ and the choice of sign.

Fix $\sigma=\pm1$. For $v>0$, consider points $x\in U$ on the level set $\phi(x)=c_1+\sigma v$ satisfying $\norm{x-y}\le R$ and $v\le\delta RY(x)$. If such a point exists, definably select among them the point $x(v)$ minimizing $Y$. Let $E$ be the domain of $x(v)$. Changing variables along the original arc by the function value, the arc length under this sign is at most
\[
 \frac{R}{\eta}\int_E\frac{\dd v}{R Y(x(v))}.
\]
Here we use $\min Y>0$ along the arc and $-(\phi\circ u)'\ge\eta Y$; the change of variables accounts for all arc pieces entering and leaving the ball. Since $\phi\circ u$ is strictly decreasing, the finitely many exceptional levels and subdivision endpoints have preimages of measure zero.

On each smooth piece of $x(v)$, choose a coordinate with maximal $\abs{x_j'}$ and subdivide so that $j$ is fixed. Use $t=(x_j-y_j)/R\in[-1,1]$ as parameter. By $1\le Y\norm{x'}\le\sqrt p\,Y\abs{x_j'}$, $t$ has nonvanishing derivative and is strictly monotone. Its inverse $v(t)$ is definable and continuously differentiable. The absolute Jacobian below covers both orientations. Treating $y,c_1,R,\delta,\sigma$ all as parameters, apply \eqref{eq:relative} to $v(t)$. On each resulting interval $I$,
\[
 \frac{\abs{v'(t)}}{RY(x(v(t)))}\le
 \min\left\{\sqrt p,\delta\frac{\abs{v'(t)}}{v(t)}\right\}
 \le\min\left\{\sqrt p,\frac{M\delta}{\operatorname{dist}(t,\partial I)}\right\}.
\]
Use the first term on the part within distance $\delta$ of the endpoints, and integrate the second term on the rest. The constants and the number of pieces are uniform in $y,c_1,R,\delta,\sigma$. Since $I\subset[-1,1]$ and the number of pieces is uniformly bounded, summing over the two signs gives the arc-length bound. Fix $\delta$ sufficiently small so that this bound is less than $R/8$, and set $H_1=1/\delta$.

\lead{Bounding the length of the sequence of points.} Fix $y\in U$, $c_1\in\R$, and $\sigma=\pm1$. Consider the points $x\in U$ satisfying
\begin{equation}\label{eq:ratio-fiber}
 b=Y(x)>0,\quad\phi(x)=c_1+\sigma v,\quad v>0,\quad
 r=v/b,\quad \norm{x-y}\le H_1r,\quad r\nu^-(x)\le\epsilon b .
\end{equation}
We prove that there exist uniform $\epsilon_0>0$, $D>1$, and an integer $P$ such that for any $0<\epsilon\le\epsilon_0$, any sequence of such points whose consecutive terms satisfy
\begin{equation}\label{eq:ratio-sequence}
 (v_{j+1}/v_j)^{-\sigma}\ge D,\qquad b_{j+1}/b_j\ge D
\end{equation}
has at most $P$ terms. Here $\sigma=1$ corresponds to $v_j$ decreasing successively, and $\sigma=-1$ to $v_j$ increasing successively. The sequence $r$ is not required to be monotone.

Project \eqref{eq:ratio-fiber} onto the $(r,b)$-plane and take a cell decomposition with base $r$. In each cell, after fixing $r$, the values of $b$ form an interval or a point, called the fiber of the cell over $r$. The decomposition and selections below are all carried out in the same definable family with parameters $(y,c_1,\sigma,\epsilon)$.

If $b_1<b_2$ lie in the same fiber, then for $b\in[b_1,b_2]$ definably select a point $x(b)$ satisfying \eqref{eq:ratio-fiber}, with $r,b_1,b_2$ also treated as parameters. The selected curve lies in a ball of radius $H_1r$, and coordinatewise monotone subdivision shows that the total length of the smooth pieces is $O(r)$. On each open piece, from $\phi(x(b))=c_1+\sigma rb$ we get $\norm{x'(b)}\ge r/b$, so summing the integrals over these pieces gives $r\log(b_2/b_1)\lesssim r$. Thus the ratio of any two $b$-values in the same fiber has a uniform upper bound $D_0$.

In each cell, definably select from each fiber a value $b=B(r)$ and the corresponding point $x(r)$, and set $V=rB$. Within the same fiber, $b$ and $v$ differ from $B$ and $V$ by at most factors $D_0$. Thus it suffices to divide the section into a uniformly bounded number of smooth pieces such that on each piece $B$ and $V^{-\sigma}$ have opposite monotonicity, or the ratio of any two values of one of them has a uniform upper bound.

Subdivide according to the signs of the derivatives of $B$ and $V^{-\sigma}$; only the case where both derivatives have the same sign and are nonzero needs consideration. Compare the two logarithmic derivatives with respect to $r$, $B'/B$ and $V'/V$. After further subdivision, on each piece take $t=B(r)$ if $\abs{B'(r)/B(r)}\le\abs{V'(r)/V(r)}$, and $t=V(r)$ otherwise (in case of equality take $t=B(r)$). The chosen function is strictly monotone on each open piece and has nonvanishing derivative. Its inverse is definable and continuously differentiable, even on decreasing pieces. With $\dot g=t g^\prime(t)$, one of $\dot B/B$ and $\dot V/V$ equals $1$ and the other has absolute value at least $1$. The change of variable preserves the relative signs of the derivatives of $B$ and $V^{-\sigma}$. Since $B$ and $V^{-\sigma}$ vary in the same direction, we obtain
\[
 \sigma\frac{\dot B}B\frac{\dot V}V\le-1 .
\]
Along the section set $n=\nabla\phi(x)/B$ and $\zeta=\dot x/r$. From $\phi(x)=c_1+\sigma V$ we get $\inner{n}{\zeta}=\sigma\dot V/V$. Differentiating $\nabla\phi(x)=Bn$ and taking the inner product with $\zeta$ gives
\begin{equation}\label{eq:ratio-sign}
 \sigma\frac{\dot B}B\frac{\dot V}V+\inner{\dot n}{\zeta}
 =\frac rB \zeta^\top\nabla^2\phi(x)\zeta\ge-\epsilon\norm{\zeta}^2 .
\end{equation}
Apply \eqref{eq:relative} to $x(t)-y$. If $t_1,t_2$ lie in the same resulting interval and $t_2>4t_1>0$, then for $2t_1\le t\le t_2/2$, the distance from $t$ to either endpoint of the interval is at least $t/2$, so
\[
 \norm{\zeta}\le 2M\norm{x-y}/r\le 2MH_1=:C_1 .
\]
The constant $C_1$ is uniform for $0<\epsilon\le1$. Take $0<\epsilon_0\le1$ such that $\epsilon_0 C_1^2\le1/2$. When $\epsilon\le\epsilon_0$, \eqref{eq:ratio-sign} gives $\inner{\dot n}{\zeta}\ge1/2$, hence $\norm{\dot n}\ge 1/(2C_1)$. On this interval, every time $t$ doubles, the total variation of the unit gradient direction $n$ has a uniform positive lower bound. Along this auxiliary curve, every coordinate of $n$ is bounded, and monotone subdivision gives a uniform upper bound on the total variation. Therefore
\[
 \log\frac{t_2}{4t_1}\le 2C_1\int_{2t_1}^{t_2/2}\norm{n'(t)}\dd t\lesssim1 .
\]
Hence the ratio of parameters on the same piece has a uniform upper bound $D_1\ge4$.

Take $D>D_0^2D_1$. If two terms of the sequence lie on the same piece, then after passing to the section both $B$ and $V^{-\sigma}$ increase by at least the factor $D/D_0^2$. This contradicts either the opposite monotonicity of the two or the bound $D_1$ on the ratio of one of them. For cells with a single-point base and for isolated points obtained by subdivision, use the comparison at fixed $r$ directly. The number of pieces is uniformly bounded, so the required $P$ exists.

\lead{Selecting points along the original arc.} Suppose $Q\le q_0=\epsilon_0/(8H_0)$. For each nonnegative integer $k$ with $2^kY(0)<Y(L)$, take the last time at which $Y$ reaches $2^kY(0)$. These times are strictly increasing in $k$, and after each such time $Y$ stays at least at the corresponding level. If $Y(L)/Y(0)$ is unbounded for such arcs, one obtains arbitrarily many such times.

As long as there are sufficiently many times, one can select a central time $s_*$ and any prescribed number of times on one side such that their distances to $s_*$, ordered increasingly, at least double successively. In each round, take the current earliest and latest times as endpoints, divide the interval into eight equal parts, keep all times in the part containing the most times, and record the original endpoint farther from that part. Initially $2\cdot8^m$ times suffice to repeat $m$ rounds. If the interval length in a round is $l$, the endpoint recorded in that round is at distance at least $3l/8$ from every time finally retained, whereas the endpoint recorded in the next round and every time finally retained lie in the same subinterval of length $l/8$. Choose any $s_*$ among the finally retained times, and retain at least half of the endpoints on one side.

Take $y=u(s_*)$. Since $\phi\circ u$ is strictly decreasing, there are at most $\# F_y$ times at which the function value falls exactly in $F_y$. After removing them, since $\# F_y$ is uniformly bounded, one can still select arbitrarily many times $s_0<\cdots<s_N$ whose function values share the same nearest reference value $c_1\in F_y$ and have the same sign of difference from $c_1$; denote this sign by $\sigma$. In case of a tie, take the smaller one. By monotonicity, the reference value and sign remain unchanged between these times.

Set $v(s)=\abs{\phi(u(s))-c_1}$, $v_j=v(s_j)$, $b_j=Y(s_j)$. Write
\[
 I_j=[s_j,s_{j+1}],\qquad R_j=\max\{\abs{s_j-s_*},\abs{s_{j+1}-s_*}\}.
\]
Then $\abs{I_j}\ge R_j/2$. On $I_j$ we have $\norm{u-y}\le R_j$ and $Y\ge b_j$, so \eqref{eq:center-values} gives $v\le H_0R_jY$. Hence
\[
 \abs{v_{j+1}-v_j}\ge\eta b_j R_j/2\ge\eta v_j/(2H_0),
 \qquad (v_{j+1}/v_j)^{-\sigma}\ge\Lambda:=1+\eta/(2H_0).
\]
In $I_j$, the part where $v\le\delta R_jY$ has length at most $R_j/8$. When $v\nu^->\epsilon_0Y^2$, we have $\nu^-/Y>\epsilon_0/(H_0R_j)$, so this part has length at most $H_0R_jQ/\epsilon_0\le R_j/8$. Choose any point in the remaining part and denote its $v,Y$ by $\widetilde v_j,\widetilde b_j$. Here $r=\widetilde v_j/\widetilde b_j>\delta R_j$, so this point satisfies \eqref{eq:ratio-fiber} with $\epsilon=\epsilon_0$. By monotonicity of $v$,
\[
 b_j\le\widetilde b_j\le\frac{\max\{v_j,v_{j+1}\}}{\delta R_j}
 \le\frac{H_0}{\delta}\,b_{j+1}.
\]
Take every $h$-th index. Since $b_{j+1}\ge2b_j$ and $\widetilde v_j$ lies between $v_j$ and $v_{j+1}$, the two ratios in \eqref{eq:ratio-sequence} are at least $\Lambda^{h-1}$ and $2^{h-1}\delta/H_0$, respectively. Choose an integer $h\ge2$ so that both exceed $D$, and then take $N>hP$ to obtain a contradiction.

Hence when $Q\le q_0$, $Y(L)/Y(0)$ is uniformly bounded. In the general case, cut the arc at most $1+Q/q_0$ times according to the cumulative integral and add the logarithms piece by piece to obtain the right-hand estimate. Applying it to the reversed arc and to $-\phi$ yields the left-hand estimate.
\end{proof}

\subsection{Comparison of two and three steps on a discrete trajectory}\label{app:pair}

\lead{Selecting a contiguous interval.} Among step numbers $a,\ldots,b-1$, take
\[
 \mathcal I=\{t:T_t^++T_{t+1}^-<\alpha h_t^2/2\}.
\]
By \eqref{eq:kernel-lower}, on $\mathcal I$ we have $h_t\asymp Y_t>0$. For any $t\in\mathcal I$, both $R_t(1)$ and $R_{t+1}(-1)$ from Appendix \ref{app:dissipation} are less than $\alpha h_t^2/2$. By \eqref{eq:strict-raw} we get $R_{t+1}(1)<0$ and $R_t(-1)<0$. Hence $T_s^+=0$ for all $s\ge t+1$, and $T_s^-=0$ for all $s\le t$.

If $w_i=0$, then $h_i=0$, so $R_i(1)=0$ and the state remains stationary thereafter. By \eqref{eq:strict-raw}, once $R_t(1)$ is strictly negative it stays strictly negative, so there is no step in $\mathcal I$ before it either. If all step decreases are positive, then for any two steps $p<q$ in $\mathcal I$, whenever $p<t<q$ we have $T_t^+=T_{t+1}^-=0$ and $h_t>0$, so $t\in\mathcal I$. Hence $\mathcal I$ is either empty or a contiguous interval.

If $\mathcal I=[l,r]$ is nonempty, then
\begin{equation}\label{eq:outside-I}
 w_t\asymp T_t^+\quad(t<l),\qquad w_t\asymp T_{t+1}^-\quad(t>r).
\end{equation}
Indeed, for $t<l$ we have $T_{t+1}^-=0$, and for $t>r$ we have $T_t^+=0$. In both cases $t\notin \mathcal I$, and combining \eqref{eq:Tcompare} and \eqref{eq:speed-split} gives the estimate. If $l>a$, then $w_l\lesssim w_{l-1}$. If $r+1<b$, then $h_r\lesssim Y_r\le Y_{r+1}+C\eps h_r$, and shrinking the ball gives $w_r\lesssim w_{r+1}$.

\lead{Reduction on the kernel.} Let $E=\ker H$ and $\xi_t=\Pi(x_t-z)$. Call the component of a vector on the orthogonal complement $E^\perp$ its normal component. Since $H$ is invertible on $E^\perp$, the implicit function theorem guarantees an analytic map $\psi:E\to E^\perp$ near the origin of $E$ such that
\[
 y(\xi)=z+\xi+\psi(\xi),\qquad
 (I-\Pi)\nabla f(y(\xi))=0,\qquad \psi(0)=0,\quad \psi'(0)=0 .
\]
Define the reduced function $\phi(\xi)=f(y(\xi))$; then $\nabla\phi(\xi)=\Pi\nabla f(y(\xi))$ and $\nabla^2\phi(0)=0$. The difference between $y(\xi_t)$ and $x_t$ lies in $E^\perp$. Along the segment connecting the two points, the average derivative of the normal gradient with respect to the normal variables is close to the invertible matrix $H|_{E^\perp}$. Since the normal gradient at $y(\xi_t)$ is zero, \hypertarget{normal-distance}{$\norm{x_t-y(\xi_t)}\lesssim\norm{(I-\Pi)g_t}\le h_t$}. Since the first-order normal term on the graph vanishes and $\Pi H=0$,
\begin{equation}\label{eq:reduced}
 \abs{\mathcal V_t-\phi(\xi_t)}\lesssim h_t^2,\qquad
 \norm{\Pi g_t-\nabla\phi(\xi_t)}\lesssim\eps h_t .
\end{equation}
Here the ball is taken sufficiently small so that $\norm{\nabla^2 f-H}\le\eps$ on the segments above and $\norm{\nabla^2\phi}\le\eps$ on the corresponding small ball in the kernel. Thus, for $t\in \mathcal I$, $\norm{\nabla\phi(\xi_t)}\asymp Y_t\asymp h_t$. If $\phi$ is constant, $\mathcal I$ must be empty. This also includes the case $E=\{0\}$, where we adopt the convention $\nu^\pm=0$.

\lead{Connecting the endpoints of the blocks.} For $i,j\in \mathcal I$ with $i<j$, we first prove
\begin{equation}\label{eq:inside-I}
 w_j\lesssim e^{A S^-(i,j)}w_i,\qquad w_i\lesssim e^{A S^+(i,j)}w_j .
\end{equation}
By \eqref{eq:Zdrop}, the absolute value of the difference of consecutive $\log Y_t$ inside $\mathcal I$ is $O(\eps)$. First fix a sufficiently large integer $J$, and then take $\eps J$ sufficiently small so that within a block of length at most $2J$, the values $Y_t$ differ by at most a factor of two. Then the $h_t$ also differ only by a fixed factor independent of $J$. If $j-i<J$, the conclusion follows from $w_t\asymp h_t^2$.

Otherwise divide $[i,j]$ into blocks of $J$ steps, merging the final part of fewer than $J$ steps into the preceding block. Denote each block by $[p,p+N]$, where $J\le N\le2J$. By \eqref{eq:reduced},
\[
 \phi(\xi_p)-\phi(\xi_{p+N})\ge c\sum_{t=p}^{p+N-1}h_t^2-O(h_p^2+h_{p+N}^2)
 \ge(c_2N-C_3)Y_p^2\ge c_2NY_p^2/2 .
\]
The last step only requires $c_2J\ge2C_3$.

With the step number as parameter, connect the projections $\xi_p,\xi_{p+N}$ of the block endpoints by line segments in order, obtaining a polygonal line $\Gamma$. Within the block, $\norm{\dot\Gamma}\lesssim Y_p$, and $\sup_{u,v\text{ on the chord}}\norm{\nabla\phi(u)-\nabla\phi(v)}$ is $O(\eps N Y_p)$, so $-\inner{\nabla\phi(\Gamma)}{\dot\Gamma}$ differs from the block average by $O(\eps N Y_p^2)$. Taking $\eps J$ sufficiently small gives
\[
 -\inner{\nabla\phi(\Gamma)}{\dot\Gamma}\gtrsim Y_p^2,\qquad
 \norm{\dot\Gamma}\asymp\norm{\nabla\phi(\Gamma)}\asymp Y_p .
\]
Reparameterizing the whole polygonal line by arc length, the two inequalities above ensure that it satisfies the descent condition of Lemma \ref{lem:arc-curvature}. Apply the lemma and then change back to the step number. Since $\norm{\dot\Gamma}/\norm{\nabla\phi(\Gamma)}$ is uniformly bounded,
\[
 \log(Y_j/Y_i)\le C_4+C_5\int_i^j\nu^-(\Gamma(s))\dd s,\qquad
 \log(Y_i/Y_j)\le C_4+C_5\int_i^j\nu^+(\Gamma(s))\dd s .
\]
Here $C_4$ is independent of the number of blocks, because the lemma is applied only once to the whole polygonal line.

\lead{Comparing the two Hessians.} In $E\oplus E^\perp$, write
\[
 \nabla^2f(y(\xi))=
 \begin{pmatrix}D_1&D_2\\D_2^\top&D_3\end{pmatrix}
 =R^\top\operatorname{diag}(\nabla^2\phi,D_3)R,\qquad
 R=\begin{pmatrix}I&0\\D_3^{-1}D_2^\top&I\end{pmatrix}.
\]
The identity follows from $\nabla^2\phi=D_1-D_2D_3^{-1}D_2^\top$, obtained by differentiating the normal equation. Here $R,R^{-1}$ are uniformly bounded, and the eigenvalues of $D_3$ stay away from zero with fixed numbers of positive and negative eigenvalues.

If the $k$-th largest eigenvalue of a symmetric matrix is positive, pull back the space spanned by its first $k$ eigenvectors by $R^{-1}$; by the minimax principle, the $k$-th largest eigenvalue after the congruence is at least $\norm{R^{-1}}^{-2}$ times the original value. Applying the congruence by $R^{-1}$ gives the reverse estimate, and Sylvester's law of inertia ensures that the numbers of signs are unchanged. Repeating the argument for the negatives compares the negative parts as well. Hence the absolute values of the positive and negative eigenvalues of $\nabla^2\phi$ are respectively of the same order as the absolute values of the corresponding ordered eigenvalues of $\nabla^2 f(y(\xi))$ that tend to zero.

Analyticity ensures that the Hessian is locally Lipschitz. By perturbation bounds for ordered eigenvalues and the \hyperlink{normal-distance}{normal distance bound} $\norm{x_t-y(\xi_t)}\lesssim h_t$,
\begin{equation}\label{eq:curvature-swap}
 \nu^\pm(\xi_t)\lesssim\kappa_t^\pm+h_t,\qquad
 \kappa_t^\pm\lesssim\nu^\pm(\xi_t)+h_t .
\end{equation}
If $s\in[t,t+1]$, then $\norm{\Gamma(s)-\xi_t}\lesssim Jh_t$. Hence $\nu^\pm(\Gamma(s))\lesssim\kappa_t^\pm+C_Jh_t$, where the constant $C_J$ may depend on $J$. By Lemma \ref{prop:path}, $\sum_{i\le t<j}h_t\lesssim1$. Thus, when replacing the curvature on the polygonal line by the curvature at the iterates, the cumulative error has a uniform upper bound. Substituting back into the integral estimate and comparing the two endpoints using $Y_t^2\asymp w_t$ yields \eqref{eq:inside-I}.

\lead{Comparison of any two steps.} Take any $a\le i<j<b$. For $t\notin \mathcal I$, the definition of $\mathcal I$ gives $w_t\lesssim T_t^++T_{t+1}^-$. If $j\notin \mathcal I$, then $T_j^+\le T_i^+\lesssim w_i$ gives $w_j\lesssim w_i+T_{j+1}^-$. If $j\in \mathcal I=[l,r]$, take $p=\max\{i,l\}$. When $i<l$, \eqref{eq:outside-I} and the adjacent comparison at the left endpoint give
\[
 w_p=w_l\lesssim w_{l-1}\asymp T_{l-1}^+\le T_i^+\lesssim w_i .
\]
When $p<j$, apply \eqref{eq:inside-I} to $p,j$ to obtain $w_j\lesssim e^{A S^-(i,j)}w_i$. When $p=j$, use $w_p\lesssim w_i$ directly.

For the reverse comparison, if $i\notin \mathcal I$, then $T_{i+1}^-\le T_{j+1}^-\lesssim w_j$, so $w_i\lesssim T_i^++w_j$. If $i\in \mathcal I=[l,r]$, take $p=\min\{j,r\}$. When $j>r$, the adjacent comparison at the right endpoint gives
\[
 w_p=w_r\lesssim w_{r+1}\asymp T_{r+2}^-\le T_{j+1}^-\lesssim w_j .
\]
If $p>i$, apply \eqref{eq:inside-I} to $i,p$ again. Combining the estimates above gives
\[
 w_j\lesssim e^{A S^-(i,j)}w_i+T_{j+1}^-,\qquad
 w_i\lesssim e^{A S^+(i,j)}w_j+T_i^+ .
\]
When $j>i+1$, apply the first inequality to $i,j-1$ and then use $w_j\lesssim w_{j-1}$ to replace $T_{j+1}^-$ by $T_j^-$. In the adjacent case, use the single-step bound directly. This proves \eqref{eq:pair}.

\lead{Comparison of three steps.} Take $a\le i<j<k<b$. By \eqref{eq:energybounds}, \eqref{eq:w} and \eqref{eq:T}, we have $\abs{T_t}\lesssim w_t$ for $a\le t<b$. Monotonicity gives $T_j^-\le T_k^-\lesssim w_k$ and $T_j^+\le T_i^+\lesssim w_i$. Applying the first inequality of \eqref{eq:pair} to $i,j$ and the second to $j,k$ yields
\[
 w_j\lesssim e^{A S^-(i,j)}w_i+w_k,\qquad
 w_j\lesssim e^{A S^+(j,k)}w_k+w_i .
\]
Taking the smaller bound gives part (1) of Theorem \ref{thm:speed} with a uniform $M\ge1$. The lower bounds on the two curvature sums follow by taking logarithms.\qed

\subsection{Time scales within a stage and convergence criterion}\label{app:timescales}

\lead{Second-order stage.} Write $y=x_i-z$. From $g_i=Hy+O(\norm y^2)$ and $HH^\dagger H=H$,
\[
 \tfrac12 g_i^\top H^\dagger g_i=f(x_i)-f(z)+O(d_i^3),\qquad Y_i^2=O(d_i^4).
\]
Since $\abs{T_i-Z_i}\le F_0Y_i^2$, we have $T_i=\mathcal V_i-f(z)+O(d_i^3)$. At order two, $D_i\asymp d_i^2$. By $D_i\lesssim d_i h_i$ and $h_i\lesssim d_i$ from Lemma \ref{lem:radial}, we get $w_i\asymp d_i^2$. Absorbing $Y_i^2$ in \eqref{eq:speed-split} yields the conclusion.

\lead{Path lengths and step counts at the two ends of a higher-order stage.} Suppose $e>2$. For $a\le i<b$, set $r=\max\{d_i,d_{i+1}\}$. By the constant-sign condition and \eqref{eq:stage}, $w_i\lesssim r^e$. Hence $\abs{d_{i+1}-d_i}\lesssim r^{e/2}=o(r)$, so adjacent radii are comparable. Using the radial estimate then gives
\begin{equation}\label{eq:high-bounds}
 d_i^{2e-2}\lesssim w_i\lesssim d_i^e,\qquad
 T_a^+\lesssim d_a^e,\quad T_b^-\lesssim d_b^e .
\end{equation}
Here the right endpoint uses $\abs{T_b}\lesssim h_b^2\lesssim h_{b-1}^2$.

If $T_t>0$, then $T_{i+1}^+>0$ for $a\le i<t$. If $T_t<0$, then $T_i^->0$ for $t\le i<b$. Retaining $\gamma w_i$ in the corresponding recursion gives
\[
 \begin{aligned}
 T_t>0,\quad a\le i<t&\ \Longrightarrow\ \gamma w_i\le q^{i-a+1}T_a^+,\\
 T_t<0,\quad t\le i<b&\ \Longrightarrow\ \gamma w_i\le q^{b-i}T_b^- .
 \end{aligned}
\]
Sum the geometric series using $\norm{\Delta X_i}\lesssim\sqrt{w_i}$. In the first case, the path length from $a$ to $t$ is $O(d_a^{e/2})=o(d_a)$, and along it the radius is uniformly asymptotic to $d_a$. In the second case, the path length from $t$ to $b$ is $O(d_b^{e/2})=o(d_b)$, and along it the radius is uniformly asymptotic to $d_b$. Here the radii of the respective endpoints are sent to zero.

Applying the lower bound in \eqref{eq:high-bounds} to steps $t-1$ and $t$ respectively gives
\[
 T_t>0\ \Longrightarrow\ t-a\le\frac{\log\tau_a+O(1)}{\log(1/q)},\qquad
 T_t<0\ \Longrightarrow\ b-t\le\frac{\log\tau_b+O(1)}{\log(1/q)} .
\]
When $t$ is the corresponding endpoint, the number of steps is zero. Taking $C_0$ in Proposition \ref{prop:scales} sufficiently large, all remaining states must satisfy $T_i=0$.

\lead{Reduced function and smallest characteristic order.} Keep the notation of Appendix \ref{app:pair} and set $G(\xi)=\phi(\xi)-f(z)$. As long as $z$ has a positive- or negative-side characteristic order, the degree of the lowest nonzero homogeneous term of $G$ at the origin equals $e_{\min}$.

Fix $\sigma\in\{+1,-1\}$ and take any characteristic order $\ell$ on the corresponding side. Take the curve $\Gamma$ given by Lemma \ref{lem:arc}, and set $\bar\xi_\rho=\Pi\Gamma(\rho)$. At $z+\Gamma(\rho)$, the gradient norm is $O(\rho^{\ell-1})$. By the \hyperlink{normal-distance}{normal distance bound} in Appendix \ref{app:pair}, this point is at distance $O(\rho^{\ell-1})$ from $y(\bar\xi_\rho)$. The difference of the two points lies in $E^\perp$, and the normal gradient at $y(\bar\xi_\rho)$ is zero, so the function values differ by $O(\rho^{2\ell-2})$. Then the local Lipschitz property of the gradient and $\psi(\xi)=O(\norm{\xi}^2)$ give
\begin{equation}\label{eq:projected-arc}
 \norm{\bar\xi_\rho}\sim\rho,\qquad
 \sigma G(\bar\xi_\rho)\sim A\rho^\ell,\qquad
 \norm{\nabla G(\bar\xi_\rho)}\lesssim\rho^{\ell-1},\qquad A>0 .
\end{equation}
Hence $G$ is not identically zero. Let $m_0$ be the degree of the lowest nonzero homogeneous term. From $G(\bar\xi_\rho)=O(\rho^{m_0})$ we get $m_0\le\ell$. This holds for every characteristic order on both sides, so $m_0\le e_{\min}$.

Conversely, $\nabla\phi(0)=0$ and $\nabla^2\phi(0)=0$ imply $m_0\ge3$. Take a unit vector $u\in E$ for which this homogeneous term is nonzero; then as $t\downarrow0$,
\[
 f(y(tu))-f(z)=G(tu)=a t^{m_0}+O(t^{m_0+1}),\qquad a\ne0 .
\]
At this point $\norm{y(tu)-z}\sim t$, $\nabla f(y(tu))=\nabla\phi(tu)=O(t^{m_0-1})$, and $\inner{y(tu)-z}{\nabla f(y(tu))}=t\,\mathrm d G(tu)/\mathrm dt$. By \eqref{eq:char}, $m_0$ is a characteristic order with sign corresponding to that of $a$, so $m_0=e_{\min}$. Hence
\[
 \norm{\nabla\phi(\xi)}\lesssim\norm{\xi}^{e_{\min}-1},\qquad
 \norm{\nabla^2\phi(\xi)}\lesssim\norm{\xi}^{e_{\min}-2}.
\]

\lead{Single-step decrease at the smallest characteristic order.} The segment connecting $x_i$ and $y(\xi_i)$ has length $O(h_i)$, and on it $\norm{\Pi\nabla^2 f}=O(d_i)$. Applying the gradient estimate above to $\xi_i$ gives
\[
 Y_i\lesssim d_i^{e_{\min}-1}+d_i h_i .
\]
Substituting into \eqref{eq:speed-split} and absorbing $O(d_i^2w_i)$, then using $D_i\lesssim d_i h_i$, gives
\begin{equation}\label{eq:high-sandwich}
 T_i-T_{i+1}+D_i^2/d_i^2\lesssim w_i
 \lesssim T_i-T_{i+1}+d_i^{2e_{\min}-2} .
\end{equation}
If $e=e_{\min}$, then $d_i^{2e_{\min}-2}\asymp D_i^2/d_i^2$, so the upper and lower bounds are of the same order. After omitting the two ends, $T$ is identically zero in the remaining interval, so every step satisfies $w_i\asymp D_i^2/d_i^2$. Summing the upper bound in \eqref{eq:high-sandwich} over the original interval and using $d_i\lesssim d_p$ and $d_p^{2e-2}\asymp D/\tau$ gives
\[
 W\lesssim T_a-T_b+nD/\tau\lesssim w_a+w_{b-1}+nD/\tau .
\]
The last step uses $\abs{T_a}\lesssim h_a^2\asymp w_a$ and $\abs{T_b}\lesssim h_b^2\lesssim h_{b-1}^2\asymp w_{b-1}$. Combining this with $W\le D$ gives the upper bound in \eqref{eq:edge-drop}. The lower bound follows from Proposition \ref{prop:drop} and $W\ge\max\{w_a,w_{b-1}\}$.

\lead{The two time scales.} Take any two times $i<j$ in the original interval $[a,b]$ and set $r=\max\{d_i,d_j\}$. By \eqref{eq:segmentsum}, all intermediate points satisfy $d_t\lesssim r$, and $\sum_{t=i}^{j-1}h_t\lesssim r$. Applying the same formula in reverse on a negative segment, since for each pair of adjacent points we take the larger of the two residuals, gives the same upper bound. Combining $\norm{\nabla^2\phi(\xi_t)}\lesssim r^{e_{\min}-2}$ and \eqref{eq:curvature-swap},
\[
 S^+(i,j)+S^-(i,j)\lesssim(j-i)r^{e_{\min}-2}+r .
\]
If steps $i$ and $j$ both lie in the interval after omitting the two ends, then $T_i=T_j=0$. When $j-i\le C_1 r^{2-e_{\min}}$, the inequality above gives a uniform upper bound on the cumulative curvature. For any fixed $C_1>0$, \eqref{eq:pair} gives $w_i\asymp w_j$, proving \eqref{eq:duration}.

\lead{Criterion for geometric convergence.} Under the conditions of Theorem \ref{thm:convergence}, take $z=x_*$. If $\sum_{i\ge k_0}\kappa_i^+<\infty$, then $S^+(i,j)$ is uniformly bounded. In the second inequality of \eqref{eq:pair}, fix a sufficiently large $i$ and let $j\to\infty$. Since $w_j\to0$, we get $w_i\lesssim T_i^+$. Using \eqref{eq:dissipation} and the step-size bound to sum the remaining path length gives the geometric upper bound. The converse follows from the local Lipschitz property of the Hessian and $\kappa_i^+\lesssim d_i$.\qed

\subsection{Rapid energy dissipation at higher characteristic orders}\label{app:higher}

Fix a stationary point $z$, take any characteristic order $e>e_{\min}$ on the positive or negative side, and let $\sigma$ denote the corresponding sign. To prove \eqref{eq:fast-drop}, we first magnify the region near the curve projection $\bar\xi_\rho$ in the kernel $E$, and then select initial values using the local invariant manifold of gradient descent. Keep the notation of Appendix \ref{app:timescales} and take $\ell=e$ in \eqref{eq:projected-arc}.

\lead{Local magnification.} Set $M=\rho^e$. We want $G$ to change by an amount of order $M$ within a distance much smaller than $\rho$. For $1\le j\le m_0$, let $P_{j,\rho}(v)=D^jG(\bar\xi_\rho)[v,\ldots,v]/j!$ be the $j$-th homogeneous term in the expansion of $G$ at $\bar\xi_\rho$, where $D^jG$ is the $j$-th derivative. Let $\norm{P_{j,\rho}}$ denote the maximum absolute value of this term on the closed unit ball. Take
\[
 R=\min_{1\le j\le m_0}\left(\frac{M}{\norm{P_{j,\rho}}}\right)^{1/j},
 \qquad N=R^2/M ,
\]
with terms whose denominator is zero taken as infinity. Since $D^{m_0}G(0)\ne0$, we have $R\lesssim\rho^{e/m_0}=o(\rho)$. The linear term gives a length at least a constant multiple of $\rho$, the coefficients of the quadratic term tend to zero, and the coefficients of higher terms are bounded. Hence the ratio of the length given by each term to $\sqrt M$ tends to infinity, so $N\to\infty$ and $N=o(\rho^{2-e})$.

On any fixed ball, the function
\[
 P_\rho(v)=G(\bar\xi_\rho+Rv)/M
\]
has all homogeneous Taylor terms of degrees one through $m_0$ of norm at most one, and at least one of them attains norm one. The remainder and its first derivative are $O(R^{m_0+1}/M)=o(1)$. Hence, after passing to a subsequence, $P_\rho$ converges in $C^1$ to a nonconstant polynomial $P$, with $\sigma P(0)=A$. One can choose a point $v_*$ near the origin with $\nabla P(v_*)\ne0$ such that on some fixed closed ball centered at $v_*$ of radius $\delta>0$, uniformly $\sigma P_\rho\asymp1$ and $\norm{\nabla P_\rho}\asymp1$.

\lead{Local invariant manifold of gradient descent.} Fix any sufficiently small $\eta>0$ such that $\eta\norm{\nabla^2 f}<1$ near $z$. The derivative at $z$ of the map $x\mapsto x-\eta\nabla f(x)$ is $I-\eta H$. It is the identity on $E$, strictly contracts on the subspace corresponding to positive eigenvalues of $H$, and has a strictly contracting inverse on the subspace corresponding to negative eigenvalues. Hence the spectral conditions of the discrete center manifold theorem~\cite[Theorem 2.1 and the localization remark on page 2]{BergHetebrijRink2019} are satisfied. The nonlinear remainder and its first derivative both vanish at $z$, so the remainder can be smoothly cut off outside a small ball so that the upper bound on its first derivative is arbitrarily small. Taking the correction to the center coordinates in the cited theorem to be zero yields an invariant manifold of the cut-off map:
\[
 x=z+\xi+\chi(\xi),\qquad \chi:E\to E^\perp,\qquad \chi(0)=0,\quad \chi'(0)=0 .
\]
Here $\chi$ is continuously differentiable. If $E^\perp=\{0\}$, take $\chi=0$ directly.

In a fixed neighborhood of $z$, the cut-off map agrees with the original update. Hence, as long as the starting point of a step lies in this neighborhood and on the graph, the updated point also lies on the graph. Write $g_E=\Pi\nabla f(x)$ and $g_\perp=(I-\Pi)\nabla f(x)$. After one update, $\xi$ becomes $\xi-\eta g_E$, so
\[
 \eta\norm{g_\perp}=\norm{\chi(\xi-\eta g_E)-\chi(\xi)}
 \lesssim\eta\norm{g_E}.
\]
On the other hand, $\psi$ is determined by the vanishing of the normal gradient, and invertibility in the normal directions gives $\norm{\chi(\xi)-\psi(\xi)}\lesssim\norm{g_\perp}$. On the segment from $y(\xi)$ to $x$, $\norm{\Pi\nabla^2 f}=O(\norm{\xi})$, so $\norm{g_E-\nabla G(\xi)}\lesssim\norm{\xi}\norm{g_E}$. Comparing the function values on the two graphs by Taylor's formula and taking $K=0$ in Example \ref{rem:methods} gives
\[
 \abs{f(x)-f(z)-G(\xi)}\lesssim\norm{\nabla G(\xi)}^2,\qquad
 w\asymp\norm{\nabla G(\xi)}^2 ,
\]
where $w$ is the loss decrease of one step starting from $x$.

\lead{Decrease on a short interval.} On the graph of $\chi$, take the initial coordinate $\xi_0=\bar\xi_\rho+Rv_*$ and set $v_t=(\xi_t-\bar\xi_\rho)/R$. If the $t$-th iterate lies on the graph and $\norm{v_t-v_*}\le\delta$, then $\xi_t=\bar\xi_\rho+O(R)$. By $R=o(\rho)$, $\chi'(0)=0$, and \eqref{eq:projected-arc}, the corresponding point on the graph has distance from $z$ asymptotic to $\rho$, so for sufficiently small $\rho$ this point lies in the neighborhood where the two maps agree. By the gradient estimate for $P_\rho$, $\norm{\nabla G(\xi_t)}\asymp M/R$. Hence there exists a constant $C_2>0$ independent of $\rho$ such that
\[
 \norm{v_{t+1}-v_t}=\frac{\eta}{R}\norm{\Pi g_t}\le\frac{C_2}{N},
 \qquad w_t\asymp M/N .
\]
Take $c_0>0$ such that $c_0C_2<\delta$, and set $n=\lfloor c_0N\rfloor$. Starting from $v_0=v_*$, applying invariance and the displacement estimate step by step shows that for all $0\le t\le n$, the iterate lies on the graph and $\norm{v_t-v_*}\le tC_2/N<\delta$.

In this segment of the iteration, $\sigma G(\xi_t)=M\sigma P_\rho(v_t)\asymp M$, and the function values on the two graphs differ by $O(M/N)=o(M)$. Hence $\sigma(f(x_t)-f(z))\asymp M$ and $d_t/\rho\to1$ uniformly for $0\le t\le n$, since $\xi_t=\bar\xi_\rho+O(R)$ and $R=o(\rho)$. For every sufficiently large $B$, this trajectory lies in an order-$e$ stage on the chosen side. From $n\asymp N$ we get $W\asymp M\asymp D$. Then $\tau\asymp\rho^{2-e}$ and $N=o(\rho^{2-e})$ yield \eqref{eq:fast-drop}.

The radius estimate also follows directly from \eqref{eq:fast-drop}. By the step-size bound, \eqref{eq:energybounds} and Cauchy--Schwarz,
\[
 \max_{a\le t\le b}\abs{d_t-d_a}
 \le\sum_{t=a}^{b-1}\norm{\Delta X_t}
 \lesssim\sqrt{nW}\asymp d_p\sqrt{n/\tau}=o(d_p).
\]
Taking $t=p$ gives $d_a\sim d_p$, so division by $d_a$ proves the claim.\qed

\section*{Formalization}
All lemmas, propositions and theorems in this paper have been formalized in Lean~4, with results from the literature stated as explicit hypotheses where needed. The code is available at \url{https://github.com/tingyu-1205/descent-lean}.

\section*{Methodology and AI assistance}
This work was carried out primarily by AI systems under the direction of the author. The AI systems performed the principal mathematical work, including the discovery of results, proof development, literature search, manuscript preparation, and Lean formalization. The author provided research direction and guidance and developed a partial understanding of the main results.

\end{document}